\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor,booktabs,array,tikz}
\definecolor{ink}{HTML}{184D63}
\definecolor{dualc}{HTML}{B5552B}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Electric fields of the critical six-vertex model for -1 < Delta < -1/2},
 pdfauthor={Yan Ru Pei},
 pdfkeywords={six-vertex model, random-cluster model, Gaussian free field, Coulomb gas, electric field, mixing rate}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\Ez}{\mathbf E_0}
\newcommand{\Pz}{\mathbf P_0}

\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\one}{\mathbf 1}
\newcommand{\cw}{\mathsf c}
\newcommand{\BB}{\mathcal B}
\newcommand{\Nst}{\mathsf N}
\newcommand{\Rs}{\mathsf R}
\newcommand{\Ss}{\mathsf S}

\newcommand{\mx}{\mathsf m}
\newcommand{\xe}{x_{\mathrm e}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\cost}{\operatorname{cost}}
\newcommand{\resp}{\operatorname{resp}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\inputstatus}{The manuscripts \cite{OA-GFF,OA-FK,OA-NOM} and the author's papers \cite{PeiU,PeiN,PeiMix} are unrefereed preprints. Theorem~\ref{thm:twoarm} uses part (i) of \cite[Theorem~1.1]{OA-FK}, the convergence of one chordal interface to \(\mathrm{SLE}_\kappa\). Theorem~\ref{thm:mix} uses part (ii), the convergence of all loops in the plane to \(\mathrm{CLE}_\kappa\). We checked the proofs of the statements that we use with AI assistance, and no human has refereed those checks. For \cite{OA-FK} the check took the published results used there for granted. It found several points that need repairs, none of which in our view affects \cite[Theorem~1.1]{OA-FK}. The main ones are the proof of Lemma~14.1 there, where the printed references form a circle which an estimate in the same proof removes, and some steps in Section~9 which are not written out.

A public audit \cite{Jardine}, carried out with AI agents, concludes that the main theorem of \cite{OA-FK} is not established by the proof as written. It rates this finding critical, and reports that three further AI checks tried to refute it and did not. The objection concerns the power saving in (9.7) of \cite{OA-FK} (Section~9.3 there, Section~7.3 in the numbering of the audit), which is used to estimate mixed second differences of a certain function. According to the audit, its derivation never uses the differences. The same argument would then also bound the function itself, which contradicts other statements of \cite{OA-FK}, so that some step would have to be false. We considered this objection, again with AI assistance, and do not agree with it. The function contains two insertions. Each of them is a sum over the position of a marked step on a lattice path which starts at a marked boundary point (called \(p\) there). After taking differences only finitely many positions remain, all far from this point, and the path from it to them carries a plain string. So an insertion then costs only a constant. For the function itself the number of positions is of the order of the inverse mesh size. In the copies which are reflected an odd number of times the text gives no bound for this sum, because there the rule for deforming the path holds only in the other winding expansion. So the argument, as written, does not give a power saving for the function itself. The point is disputed. Theorem~\ref{thm:A}(ii) and Theorem~\ref{thm:B} depend on it, through Theorems~\ref{thm:twoarm} and~\ref{thm:mix}, and so does Theorem~\ref{thm:C}, through Theorem~\ref{thm:twoarm}. Our check does not replace peer review.}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\title{\bfseries Electric fields of the critical six-vertex model\\ for \(-1<\Delta<-\tfrac12\)}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026\\[2pt]\normalsize\href{https://doi.org/10.5281/zenodo.25583061}{doi:10.5281/zenodo.25583061}}
\begin{document}
\maketitle
\begin{abstract}
\noindent For each fixed \(\Delta\in(-1,-\frac12)\) we consider the six-vertex model on \(\Z^2\) with weights \(a=b=1\) and \(c^2=2-2\Delta\). At each vertex we define two complex conjugate functions \(U_+\) and \(U_-\) of the four arrows. We prove that their correlations at separated vertices converge, after one multiplicative normalization \(n(R)=R^{-x+o(1)}\) per vertex, \(x=\pi/(2\arccos\Delta)\), to the neutral Coulomb gas product \(\prod_{i<l}|z_i-z_l|^{2xs_is_l}\). The averages of \(U_\pm\) converge, jointly with the height function, to the renormalized exponentials \(\ee^{\pm\ii\pi H}\) of its Gaussian limit \(H\). The model is coupled to the critical random-cluster model with cluster weight \(q=4\Delta^2\in(1,4)\). We prove an exact formula for the pair correlation in this model, and we show that the pair has the order of the product of the two-arm probability and the mixing rate of Duminil-Copin and Manolescu. As a by-product, if the mixing rate is smaller than the two-arm probability by a power of the scale, then its exponent is \(\frac{3\kappa}8-1\), \(\kappa=4\pi/\arccos\Delta\). This implication does not use convergence of all loops. The case \(\Delta=-\frac12\) is the subject of an earlier paper of the author. The proofs use recent preprints that have not been refereed, among them three manuscripts of OpenAI, on the Gaussian limit of the height and on scaling limits of random-cluster interfaces, and three earlier preprints of the author. A public audit disputes the proof of one of the manuscripts of OpenAI, on which the convergence results depend.
\end{abstract}

\section{Introduction}
\label{sec:intro}

\subsection{The question}

The six-vertex model puts an arrow on every edge of \(\Z^2\) so that two arrows enter and two leave each vertex. We take the weights \(a=b=1\) and \(c\in(\sqrt3,2)\), so \(\Delta=(a^2+b^2-c^2)/(2ab)=1-\frac{c^2}2\) lies in \((-1,-\frac12)\). The arrows are the gradient of an integer height function \(h\) on the faces: the face on the left of an arrow is one higher than the face on its right. At large scales \(h\) converges to a Gaussian free field \(H\). In the Coulomb gas description of the model, the scaling limits of local observables are built from derivatives of \(H\) and from exponentials \(\ee^{\ii\alpha H}\), the electric operators. An exponential of a smooth average of \(h\) is easy to control when \(h\) has a Gaussian limit. A function of the arrows at a single vertex is not, because its limit depends on the model at the lattice scale.

In \cite[Theorem~B]{PeiEl} we found, for \(\Delta=-\frac12\), a function of the four arrows at one vertex whose correlations converge to those of the renormalized exponential \(\ee^{\ii\pi H}\). At this value the model is coupled to critical bond percolation, and the proof uses that the bonds are independent. The present paper treats every \(\Delta\in(-1,-\frac12)\). The model is now coupled to the critical random-cluster model, also called FK percolation, with \(1<q<4\). The bonds are dependent, and boundary conditions at distance \(R\) influence a bond by an amount that is larger, by a power of \(R\), than the four-arm probability \cite[Theorem~1.6(iv)]{DM}. We show that this influence, the mixing rate of Duminil-Copin and Manolescu \cite{DM}, is one of the two factors of the pair correlation.

\subsection{Results}

Throughout, \(c\in(\sqrt3,2)\) is fixed, and
\begin{equation}
 \label{eq:parameters}
 \begin{gathered}
 \Delta=-\cos\lambda,\qquad \lambda\in(0,\tfrac\pi3),\qquad \sqrt q=2\cos\lambda,\\
 \theta=\arccos\Delta=\pi-\lambda,\qquad \xe=\frac\pi{2\theta},\qquad \kappa=\frac{4\pi}\theta=8\xe .
 \end{gathered}
\end{equation}
So \(q=4\Delta^2\in(1,4)\), \(\xe\in(\frac12,\frac34)\), \(\kappa\in(4,6)\) and \(c=2\cos\frac\lambda2\). The critical edge parameter of the random-cluster model is \(p_c=\sqrt q/(1+\sqrt q)\). All constants may depend on \(c\). We claim no uniformity in \(c\).

Colour the faces of \(\Z^2\) like a chessboard, and call them \emph{primal} and \emph{dual}. Normalize \(h\) to be even on primal faces. This leaves an additive constant in \(2\Z\) undetermined. The \emph{plane law} \(\Pz\) is the limit of the balanced tori of Section~\ref{sec:identity}. Expectation is \(\Ez\).

At a vertex \(v\) let \(p,q\) be the two primal faces and \(d,f\) the two dual faces. (The letter \(q\) also denotes the cluster weight, and no confusion will arise.) The vertex is an \emph{alternator} if \(h(p)=h(q)\) and \(h(d)=h(f)\). These are the vertices of weight \(c\). Put
\[
 \Ss_v=\tfrac14\bigl(h(d)-h(p)+h(d)-h(q)+h(f)-h(p)+h(f)-h(q)\bigr).
\]
At an alternator \(\Ss_v=\pm1\), and at every other vertex \(\Ss_v=0\). Let \(\Rs_v=0\) at an alternator. At the other vertices exactly one of the two pairs of opposite faces has equal heights. Let \(\Rs_v=1\) if \(h(p)=h(q)\) and \(\Rs_v=-1\) if \(h(d)=h(f)\). The \emph{electric fields} are
\[
 U_\pm(v)=\Rs_v\pm\ii\eta\,\Ss_v,\qquad \eta=\tan\frac\lambda2 .
\]
They depend on the four arrows at \(v\) only, and \(U_-=\overline{U_+}\).

The first result expresses the pair correlation in terms of FK percolation. The primal faces are the vertices of a square lattice, rotated by \(45^\circ\), whose bonds join the two primal faces at a vertex of \(\Z^2\). So the vertices \(v\in\Z^2\) are in bijection with the bonds, and we identify them. Let \(\PP\) be the critical random-cluster measure with cluster weight \(q\) on this lattice, \(\E\) its expectation, and \(\omega_v=1\) if the bond \(v\) is open, \(\omega_v=-1\) if it is closed. Between open clusters and dual clusters run loops (Section~\ref{sec:defs}). For a bond \(w\) let \(J_w\) be the event that the ends of \(w\) are joined by open bonds other than \(w\). For exactly one of the two states of \(w\) a single loop passes \(w\) twice. Let \(k_w=+1\) if the dual faces at \(w\) are inside this loop, and \(k_w=-1\) if the primal ones are. Both \(k_w\) and \(\one_{J_w}\) are functions of the bonds other than \(w\).

We need two quantities. Let \(\pi_2(r,R)\) be the probability that a primal and a dual path both cross the annulus with radii \(r\) and \(R\). The \emph{mixing rate} \cite[Definition~1.5]{DM} is
\begin{equation}
 \label{eq:mixdef}
 \mx(r,R)=\phi^1_{\Lambda_R}[\mathcal C(\Lambda_r)]-\phi^0_{\Lambda_R}[\mathcal C(\Lambda_r)]\qquad(1\le r<R),
\end{equation}
where \(\Lambda_n\) is a box of radius \(n\) in the primal lattice, \(\phi^1_{\Lambda_R}\) and \(\phi^0_{\Lambda_R}\) are the critical random-cluster measures in \(\Lambda_R\) with wired and with free boundary conditions, and \(\mathcal C(\Lambda_r)\) is the event that an open path in \(\Lambda_r\) joins its left to its right side. In \cite{DM} it is called \(\Delta_{p_c}(r,R)\). Put \(\mx(r,R)=\pi_2(r,R)=1\) if \(r\ge R\).

\begin{mainthm}[The pair]
\label{thm:A}
Let \(v\ne w\) and \(x=|v-w|\).
\begin{itemize}
\item[(i)] The functions \(k_w\) and \(\one_{J_w}\) are nondecreasing in the bonds other than \(w\), and
\begin{align*}
 \Ez[U_+(v)U_-(w)]&=\E[\omega_v\omega_w]+2\tan\tfrac\lambda2\,\tan\lambda\,\Bigl(\bigl(1-\tfrac{p_c}2\bigr)\E[\omega_v\,k_w]+p_c\,\E[\omega_v\one_{J_w}]\Bigr),\\
 \Ez[U_+(v)U_+(w)]&=\E[\omega_v\omega_w] .
\end{align*}
The three expectations on the right side are nonnegative.
\item[(ii)] There are \(c_0,C>0\), depending only on \(\Delta\), with
\begin{gather*}
 c_0\,\pi_2(1,x)\,\mx(1,x)\le\Ez[U_+(v)U_-(w)]\le C\,\pi_2(1,x)\,\mx(1,x),\\
 0\le\Ez[U_+(v)U_+(w)]\le C\,\mx(1,x)^2 .
\end{gather*}
\end{itemize}
\end{mainthm}

At \(\Delta=-\frac12\) the bonds are independent, \(\E[\omega_v\omega_w]=0\), and (i) becomes the formula of \cite[Theorem~A]{PeiEl}. The bound for \(\E[\omega_v\omega_w]\) in (ii) is known: Duminil-Copin and Manolescu show that the covariance of two bonds at distance \(x\) is comparable to \(\mx(1,x)^2\) \cite[(5.3) and Remark~5.7]{DM}. They also state bounds for the covariance of a bond with an arm event, in which the product of the mixing rate and an arm probability appears \cite[Lemma~5.3]{DM}. Part (ii) says that the pair of electric fields has this size, with the two-arm probability. By (ii) the pair correlation is positive. For \(R\ge1\) let
\[
 n(R)=\Ez[U_+(0)U_-(w_R)]^{1/2}>0,\qquad w_R=(\lfloor R\rfloor,0).
\]

Let \(K(z,z')=-\frac1{\pi\theta}\log|z-z'|\). For a smooth compactly supported function \(g\) on \(\R^2\) write \(K(g,g')=\iint K(z,z')g(z)g'(z')\,\dd z\,\dd z'\) and \(h_R(g)=\int h(Rz)g(z)\,\dd z\), where \(h(x)\) is the height of the face that contains \(x\). If \(\int g\in\pi\Z\) then \(\ee^{\ii h_R(g)}\) does not depend on the even constant in \(h\). The \emph{compact Gaussian field} \(H\) is determined by
\begin{equation}
 \label{eq:compact}
 \mathbf E\,\ee^{\ii H(g)}=\one_{\{\int g=0\}}\,\ee^{-\frac12K(g,g)}\qquad\Bigl(\int g\in\pi\Z\Bigr).
\end{equation}
It is a Gaussian free field together with an independent uniform constant modulo \(2\). The renormalized exponentials are defined as follows. Let \(\rho\) be a compactly supported probability density, bounded and with finite energy, and let \(\rho_z^t\) be its image under \(x\mapsto z+tx\). For smooth compactly supported \(f\) and \(s=\pm1\) put
\begin{equation}
 \label{eq:Vdef}
 V_s(f)=\lim_{t\downarrow0}C_\rho^{-1}t^{-\xe}\int f(z)\,\ee^{\ii s\pi H(\rho_z^t)}\,\dd z,\qquad
 C_\rho=\exp\Bigl(\xe\iint\log|x-y|\,\rho(x)\rho(y)\,\dd x\,\dd y\Bigr).
\end{equation}
The limit exists in \(L^2\) and does not depend on \(\rho\), and \(\mathbf E[V_s(f)\overline{V_s(g)}]=\iint f(z)\overline{g(z')}\,|z-z'|^{-2\xe}\,\dd z\,\dd z'\) (Section~\ref{sec:products}). Note that \(2\xe<\frac32\).

\begin{mainthm}[Scaling limit]
\label{thm:B}
\begin{enumerate}
\item[(i)] \(n(R)=R^{-\xe+o(1)}\) as \(R\to\infty\).
\item[(ii)] Let \(z_1,\dots,z_k\in\R^2\) be distinct, \(s_1,\dots,s_k\in\{\pm1\}\), and let \(v_i\) be vertices with \(v_i=Rz_i+o(R)\). Then
\[
 n(R)^{-k}\,\Ez\prod_{i=1}^kU_{s_i}(v_i)\longrightarrow\one_{\{\sum_is_i=0\}}\prod_{i<l}|z_i-z_l|^{2\xe s_is_l}\qquad(R\to\infty).
\]
\item[(iii)] For each \(\varepsilon>0\) there is \(C_\varepsilon\) such that for all \(R\ge1\), \(k\ge2\), signs \(s_i\) and vertices \(v_1,\dots,v_k\), not necessarily distinct,
\[
 \Bigl|\Ez\prod_{i=1}^kU_{s_i}(v_i)\Bigr|\le C_\varepsilon^k\,n(R)^k\prod_{i=1}^k\Bigl(\frac R{\max(d_i,1)}\Bigr)^{\xe+\varepsilon},\qquad d_i=\min\bigl(R,\min_{j\ne i}|v_i-v_j|\bigr).
\]
\item[(iv)] Let \(\lfloor x\rceil\) be the vertex nearest to \(x\). For smooth compactly supported \(f_1,\dots,f_k\), signs \(s_i\), and real smooth compactly supported \(g_1,\dots,g_m\) with \(\int g_j=0\), the vector
\[
 \Bigl(n(R)^{-1}\!\int f_i(z)\,U_{s_i}(\lfloor Rz\rceil)\,\dd z\Bigr)_{i\le k},\qquad\bigl(h_R(g_j)\bigr)_{j\le m}
\]
converges in law, with all moments, to \(\bigl(V_{s_i}(f_i)\bigr)_{i\le k},\bigl(H(g_j)\bigr)_{j\le m}\).
\end{enumerate}
\end{mainthm}

By \eqref{eq:compact} the law of the limit in (iv) does not change if all \(V_{s_i}(f_i)\) are replaced by \(-V_{s_i}(f_i)\). The proof gives more than convergence in law. Lemma~\ref{lem:L2} compares the averages of \(n(R)^{-1}U_\pm\) in \(L^2\) with those of the exponential of a smooth average of the same height function, up to one sign \(\varsigma\in\{\pm1\}\) that depends only on \(\Delta\).

The scaling dimension of \(U_\pm\) is therefore \(\xe=\pi/(2\arccos\Delta)\), which decreases from \(\frac34\) at \(\Delta=-\frac12\) to \(\frac12\) at \(\Delta=-1\).

The third result separates what the proof needs from what is known about the mixing rate. The two factors in Theorem~\ref{thm:A}(ii) have the exponents
\begin{equation}
 \label{eq:exponents}
 x_2=1-\frac\kappa8=1-\xe,\qquad \iota=\frac{3\kappa}8-1=3\xe-1,\qquad x_2+\iota=2\xe,\qquad \iota-x_2=4\xe-2>0 .
\end{equation}
The proof of Theorem~\ref{thm:B} uses the exponent \(x_2\) of \(\pi_2\). About the mixing rate it uses only that it is smaller than the two-arm probability by some power of the scale: there are \(\varepsilon_0,C>0\) with
\begin{equation}
 \label{eq:gain}
 \mx(r,R)\le C\Bigl(\frac rR\Bigr)^{\varepsilon_0}\pi_2(r,R)\qquad(1\le r\le R).
\end{equation}

\begin{mainthm}[A power gain determines the mixing exponent]
\label{thm:C}
Let \(\Delta\in(-1,-\frac12)\), and suppose that \eqref{eq:gain} holds for this \(\Delta\) with some \(\varepsilon_0>0\). Then
\[
 \mx(1,R)=R^{-\iota+o(1)}\qquad(R\to\infty),\qquad\iota=\frac{3\kappa}8-1 ,
\]
and Theorems~\ref{thm:A} and~\ref{thm:B} hold. The proof of this implication does not use the convergence of all loops to \(\mathrm{CLE}_\kappa\).
\end{mainthm}

The hypothesis \eqref{eq:gain} is known for every \(\Delta\in(-1,-\frac12)\), but as far as we know only from the convergence of all loops (Theorem~\ref{thm:mix}), which also gives the exponent \(\iota\). So Theorem~\ref{thm:C} is an implication and not a new value of an exponent. We do not know a proof of \eqref{eq:gain} that avoids the convergence of all loops. No general argument can give it, because at \(q=4\) the two exponents are equal \cite{CDHJKMX}.

\subsection{Outside inputs}
\label{ssec:inputs}

We use four recent theorems, stated here for \(\sqrt3<c<2\).

\begin{theorem}[Gaussian limit, OpenAI {\cite[Theorem 1.1(1), p.~3]{OA-GFF}}]
\label{thm:GFF}
The iterated limit that defines \(\Pz\) exists. For each real smooth compactly supported \(g\) with \(\int g=0\), \(h_R(g)\) converges in law under \(\Pz\), as \(R\to\infty\), to a centered Gaussian variable of variance \(K(g,g)=-\frac1{\pi\theta}\iint\log|z-z'|\,g(z)g(z')\,\dd z\,\dd z'\).
\end{theorem}

The theorem in \cite{OA-GFF} is stated for all \(0<c\le2\) and for finite families of signed measures of total mass zero and finite energy, with the variance written as \(\frac2{\arccos\Delta}\) times the Green kernel \(-\frac1{2\pi}\log|z-z'|\). The value of the variance is taken there from Duminil-Copin, Kozlowski, Lammers and Manolescu \cite[Theorems 4.3 and 4.4]{DKLM}. The proof of Theorem 4.3 uses a proposition that is stated there without proof, with references to the literature \cite[Proposition 25.1]{DKLM}. The proof in \cite{OA-GFF} works with a state that is built from nearly balanced tori. Its identification with the plane law \(\Pz\) is completed in \cite{PeiU}. So Theorem~\ref{thm:GFF} rests on these three manuscripts, and none of them has been refereed.

\begin{theorem}[Two arms, OpenAI {\cite[Lemma 5.5, (5.10), p.~39]{OA-NOM}}]
\label{thm:twoarm}
For every \(\varepsilon>0\) there is \(C_\varepsilon\) with \(C_\varepsilon^{-1}(r/R)^{x_2+\varepsilon}\le\pi_2(r,R)\le C_\varepsilon(r/R)^{x_2-\varepsilon}\) for \(1\le r\le R\).
\end{theorem}

This is stated in \cite{OA-NOM} for \(1\le q<4\) and \(r\ge r_0\) with a fixed \(r_0\). For \(1\le r<r_0\) one changes the constant. Its proof uses the convergence of one chordal interface in a square to \(\mathrm{SLE}_\kappa\) \cite[Theorem 1.1(i), p.~5]{OA-FK} and the Green function of \(\mathrm{SLE}_\kappa\).

\begin{theorem}[Mixing rate {\cite[Theorem 1.1, p.~2]{PeiMix}}]
\label{thm:mix}
Let \(1<q<4\). Then \(\mx(r,R)=(r/R)^{\iota+o(1)}\) as \(R/r\to\infty\), uniformly in \(r\ge1\).
\end{theorem}

The proof in \cite{PeiMix} uses the convergence of all loops in the plane to the nested \(\mathrm{CLE}_\kappa\), which is part (ii) of \cite[Theorem 1.1, p.~5]{OA-FK} and is quoted in \cite{PeiMix} from a later manuscript of the same release \cite[Theorem~1.1(ii)]{OA-CONF}. Its proof there uses the same estimate (9.7), which is disputed (see below), so it is no independent support. It also uses two results of Liu, Wu and Zhuang \cite[Propositions 1.7 and 3.3]{LWZ}. Some steps in the proofs of these two results are not in print in the range \(4<\kappa<6\). They are supplied in Appendix~\ref{app:lwz}. The proofs in \cite{LWZ} also use two unrefereed preprints of other authors, \cite{SXZ,ACSW}.

\begin{theorem}[Nesting {\cite[Theorem 1.1, p.~2]{PeiN}}]
\label{thm:nesting}
Let \(N(r,R)\) be the number of loops that surround the Euclidean ball of radius \(r\) about the origin and are contained in the ball of radius \(R\). Let \(0<s\le2/\sqrt q\) and \(u(s)=\arccos(s\cos\lambda)\in[0,\frac\pi2)\). Then
\[
 \E\bigl[s^{N(r,R)}\bigr]=\Bigl(\frac rR\Bigr)^{\frac1{2\pi\theta}(u(s)^2-\lambda^2)+o(1)}\qquad(R/r\to\infty),
\]
uniformly in \(r\ge1\).
\end{theorem}

The proof of this theorem uses Theorem~\ref{thm:GFF} and no convergence of interfaces.

\inputstatus

In Theorem~\ref{thm:A}(ii) the disputed result enters only through the upper bound for \(\Ez[U_+(v)U_-(w)]\). The other bounds there use the results in Table~\ref{tab:inputs} and the identity \eqref{eq:identity}, but not \eqref{eq:gain}.

Table~\ref{tab:inputs} lists the published results on the random-cluster model that we use. They are statements from refereed papers. The numbering is that of the arXiv versions. Appendix~\ref{app:dm} also uses the lemmas of \cite{DM} that are cited there. Two more statements come from unrefereed preprints of the author. The bound for the number of crossing strands in Lemma~\ref{lem:strands} rests on \cite[Lemma 2.2]{PeiN}, whose proof uses only crossing estimates. The uniqueness of the plane law \cite[Theorem 1.2]{PeiU} is used for Theorem~\ref{thm:GFF} and a second time in Step 3 of the proof of Proposition~\ref{prop:identity}, where it identifies the limit of Lis's torus laws with \(\Pz\). The equation \eqref{eq:gain} follows from Theorems~\ref{thm:twoarm} and~\ref{thm:mix}, because \(\iota>x_2\).

\begin{table}[t]
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.50\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}l@{}}
\toprule
statement & place & range\\
\midrule
uniqueness and self-duality of the plane measure, finite clusters & \cite[Theorems 2 and 3]{DST} & \(1\le q\le4\)\\
crossings of rectangles, for all boundary conditions & \cite[Theorem 1.2, p.~4]{DMT} & \(1\le q<4\)\\
separation and quasi-multiplicativity of arms (used for two arms) & \cite[Propositions 6.2, 6.3, p.~25]{DMT} & \(1\le q<4\)\\
three arms in a half plane & \cite[Proposition 6.6, (6.7), p.~26]{DMT} & \(1\le q<4\)\\
polynomial mixing & \cite[Proposition 2.9, p.~19]{DM} & \(1\le q\le4\)\\
flower domains, boosting pairs & \cite[Definitions 3.1 and 3.5, pp.~23, 26]{DM} & \(1<q\le4\)\\
separation in explored flower domains, for all boundary conditions & \cite[Lemma 3.2, p.~24]{DM} & \(1<q\le4\)\\
increasing couplings and their relation to \(\mx\) & \cite[Proposition 2.6, p.~18, Remark 2.8, p.~19, Theorem 4.1, p.~36, Theorem 4.8, p.~45]{DM} & \(1<q\le4\)\\
relative mixing error; changes of radii; quasi-multiplicativity of \(\mx\) & \cite[(1.18), p.~7, (4.17), p.~46, (4.24), p.~47, Corollary 4.12, p.~50]{DM} & \(1<q\le4\)\\
the coupling with the six-vertex model on tori and its limit & \cite[Theorem 1.1, p.~1, Lemma 3.1, p.~11]{Lis} & \(1\le q\le4\)\\
\bottomrule
\end{tabular}
\caption{Published results on the random-cluster model used in this paper. For \(q\in(1,4)\) the characteristic length in \cite{DM} is infinite at \(p=p_c\), so the statements hold at all scales. The page numbers are those of \cite{DM} in the first arXiv version, of \cite{DMT} in the second and of \cite{Lis} in the second.}
\label{tab:inputs}
\end{table}

\subsection{What was known}

\paragraph{The case \(\Delta=-\frac12\).} For critical bond percolation the exact formula for the pair and the convergence of all correlations were proved in \cite[Theorems A and B]{PeiEl}. There the pair is a combination of pivotal probabilities, and it has the size \(\pi_2(1,x)\pi_4(1,x)\) \cite[Lemma~5.1]{PeiEl}, where \(\pi_4\) is the four-arm probability. For \(q>1\) the influence of distant boundary conditions enters, and the pair has another size.

\paragraph{The exponents.} The exponent \(2\xe=\pi/\arccos\Delta\) is the one predicted by Luther and Peschel \cite{LP} for the staggered part of the correlation of \(S^z\) in the XXZ chain. For small coupling this part was obtained rigorously in \cite{BM}, and for the arrows of related lattice models in \cite{Fal,GMT}. Our fields depend on the four arrows at a vertex. We do not prove an asymptotic formula for the correlation of two single arrows. The relation \(x_2+\iota=2\xe\) is part of the Coulomb gas picture. In the presence of the background charge the charges \(\pi\) and \(-\pi\) have different exponents, namely the exponent of the mixing rate and the two-arm exponent, and in a neutral pair the background cancels. In terms of the thermal exponent of the Potts model it is equivalent to a relation conjectured by den Nijs \cite{dN79}; see also Black and Emery \cite{BE} and Nienhuis \cite{Nie}.

\paragraph{The mixing rate.} Duminil-Copin and Manolescu \cite{DM} introduced the mixing rate and derived the scaling relations of the random-cluster model from it. Liu, Wu and Zhuang \cite{LWZ} derived the value \(\iota=\frac{3\kappa}8-1\) under the assumption that the loops converge to \(\mathrm{CLE}_\kappa\). It was proved for \(1<q<4\) in \cite{PeiMix} from the convergence of all loops in the plane \cite{OA-FK}. Theorem~\ref{thm:C} replaces the convergence of all loops by the hypothesis \eqref{eq:gain}.

For \(q=4\) the one-arm and two-arm exponents and the exponent of the mixing rate were derived from the Gaussian limit of the height, without convergence of the loops, by Chen, Duminil-Copin, He, Jacopin, Krachun, Manolescu and Xia \cite{CDHJKMX}. There the two-arm probability and the mixing rate have the same exponent. The authors point out that for \(q<4\) the mixing rate should decay faster, and that this complicates its identification with an observable of the free field \cite[p.~3]{CDHJKMX}. They announce there further papers, which we have not seen, on the two-arm exponent for all \(1\le q\le4\) and on the exponent of the mixing rate for \(q\) close to \(4\). In Theorem~\ref{thm:A} the two quantities appear as a product, and the free field determines the exponent of the product.

\paragraph{Heights and other fields.} The coupling of the six-vertex and random-cluster models is due to Baxter, Kelland and Wu \cite{BKW}. For the plane see Lis \cite{Lis}. The Gaussian limit of the height was proved by Duminil-Copin, Kozlowski, Lammers and Manolescu \cite{DKLM} for \(\sqrt3\le c\le2\) and, with the exact law and the range that we use, in \cite{OA-GFF}. In simply connected domains it is due to Averous, Duminil-Copin, He, Lammers and Manolescu \cite{ADHLM}. Chen and Kong \cite{CK} proved for \(q=2\) that the Ashkin--Teller polarization, a field on the faces with half of our charge, converges to a Wick cosine of the free field, and Chen and Xia \cite{CX} treated the spin field at \(q=4\). Dubédat \cite[Theorem 24]{Dub} proved asymptotics of electric correlators of dimer heights, at the free-fermion point. Height exponentials at separated points with charges in a restricted range, which does not contain \(\pm\pi\), are treated in \cite[Proposition~5.1]{OA-NOM} for \(1\le q<4\). We found no earlier proof, for any \(1<q<4\), that all correlations of a field defined at one vertex converge to those of the electric operators of charge \(\pm1\).

\paragraph{Arms.} Separation of arms for every polychromatic sequence and \(1\le q\le4\) is proved in \cite[Theorem~8]{GMM}. This paper needs no separation of four arms. We bound the four-arm probability by the mixing rate, and Appendix~\ref{app:dm} shows that the couplings of \cite{DM} that we use can be constructed without it.

\subsection{Outline of the proof}

The proof follows the plan of \cite{PeiEl}. We recall the plan and say what is different.

\paragraph{FK form.} The arrows can be generated from FK percolation by orienting each loop with complex weights \(\ee^{\pm\ii\lambda}/(2\cos\lambda)\). In this representation \(U_+(v)\) may be replaced by the state \(\omega_v=\pm1\) of the bond \(v\), and \(U_-\) by \(\omega_v+S'_v\), where \(S'_v=-2\ii\eta\,\Ss_v\) measures the orientation of the loops at \(v\). Averaging over the state of the bond at \(w\) leaves a monotone function, and this gives Theorem~\ref{thm:A}(i).

\paragraph{Two different costs.} Surround \(v\) by a box of radius \(r\). At \(q=1\) a mark \(\omega_v\) influences the outside only if four strands of loops cross the box around it. For \(q>1\) the bond \(v\) also changes the law of the other bonds. The increasing couplings of \cite{DM}, run from \(v\) outwards, show that this influence disappears before distance \(r\) except with probability of order \(\mx(1,r)\). A mark \(S'_v\) has mean zero by a colour symmetry unless a strand passes \(v\) and leaves the box, which has the two-arm probability \(\pi_2\). The symmetry holds for the plane law but not for the law in a box with a given outside. The difference is again controlled by the mixing rate, and \eqref{eq:gain} makes it small. So a word with \(k_+\) marks \(\omega\) and \(k_-\) marks \(S'\) is at most \(C^k\,\mx^{k_+}\pi_2^{k_-}\), and this is the correct order of \(n(R)^k\) for neutral words.

\paragraph{The lower bound for the pair.} Open or close the bond \(v\). With probability of order \(\mx(1,x)\) the coupling of \cite{DM} leaves, at distance of order \(x\) from \(v\), an unexplored domain for which the two configurations induce different boundary conditions: two boundary arcs are joined in one of them and not in the other. We construct an event of probability of order \(\pi_2(1,x)\) in this domain on which this difference decides whether the single loop at \(w\) has its dual or its primal bank inside. The event uses no difference between the two configurations, and so the two costs multiply.

\paragraph{Smeared charges.} Theorem~\ref{thm:GFF} controls the exponential \(D_-^t(w)=\ee^{-\ii\pi h(\rho)}\) of an average of \(h\) at a macroscopic scale \(t\) around \(w\). We compare it with \(S'_w\). Seen from far away, both are described by one strand that passes through a small region and has a colour on each side. A coupling shows that at a large distance the strand forgets where it started. So \(D_-^t(w)\approx b(t)\,S'_w\) inside any correlation, with a relative error that is a power of \(t\). The number \(b(t)\) depends only on \(t\) and \(\Delta\).

\paragraph{The exponents that make the error small.} To use this approximation the error must be smaller than the Gaussian value, which is of order \(t^{\xe}\). The error is \(t^\beta\) times a bound for \(D_-^t\) that comes from absolute values. This bound is \(t^{\lambda/\theta}\) from the loops at scale \(t\), times \(t^{x_2}\) from the two arms, up to \(t^{-\varepsilon}\). Since
\begin{equation}
 \label{eq:match}
 \frac\lambda\theta+x_2=(2\xe-1)+(1-\xe)=\xe,
\end{equation}
the product is again \(t^{\xe}\), and the factor \(t^\beta\) remains. The number \(\lambda/\theta\) comes from Theorems~\ref{thm:GFF} and~\ref{thm:nesting}, and the number \(x_2\) from Theorem~\ref{thm:twoarm}.

\paragraph{Conclusion.} Replacing first one and then the other point by a smeared charge gives the pair limit. The normalization \(b(t)\) cancels against \(n(R)\). In the second replacement the error must be small compared with the pair itself, and this uses the lower bound in Theorem~\ref{thm:A}(ii). Since the pair has the size \(\pi_2\mx\) and the exponent \(2\xe\), Theorem~\ref{thm:C} follows. An \(L^2\) comparison of \(U_\pm\) with \(D_\pm^t\) then gives the averaged fields, and the comparison of nearby points gives sharp points.

\subsection{What is not proved}

The amplitude \(\lim R^{\xe}n(R)\) is not computed, and we do not prove that it exists. We give no rate of convergence and no uniformity in \(\Delta\). The points in Theorem~\ref{thm:B}(ii) have distances of order \(R\). For smaller distances we prove only the bound (iii). We do not determine the sign \(\varsigma\). The case \(\Delta=-1\), that is \(q=4\), is open here: the two exponents in \eqref{eq:exponents} coincide there and \eqref{eq:gain} fails. Magnetic defects (split edges) and height currents at a point are left to other work.

\paragraph{Conventions.} \(C,c,\beta>0\) are constants that may change from line to line. They depend only on \(\Delta\) unless an index shows a further dependence. The letter \(c\) for a constant should not be confused with the weight \(c\) of the model, which appears only in Sections~\ref{sec:intro} and~\ref{sec:identity}. We write \(x\asymp y\) if \(cy\le x\le Cy\). \emph{Lattice units} are those of \(\Z^2\), and \(R\) is the number of lattice units in one macroscopic unit. The number \(\varepsilon_0\) is the one in \eqref{eq:gain}, and we assume \(\varepsilon_0\le1\).

\section{Tiles, loops and the random-cluster model}
\label{sec:defs}

\paragraph{Tiles.} The \emph{tile} of a vertex \(v\in\Z^2\) is the unit square centred at \(v\). Its corners are the centres of the four faces at \(v\), two primal and two dual at opposite corners. The primal bond \(v\) is the diagonal between the primal corners, and the dual bond is the other diagonal. The dual bond is open if and only if the primal bond is closed. Each tile carries two \emph{strands}, which join the midpoints of its sides in pairs. If \(v\) is open the strands cut off the two dual corners. If \(v\) is closed they cut off the two primal corners (Figure~\ref{fig:tile}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=1.55,line width=0.7pt]
\foreach \x in {0,2.6}{
 \draw[gray!70] (\x,0) rectangle ++(1,1);
 \fill[ink] (\x,0) circle (1.6pt) (\x+1,1) circle (1.6pt);
 \draw[dualc,fill=white] (\x+1,0) circle (1.7pt) (\x,1) circle (1.7pt);}
\draw[ink,line width=1.3pt] (0,0)--(1,1);
\draw[dualc,dashed,line width=1.1pt] (3.6,0)--(2.6,1);
\draw[line width=0.9pt] (0.5,1) arc (0:-90:0.5);
\draw[line width=0.9pt] (0.5,0) arc (180:90:0.5);
\draw[line width=0.9pt] (3.1,0) arc (0:90:0.5);
\draw[line width=0.9pt] (3.1,1) arc (180:270:0.5);
\node[font=\small] at (0.5,-0.28) {open, \(\omega_v=1\)};
\node[font=\small] at (3.1,-0.28) {closed, \(\omega_v=-1\)};
\end{tikzpicture}
\caption{The two states of a tile. Full dots are primal corners, circles are dual corners. In the open state the primal bond is present and the strands cut off the dual corners. In the closed state the dual bond (dashed) is present.}
\label{fig:tile}
\end{figure}

\paragraph{The random-cluster measure.} Let \(\PP\) be the critical random-cluster measure with cluster weight \(q\) on the lattice of primal bonds. It is unique, and almost surely all open and all dual clusters are finite \cite[Theorems~2 and~3]{DST}. So it is invariant under all symmetries of the primal lattice. It is also self-dual: the dual bonds have the same law. An odd translation of \(\Z^2\), or a quarter turn about a vertex of \(\Z^2\), exchanges the primal and the dual faces. Therefore the law of the tiles is invariant under all translations by \(\Z^2\) and all quarter turns about vertices, if the colours of the faces are exchanged where necessary. In particular \(\E\,\omega_v=0\).

\paragraph{Loops.} The strands of all tiles form disjoint simple closed curves in the plane, the \emph{loops}. All loops are finite. Each loop runs between one open cluster and one dual cluster, its two \emph{banks}. A single vertex without open bonds counts as an open cluster, and similarly for dual clusters. For a loop \(\ell\) let \(\Int\ell\) be its interior. We say that a face is in \(\Int\ell\) if its centre is. Let \(\kappa_\ell=1\) if the inner bank of \(\ell\) is dual, and \(\kappa_\ell=-1\) if it is primal. A strand \emph{visits} a tile if it has a piece in it. The symmetries that exchange the colours keep the loops and change the sign of all \(\kappa_\ell\).

The loops give a symmetric form of the conditional laws. Let \(Q\) be a finite set of tiles. Given the tiles outside \(Q\), the probability of a configuration in \(Q\) is proportional to
\begin{equation}
 \label{eq:looplaw}
 \sqrt q^{\;\#\{\text{loops that visit }Q\}} .
\end{equation}
Indeed, given all other bonds, the odds of the open against the closed state of a bond \(v\) are \(\frac{p_c}{1-p_c}=\sqrt q\) if its ends are joined by other open bonds, and \(\frac{p_c}{q(1-p_c)}=1/\sqrt q\) if they are not. In the first case opening \(v\) increases the number of loops by one, in the second it decreases it by one. So \eqref{eq:looplaw} and the random-cluster weight change by the same factor when one bond changes. This is due to \cite{BKW}.

\paragraph{Orientations.} Give each loop a formal orientation \(\xi_\ell\in\{1,-1\}\), \(1\) for counterclockwise, with the complex weight \(\ee^{\ii\lambda\xi_\ell}/(2\cos\lambda)\). The two weights add up to one, and each has modulus \(1/\sqrt q<1\). The orientation puts arrows on the edges of \(\Z^2\), since each edge is crossed by exactly one side of a tile and thus lies on exactly one loop, and these arrows satisfy the ice rule. The height increment between two faces is
\begin{equation}
 \label{eq:heightloops}
 h(x)-h(y)=\sum_\ell\xi_\ell\bigl(\one_{\{x\in\Int\ell\}}-\one_{\{y\in\Int\ell\}}\bigr).
\end{equation}
Let \(F\) be a function of the arrows on a finite set of edges. At fixed tile configuration \(\omega\) let \(\BB(F)\) be the sum of \(F\) over the orientations of the loops through these edges, with the product of their weights. The sum has at most \(2^j\) terms of modulus at most \(\sup|F|\), where \(j\) is the number of edges. If \(F\) depends on \(\xi_\ell\) only through a factor \(\ee^{\ii\alpha\xi_\ell}\), then the loop \(\ell\) contributes
\begin{equation}
 \label{eq:cw}
 \cw(\alpha)=\frac{\ee^{\ii(\lambda+\alpha)}+\ee^{-\ii(\lambda+\alpha)}}{2\cos\lambda}=\frac{\cos(\lambda+\alpha)}{\cos\lambda}.
\end{equation}
So \(\cw(0)=1\), \(\cw(\alpha+\pi)=-\cw(\alpha)\) and \(|\cw|\le1/\cos\lambda<2\). We also need \(\BB(\xi_\ell)=\ii\tan\lambda\).

\paragraph{Boxes and arcs.} \(|\cdot|\) is the Euclidean norm and \(|\cdot|_\infty\) the maximum norm. \(B(w,r)\) is the set of tiles \(v\) with \(|v-w|_\infty\le r\), and \(A(w;r,r')=B(w,r')\setminus B(w,r)\). We use the same symbols for the unions of these tiles. The quarter turn about \(w\) maps \(B(w,r)\) to itself. An \emph{arc} of a box is a maximal piece of a loop in the box with both ends on its boundary. A strand \emph{crosses} \(A(w;r,r')\) if it is a piece of a loop in \(A(w;r,r')\) with one end on \(\partial B(w,r)\) and one end on \(\partial B(w,r')\). We write \(\Lambda_n(w)\) for a box \(\Lambda_n\) of the primal lattice whose centre is a primal face at \(w\). Its sides are rotated by \(45^\circ\) against those of \(B(w,r)\).

\paragraph{Smooth tests.} For a bounded function \(g\) with compact support and a loop \(\ell\) let \(g(\Int\ell)\) be the integral of \(g\) over the faces in \(\Int\ell\). The height is constant on faces, so \(\int h\,g\) is a finite combination of heights. If \(\int g=0\), then \eqref{eq:heightloops} and \eqref{eq:cw} give
\begin{equation}
 \label{eq:Bexp}
 \BB\bigl(\ee^{\ii\int hg}\bigr)=\prod_\ell\cw\bigl(g(\Int\ell)\bigr).
\end{equation}
Only finitely many factors differ from one, because a loop that surrounds the support of \(g\), or contains none of it, contributes \(\cw(0)=1\).

\begin{table}[t]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
symbol & meaning & place\\
\midrule
\(\omega_v\), \(\Ss_v\), \(\Rs_v\) & state of the bond \(v\); local functions of the arrows & \S\ref{sec:intro}, \S\ref{sec:defs}\\
\(\xi_\ell\), \(\kappa_\ell\) & orientation of a loop; \(+1\) if its inner bank is dual & \S\ref{sec:defs}\\
\(\BB\), \(\cw(\alpha)\) & weighted sum over orientations; weight of a loop with charge \(\alpha\) & \S\ref{sec:defs}\\
\(\pi_2,\pi_4\); \(\mx\) & probabilities of two and of four crossing strands; mixing rate & \S\ref{sec:perc}\\
\(\Nst(y,\sigma)\) & number of strands that cross \(A(y;\sigma,2\sigma)\) & \S\ref{sec:perc}\\
\(S'_w\) & \(-2\ii\eta\,\Ss_w=U_-(w)-U_+(w)\) & \S\ref{sec:thmA}\\
\(\rho_w^t\), \(D_\pm^t(w)\) & smooth average at scale \(t\) around \(w\); its exponential & \S\ref{sec:smeared}\\
\(M_\pm(t)\) & size of \(D_\pm^t\) in absolute value, from loops at small scales & \S\ref{sec:smeared}\\
\(\mathfrak a_X,\mathfrak b_X\) & coefficients of a letter with one marked arc & \S\ref{sec:responses}\\
\(b(t)\) & ratio of \(D_-^t(w)\) and \(S'_w\) seen from far away & \S\ref{sec:strength}\\
\bottomrule
\end{tabular}
\caption{Main notation.}
\label{tab:notation}
\end{table}

\section{Estimates for the random-cluster model}
\label{sec:perc}

\subsection{Facts from the literature}

We quote the following facts for the measure \(\PP\). They hold for open and for dual paths, by self-duality. Radii that are not integers are rounded down. A \emph{boundary condition} on a finite set of tiles is a partition of its boundary vertices whose blocks are identified, and it is \emph{free} if all blocks are single points, \emph{wired} if there is only one block. The conditional law in a finite set of tiles given the tiles outside is a random-cluster measure with the boundary condition induced by the outside. We write \(\phi_Q^\zeta\) for the critical measure in \(Q\) with boundary condition \(\zeta\).

\begin{itemize}
\item[(F1)] \emph{Crossings} \cite[Theorem 1.2]{DMT}. For each \(M\ge1\) there is \(\eta_0(M)>0\) such that the following holds for every rectangle \(Q\) with sides parallel to the axes of \(\Z^2\) or to those of the primal lattice, with side ratio at most \(M\) and shorter side at least \(10\). For every configuration of the tiles outside \(Q\), an open path in \(Q\) joins the two shorter sides with conditional probability at least \(\eta_0(M)\), and the same holds for a dual path. The same bounds hold for the measures \(\phi_Q^\zeta\) with arbitrary \(\zeta\).
\item[(F2)] \emph{Monotonicity.} Increasing events are positively correlated under each \(\phi_Q^\zeta\) (FKG), and the probability of an increasing event is nondecreasing in \(\zeta\).
\item[(F3)] \emph{Two arms} \cite[Propositions 6.2 and 6.3]{DMT}. For \(j=1,2\) let \(\pi_{2j}(r,r')\) be the probability that at least \(2j\) strands cross \(A(w;r,r')\). Put \(\pi_{2j}(r,r')=1\) if \(r\ge r'\). There is \(C>0\) with
\begin{equation}
 \label{eq:quasi}
 C^{-1}\pi_2(r,r'')\le\pi_2(r,r')\,\pi_2(r',r'')\le C\,\pi_2(r,r'')\qquad(1\le r\le r'\le r'').
\end{equation}
Moreover, there are \(\delta,c>0\) such that for \(r'\ge Cr\) the following event has probability at least \(c\,\pi_2(r,r')\): an open and a dual arm cross \(A(w;r,r')\), their ends at each of the two boundaries have a distance larger than \(2\delta\) times the radius, and each end is joined, by a path of the colour of the arm, inside the box of radius \(\delta r'\) (respectively \(\delta r\)) about it, to a point whose distance from \(A(w;r,r')\) is \(\delta r'\) (respectively \(\delta r\)). Such arms are called \emph{well separated}.
\item[(F4)] \emph{Mixing} \cite[Proposition 2.9, (1.18)]{DM}. There is an integer \(K_0\ge10\) such that for all \(f\ge0\) that depend on the tiles in \(B(w,r)\) and \(g\ge0\) that depend on those outside \(B(w,K_0r)\)
\begin{equation}
 \label{eq:mix}
 \tfrac12\,\E f\,\E g\le\E[fg]\le\tfrac32\,\E f\,\E g .
\end{equation}
For every boundary condition on \(B(w,K_0r)\) the mean of \(f\) lies between \(\frac12\E f\) and \(\frac32\E f\). If \(f\) is an integrable function of the tiles in \(B(w,u)\) and \(r\ge K_0u\), then almost surely
\begin{equation}
 \label{eq:relmix}
 \bigl|\E[f\mid\text{tiles outside }B(w,r)]-\E f\bigr|\le C\,\mx(u,r)\,\E|f| .
\end{equation}
\item[(F5)] \emph{The mixing rate} \cite[(4.17), (4.24), Corollary 4.12]{DM}. A change of \(r\) or \(R\) by a bounded factor changes \(\mx(r,R)\) by a bounded factor, and
\begin{equation}
 \label{eq:quasim}
 C^{-1}\mx(r,r'')\le\mx(r,r')\,\mx(r',r'')\le C\,\mx(r,r'')\qquad(1\le r\le r'\le r'').
\end{equation}
\item[(F6)] \emph{Three arms in a half plane} \cite[Proposition 6.6, (6.7)]{DMT}. In a half plane whose boundary is parallel to the bonds, the probability of three arms of alternating colours, in either of the two orders, from distance \(r\) to distance \(r'\) of a boundary point is at most \(C(r/r')^2\).
\end{itemize}

We add some explanations. The theorem behind (F1) concerns discrete domains whose boundary is a simple closed path. A rectangle of tiles parallel to the axes of \(\Z^2\) has this form after the removal of at most four tiles at the corners. In \cite{DM} the inequalities behind (F4) are stated for events. For functions one writes \(f\) and \(g\) as integrals of indicators of level sets and, in \eqref{eq:relmix}, applies the bound to the positive and the negative part of \(f\). The boxes in (F4) are rotated against those of \cite{DM}, which costs constant factors by (F5). For the same reason we need no particular shape of the boxes in (F3). The direction matters only in (F6). In \cite{DM} the proof of (F5) is written with the help of couplings of two random-cluster measures. We recall these couplings below, and Appendix~\ref{app:dm} contains a remark on their construction.

Here is the relation between strands and arms. An arm is an open or a dual path that crosses an annulus. Suppose that some strand crosses an annulus. Between two consecutive crossing strands lie arms of one colour, their common banks, and the colours alternate. So the number of crossing strands is even. If it is \(2j\), then there are \(j\) disjoint open and \(j\) disjoint dual arms. Conversely \(2j\) alternating arms force at least \(2j\) crossing strands.

\paragraph{Consequences.} By (F1) and (F2) the annulus \(A(z;s,2s)\) contains an open circuit around \(B(z,s)\) with conditional probability at least \(c\), whatever the tiles outside the annulus are, and also a dual one. We use this for disjoint annuli, one after the other. For \(1\le r\le r'\) and every configuration of the tiles outside \(A(z;r,r')\),
\begin{align}
 \label{eq:onearm}
 &\PP\bigl(\text{an open path crosses }A(z;r,r')\bigm|\text{tiles outside }A(z;r,r')\bigr)\le C(r/r')^{c},\\
 \label{eq:circuit}
 &\PP\bigl(\text{no loop in }A(z;r,r')\text{ surrounds }B(z,r)\bigm|\text{tiles outside }A(z;r,r')\bigr)\le C(r/r')^{c}.
\end{align}
For \eqref{eq:circuit} note that a loop lies between an open circuit in \(A(z;s,2s)\) and a dual circuit in \(A(z;2s,4s)\). By \eqref{eq:quasi} and (F1), \(\pi_2(r,r')\ge c(r/r')^C\), and changing a radius by a bounded factor changes \(\pi_2\) by a bounded factor. The same holds for \(\mx\), by (F5).

By \eqref{eq:mix}, for an event \(Q\) in \(B(w,r)\) the conditional probability given the tiles outside \(B(w,K_0r)\) lies between \(\frac12\PP(Q)\) and \(\frac32\PP(Q)\). Let \(\mathbf P\) be the conditional law of \(\PP\) given some configuration of the tiles outside a box \(B(w,\varrho)\). Then \eqref{eq:mix} gives, for \(f\ge0\) that depends on \(B(w,r)\) and \(g\ge0\) that depends on the tiles outside \(B(w,K_0r)\), \(K_0r\le\varrho\),
\begin{equation}
 \label{eq:mixcond}
 \tfrac13\,\mathbf Ef\,\mathbf Eg\le\mathbf E[fg]\le3\,\mathbf Ef\,\mathbf Eg,\qquad\tfrac12\E f\le\mathbf Ef\le\tfrac32\E f .
\end{equation}

\subsection{Increasing couplings}
\label{ssec:couplings}

An \emph{outer flower domain} on \(\Lambda_n\) \cite[Definition~3.1]{DM} is the complement \(\mathsf F\) of a simply connected finite domain, with \(\mathsf F\supset\Lambda_n^c\), whose boundary consists of arcs \((a_ja_{j+1})\), \(1\le j\le2k\), between points \(a_j\in\partial\Lambda_n\). The arcs are called petals, and they are alternately primal and dual. The domain is \emph{\(\eta\)-well-separated} if the points \(a_j\) have mutual distances larger than \(\eta n\). A boundary condition is \emph{coherent} if all vertices of each primal petal are wired and the inner vertices of the dual petals are not wired to any other vertex. Two boundary conditions \(\zeta\le\zeta'\) on \(\mathsf F\) form a \emph{boosting pair} \cite[Definition~3.5]{DM} if there are coherent boundary conditions \(\xi<\xi'\) with \(\zeta\le\xi\) and \(\xi'\le\zeta'\), and two primal petals that are wired together in \(\xi'\) and not in \(\xi\). An \emph{inner flower domain} on \(\Lambda_n\) is defined in the same way, as a simply connected finite domain that contains \(\Lambda_n\). The free and the wired boundary condition on \(\partial\Lambda_n\) form a boosting pair for \(\Lambda_n\) and for its complement: take any four well separated points on \(\partial\Lambda_n\).

\emph{Explored flower domains.} Follow all pieces of loops in \(\Lambda_{2n}(w)\setminus\Lambda_n(w)\) that have an end on \(\partial\Lambda_n(w)\). If at least one of them ends on \(\partial\Lambda_{2n}(w)\), then the part of the complement of \(\Lambda_n(w)\) and of the visited tiles that contains \(\Lambda_{2n}(w)^c\) is an outer flower domain on \(\Lambda_{2n}(w)\) \cite[p.~24]{DM}. The points \(a_j\) are the ends of the pieces that cross, and the banks of such a piece end on the two petals next to its end. In the same way one gets an inner flower domain on \(\Lambda_n(w)\) from the pieces that have an end on \(\partial\Lambda_{2n}(w)\). By \cite[Lemma~3.2]{DM} there is for every \(\varepsilon>0\) an \(\eta>0\), which depends on \(\varepsilon\) and \(q\) only, such that for all \(n\) and every configuration of the tiles in \(\Lambda_n(w)\)
\begin{equation}
 \label{eq:flower}
 \PP\bigl(\text{the outer flower domain exists and is not \(\eta\)-well-separated}\bigm|\text{tiles in }\Lambda_n(w)\bigr)\le\varepsilon .
\end{equation}
The same holds for the inner flower domain and every configuration of the tiles outside \(\Lambda_{2n}(w)\).

\begin{theorem}[Duminil-Copin and Manolescu {\cite[Theorems 4.1 and 4.8]{DM}}]
\label{thm:DM}
Let \(\eta'>0\), \(4n<N\), let \(\mathsf G\) be an \(\eta'\)-well-separated outer flower domain on \(\Lambda_n\), and let \((\xi,\xi')\) be a boosting pair on \(\mathsf G\). There are configurations \(\omega\le\omega'\) in \(\mathsf G\cap\Lambda_N\), with the laws given by \(\xi\) and \(\xi'\), which are revealed bond by bond, in an order that may depend on what has been revealed, by means of the same uniform variables, and there is a stopping time \(\tau\) for this procedure, with the following properties.
\begin{itemize}
\item[(i)] If \(\tau<\infty\), then the set of the bonds of \(\mathsf G\) that are not revealed at time \(\tau\) is a \(\frac12\)-well-separated outer flower domain on \(\Lambda_N\), and the revealed parts of \(\omega\) and \(\omega'\) induce a boosting pair on it.
\item[(ii)] \(c\,\mx(n,N)\le\PP(\tau<\infty)\), and the probability that \(\omega\) and \(\omega'\) induce different partitions of \(\partial\Lambda_N\) is at most \(C\,\mx(n,N)\).
\end{itemize}
The same holds for inner flower domains on \(\Lambda_N\), with the roles of \(\Lambda_n\) and \(\Lambda_N\) exchanged. The constants depend on \(\eta'\).
\end{theorem}

In \cite{DM} the proof of Theorem 4.1 is written for inner flower domains, and the outer case is said to be identical. We use it in both forms. The variables of the procedure can be used for further boundary conditions at the same time. Boundary conditions that lie between two others give configurations that lie between the two corresponding ones \cite[Proposition~2.6]{DM}.

The next lemma replaces separation of four arms. It is stated without proof in \cite[Remark~4.13]{DM}. In combination with \eqref{eq:gain} it gives the power gain that Reimer's inequality gives for \(q=1\).

\begin{lemma}
\label{lem:four}
\(\pi_4(r,r')\le C\,\mx(r,r')\) for \(1\le r\le r'\). Hence, by \eqref{eq:gain},
\begin{equation}
 \label{eq:four}
 \pi_4(r,r')\le C\,\mx(r,r')\le C\,(r/r')^{\varepsilon_0}\,\pi_2(r,r').
\end{equation}
\end{lemma}

\begin{proof}
If \(r'\le C_1r\) then \(\mx(r,r')\ge c\) and nothing has to be proved. Otherwise choose \(n\) and \(N>4n\), comparable to \(r\) and \(r'\), with \(B(w,r)\subset\Lambda_n(w)\subset\Lambda_N(w)\subset B(w,r')\). Fix the tiles outside \(\Lambda_N(w)\). Reveal the bonds of \(\Lambda_N\setminus\Lambda_n\) as in Theorem~\ref{thm:DM}, for the free and the wired boundary condition on \(\Lambda_N\), and use the same variables for the true boundary condition. This gives \(\omega^0\le\omega\le\omega^1\). Suppose that four arms of alternating colours cross \(\Lambda_N\setminus\Lambda_n\) in \(\omega\), and let \(x_1,x_3\in\partial\Lambda_n\) be the ends of the two open ones. In \(\omega^1\) the points \(x_1\) and \(x_3\) are joined outside \(\Lambda_n\), through the wired boundary. In \(\omega^0\) they are not joined outside \(\Lambda_n\), because the two dual arms of \(\omega\) are also dual arms of \(\omega^0\), they separate \(x_1\) from \(x_3\) in the annulus, and the boundary condition is free. So \(\omega^0\) and \(\omega^1\) induce different partitions of \(\partial\Lambda_n\). By Theorem~\ref{thm:DM}(ii) this has probability at most \(C\,\mx(n,N)\).
\end{proof}

The next lemma attaches a new path to a given one.

\begin{lemma}[Attachment]
\label{lem:attach}
Let \(Q\) be a finite set of tiles, \(S\) and \(T\) sets of primal vertices, and suppose that under \(\phi^0_Q\), the critical measure in \(Q\) with the free boundary condition, an open path in \(Q\) joins \(S\) to \(T\) with probability at least \(c_1\). Let \(U\subset Q\), and let \(\Gamma\) be a set of primal vertices such that
\begin{itemize}
\item[(i)] every path in \(Q\) from \(S\) to \(T\) has an initial part that consists of bonds of \(U\) and ends in \(\Gamma\);
\item[(ii)] every vertex that belongs to a bond of \(U\) and to a bond of \(Q\setminus U\) is in \(\Gamma\).
\end{itemize}
Then for every configuration of the tiles outside \(U\) in which all vertices of \(\Gamma\) are joined to each other by open bonds outside \(U\), the conditional probability that an open path in \(U\) joins \(S\) to \(\Gamma\) is at least \(c_1\). The same holds for dual paths.
\end{lemma}

\begin{proof}
Let \(X'\) be the event that an open path in \(U\) joins \(S\) to \(\Gamma\). By (i) it occurs if an open path in \(Q\) joins \(S\) to \(T\). So \(\phi_Q^0[X']\ge c_1\). Under \(\phi_Q^0\), given the bonds of \(Q\setminus U\), the boundary condition on \(U\) wires only vertices of \(\Gamma\), by (ii). So the conditional law of the bonds in \(U\) is dominated by the measure on \(U\) with \(\Gamma\) wired and all other vertices free. This measure is dominated by the conditional law in the statement. As \(X'\) is increasing and depends on the bonds in \(U\) only, the claim follows. The dual statement follows by self-duality.
\end{proof}

We also use the following form of the FKG inequality for paths of both colours. For independent percolation it is due to Kesten.

\begin{lemma}[Two colours]
\label{lem:colours}
Let \(\mathcal U^+\) and \(\mathcal U^-\) be disjoint finite sets of tiles, and let \(\phi\) be a critical measure on a set of tiles that contains them, with any boundary condition. Let \(A^+,\widetilde A^+\) be increasing events that do not depend on \(\mathcal U^-\), and \(A^-,\widetilde A^-\) decreasing events that do not depend on \(\mathcal U^+\). Suppose that \(\widetilde A^\pm\) has conditional probability at least \(c_1\) given any configuration of the tiles outside \(\mathcal U^\pm\). Then \(\phi[A^+\cap A^-\cap\widetilde A^+\cap\widetilde A^-]\ge c_1^2\,\phi[A^+\cap A^-]\).
\end{lemma}

\begin{proof}
Given the tiles outside \(\mathcal U^+\), the events \(A^-\) and \(\widetilde A^-\) are determined, and \(A^+,\widetilde A^+\) are increasing events in \(\mathcal U^+\). By (F2), \(\phi[A^+\cap\widetilde A^+\mid\cdot\,]\ge c_1\phi[A^+\mid\cdot\,]\). So the left side is at least \(c_1\phi[A^+\cap A^-\cap\widetilde A^-]\). Given the tiles outside \(\mathcal U^-\) the same argument for \(A^-,\widetilde A^-\) gives a second factor \(c_1\).
\end{proof}

\subsection{Numbers of strands}

Let \(\Nst(y,\sigma)\) be the number of strands that cross \(A(y;\sigma,2\sigma)\), for \(y\in\Z^2\) and an integer \(\sigma\ge1\).

\begin{lemma}
\label{lem:strands}
\(\Nst(y,\sigma)\le C_0\sigma\). For every \(\Lambda\ge1\) the conditional expectation of \(\Lambda^{\Nst(y,\sigma)}\) given the tiles outside \(B(y,2\sigma)\) is at most \(C_\Lambda\), and that of \(\Lambda^{\Nst(y,\sigma)}\one_{\{\Nst(y,\sigma)>k\}}\) tends to zero as \(k\to\infty\), uniformly in \(y\), \(\sigma\) and the condition.
\end{lemma}

\begin{proof}
The first bound holds because crossing strands have different ends on \(\partial B(y,\sigma)\). By \cite[Lemma 2.2]{PeiN} there are \(s_0,c,C\) such that for every Euclidean annulus with radii \(s\ge s_0\) and \(2s\), conditionally on all tiles that do not lie in the annulus, more than \(k\) strands cross it with probability at most \(C\ee^{-ck\log k}\). Let \(\sigma\) be large and \(s=\sigma/20\). A strand that crosses \(A(y;\sigma,2\sigma)\) visits a tile at maximum distance \(\lceil3\sigma/2\rceil\) from \(y\), so it crosses the annulus with radii \(s\) and \(2s\) about one of boundedly many points at this distance. These annuli lie in \(A(y;\sigma,2\sigma)\). So \(\Nst(y,\sigma)\) is at most a sum of a bounded number of variables which all have the tail \(C\ee^{-ck\log k}\) under the condition. For bounded \(\sigma\) the first bound is enough.
\end{proof}

We often change the law \(\PP\) by a density that is a product of loop weights. The next lemma keeps the number of strands under control away from the places where the weights are concentrated.

\begin{lemma}[Tilted laws]
\label{lem:tilt}
Let \(A\ge2\), let \(W\ge0\) be a function of the configuration with \(0<\E W<\infty\), and let \(\widetilde\E F=\E[FW]/\E W\). Let \(\mathcal G\) be a set of pairs \((y,\sigma)\) such that
\begin{itemize}
\item[(H1)] if \((y,\sigma)\in\mathcal G\) and two configurations \(\omega,\omega'\) differ only on \(B(y,2\sigma)\), then \(W(\omega)\le A^{\Nst^+}W(\omega')\), where \(\Nst^+\) is the number of strands that cross \(A(y;2\sigma,4\sigma)\);
\item[(H2)] if \((y,\sigma)\in\mathcal G\), \(\sigma\ge16\) and \(|y'-y|_\infty=3\sigma\), then \((y',\lceil\sigma/8\rceil)\in\mathcal G\).
\end{itemize}
Then \(\widetilde\E\,\Lambda^{\Nst(y,\sigma)}\le C_{\Lambda,A}\) for \((y,\sigma)\in\mathcal G\) and every \(\Lambda\ge1\), with \(C_{\Lambda,A}\) independent of \(W\) and \(\mathcal G\).
\end{lemma}

\begin{proof}
Let \((y,\sigma)\in\mathcal G\), \(\sigma\ge16\), \(\sigma'=\lceil\sigma/8\rceil\). A strand that crosses \(A(y;2\sigma,4\sigma)\) visits a tile at maximum distance \(3\sigma\) from \(y\). At most \(n_1\) boxes \(B(y'_j,\sigma')\) with \(|y'_j-y|_\infty=3\sigma\) cover these tiles, \(n_1\) absolute. The strand has an end at distance at least \(\sigma-1\) from the visited tile, so it leaves \(B(y'_j,2\sigma')\), and it contains a strand that crosses \(A(y'_j;\sigma',2\sigma')\). Hence
\begin{equation}
 \label{eq:Nplus}
 \Nst^+\le\sum_{j\le n_1}\Nst(y'_j,\sigma'),\qquad(y'_j,\sigma')\in\mathcal G .
\end{equation}

We may assume \(\Lambda\ge A^{n_1}\). For \(\sigma_0\ge16\) let \(\psi(\sigma_0)\) be the supremum of \(\widetilde\E\,\Lambda^{\Nst(y,\sigma)}\) over \((y,\sigma)\in\mathcal G\) with \(\sigma\le\sigma_0\). It is finite, since \(\Nst\le C_0\sigma_0\). By Lemma~\ref{lem:strands} choose \(k\) such that the conditional expectation of \(\Lambda^{\Nst(y,\sigma)}\one_{\{\Nst(y,\sigma)>k\}}\) given the tiles outside \(B(y,2\sigma)\) is at most \(\frac12\) for all \(y,\sigma\). Let \((y,\sigma)\in\mathcal G\) with \(16\le\sigma\le\sigma_0\). Condition on the tiles outside \(B(y,2\sigma)\). These determine \(\Nst^+\), and by (H1) the largest value of \(W\) over the tiles in \(B(y,2\sigma)\) is at most \(A^{\Nst^+}\) times the smallest. So
\[
 \E\bigl[\Lambda^{\Nst(y,\sigma)}\one_{\{\Nst(y,\sigma)>k\}}W\bigr]\le\tfrac12\,\E\bigl[A^{\Nst^+}W\bigr].
\]
With \eqref{eq:Nplus} and Hölder's inequality,
\[
 \widetilde\E\,\Lambda^{\Nst(y,\sigma)}\le\Lambda^k+\tfrac12\widetilde\E\,A^{\Nst^+}\le\Lambda^k+\tfrac12\max_j\widetilde\E\,A^{n_1\Nst(y'_j,\sigma')}\le\Lambda^k+\tfrac12\psi(\sigma_0).
\]
For \(\sigma\le16\) the expectation is at most \(\Lambda^{16C_0}\). Hence \(\psi(\sigma_0)\le\Lambda^{16C_0}+2\Lambda^k\), which does not depend on \(\sigma_0\).
\end{proof}

The next lemma provides the families \(\mathcal G\) for products of loop weights.

\begin{lemma}[Charged discs]
\label{lem:charged}
Let \(\Delta_1,\dots,\Delta_k\) be discs in the plane, \(0<m_0\le1\), and let \(W=\prod_\ell w(\ell)\) with \(w(\ell)\in[m_0,2]\). Suppose that \(w(\ell)=1\) unless \(\ell\) meets or surrounds one of the discs, and that there is a box \(B_0\supset\bigcup_i\Delta_i\) such that \(w(\ell)=1\) if \(\ell\) surrounds \(B_0\). Then \(0<\E W<\infty\), and \emph{(H1)} with \(A=2/m_0\) and \emph{(H2)} hold for
\[
 \mathcal G=\bigl\{(y,\sigma):\dist(y,\Delta_i)\ge32\sigma\text{ for all }i\bigr\}.
\]
\end{lemma}

\begin{proof}
Let \(2B_0\) be the box with the same centre and twice the side. A loop with \(w(\ell)\ne1\) is contained in \(2B_0\) or contains a strand that crosses \(2B_0\setminus B_0\). So the number of these loops is bounded by a constant plus a strand number, and \(\E W\) is finite and positive by Lemma~\ref{lem:strands}. (H1): a loop with weight \(\ne1\) that meets \(B(y,2\sigma)\) meets or surrounds a disc \(\Delta_i\), and \(\Delta_i\) lies outside \(B(y,4\sigma)\). So the loop is not contained in \(B(y,4\sigma)\), and it contains two strands that cross \(A(y;2\sigma,4\sigma)\). There are at most \(\Nst^+/2\) loops of this kind, for \(\omega\) and also for \(\omega'\). The other loops with weight \(\ne1\) are the same in \(\omega\) and \(\omega'\). So \(W(\omega)\le(2/m_0)^{\Nst^+/2}W(\omega')\). (H2): \(\dist(y',\Delta_i)\ge32\sigma-3\sqrt2\,\sigma\ge27\sigma\ge32\lceil\sigma/8\rceil\) for \(\sigma\ge16\).
\end{proof}

\section{Loops and heights in the plane}
\label{sec:identity}

\subsection{The identity}

Let \(M\ge L\ge4\) be even and \(\mathbb T=(\Z/M\Z)\times(\Z/L\Z)\), with the chessboard colouring of its faces. The \emph{balanced torus law} gives an arrow configuration that satisfies the ice rule a probability proportional to \(c^{\#\text{alternators}}\), restricted to the configurations in which each of the \(M\) columns of horizontal edges \(\{((x,y),(x+1,y)):y\in\Z/L\Z\}\) contains \(L/2\) left and \(L/2\) right arrows. An alternator is a vertex at which both horizontal arrows point inward or both point outward. This is the law of \cite[pp.~2--3]{OA-GFF}, and \(\Pz\) is its limit in the local weak topology, as \(M\to\infty\) and then \(L\to\infty\).

The function \(U_+(v)\) depends on the arrows at \(v\) only. Let \(F\) be a bounded function of the arrows on a finite set of edges of \(\Z^2\).

\begin{proposition}
\label{prop:identity}
For distinct vertices \(v_1,\dots,v_k\), \(k\ge0\),
\begin{equation}
 \label{eq:identity}
 \Ez\Bigl[F\prod_{i=1}^kU_+(v_i)\Bigr]=\E\Bigl[\prod_{i=1}^k\omega_{v_i}\;\BB(F)\Bigr].
\end{equation}
\end{proposition}

\begin{proof}
\emph{Step 1: weights.} We work on the square torus \(\mathbb T_n\) of side \(2n\), without the balance condition. Let \(\mu_n\) be the law on arrow configurations with the ice rule that is proportional to \(c^{\#\text{alternators}}\). Tiles and strands are defined as in Section~\ref{sec:defs}. Take a tile configuration \(\omega\) and an orientation of each loop. A loop passes the midpoint of a side of a tile along the edge that crosses this side. This gives an arrow on every edge, and the arrows satisfy the ice rule. Each strand makes a quarter turn in its tile. Give it the weight \(\ee^{\ii\lambda/4}\) if it turns left and \(\ee^{-\ii\lambda/4}\) if it turns right.

Fix the arrows at a vertex \(v\). At an alternator both pairings of the tile are compatible with the arrows. In one of them both strands turn left, with weight \(\ee^{\ii\lambda/2}\), and in the other both turn right, with weight \(\ee^{-\ii\lambda/2}\). A strand that turns left cuts off a corner on its left, and the face on the left is the higher one. So the pairing with the left turns cuts off the two higher faces. The open state cuts off the two dual faces. If \(\Ss_v=1\) the dual faces are higher, and if \(\Ss_v=-1\) the primal ones are. Hence the open state has weight \(\ee^{\ii\lambda\Ss_v/2}\) and the closed one \(\ee^{-\ii\lambda\Ss_v/2}\). Their sum is \(2\cos\frac\lambda2=c\). The sum with the additional factor \(\omega_v\) is \(2\ii\sin(\lambda\Ss_v/2)=c\,\ii\tan\frac\lambda2\,\Ss_v=c\,U_+(v)\), because \(\Rs_v=0\).

At any other vertex exactly one pairing is compatible with the arrows. One strand turns left and the other right, so the weight is \(1\). The corners that are cut off by the strands are the two opposite faces of different heights. If the primal faces have equal heights then the dual corners are cut off, and \(\omega_v=1=\Rs_v\). Otherwise \(\omega_v=-1=\Rs_v\). So in all cases
\[
 \sum_{\omega_v}\text{weight}(\omega_v)=W_v,\qquad\sum_{\omega_v}\omega_v\,\text{weight}(\omega_v)=W_v\,U_+(v),
\]
where \(W_v=c\) at an alternator and \(W_v=1\) elsewhere, and the sums run over the compatible states.

A loop that bounds a disc on \(\mathbb T_n\) has four more left than right turns if it is oriented counterclockwise. Its weight is \(\ee^{\ii\lambda\xi}\), with \(\xi=\pm1\) as in Section~\ref{sec:defs}, and the two weights add up to \(\sqrt q\). A loop that is not contractible has as many left as right turns, and its weight is \(1\) in both orientations. Let \(\varphi_n\) be the law on tile configurations of \(\mathbb T_n\) that is proportional to \(\sqrt q^{\,\#\text{contractible loops}}\,2^{\,\#\text{other loops}}\). Summing over arrows, tiles and orientations in the two possible orders gives
\begin{equation}
 \label{eq:torusid}
 \E_{\mu_n}\Bigl[F\prod_iU_+(v_i)\Bigr]=\E_{\varphi_n}\Bigl[\prod_i\omega_{v_i}\,\overline F(\omega)\Bigr].
\end{equation}
Here \(\overline F(\omega)\) is the sum of \(F\) over the orientations of all loops, with the weights \(\ee^{\ii\lambda\xi}/\sqrt q\) for contractible and \(\frac12\) for other loops. If \(F\) depends on \(j\) edges then \(|\overline F|\le2^j\sup|F|\), since only loops through these edges matter, all other loops give a factor one, and all weights have modulus at most one.

\emph{Step 2: the limit.} Lis proved that for \(\sqrt3\le c\le2\) the laws \(\varphi_n\) converge weakly to \(\PP\) \cite[Lemma 3.1]{Lis}, and that the laws \(\mu_n\) converge weakly to a law \(\mu\) that is invariant and ergodic under translations \cite[Theorem 1.1]{Lis}. Let \(T_m\) be the event that all loops through the edges on which \(F\) depends are contained in the box \(B(0,m)\). It depends on the tiles in \(B(0,m)\) only, and on it \(\overline F=\BB(F)\) for large \(n\). All loops are finite under \(\PP\), so \(\PP(T_m^c)\to0\) as \(m\to\infty\). By \eqref{eq:torusid}, as \(n\to\infty\) and then \(m\to\infty\),
\[
 \E_\mu\Bigl[F\prod_iU_+(v_i)\Bigr]=\E\Bigl[\prod_i\omega_{v_i}\,\BB(F)\Bigr].
\]

\emph{Step 3: \(\mu=\Pz\).} The law \(\mu\) is a Gibbs measure of the six-vertex model, because the specification is local. It is invariant under the reversal of all arrows, because each \(\mu_n\) is, so its slope is zero. By \cite[Theorem 1.2]{PeiU}, for \(1<c\le2\) the law \(\Pz\) is the only Gibbs measure of slope zero that is invariant and ergodic under translations. So \(\mu=\Pz\).
\end{proof}

By the proposition the law \(\Pz\) of the arrows is invariant under all translations by \(\Z^2\). Theorem~\ref{thm:GFF} and \eqref{eq:identity} refer to the same law \(\Pz\).

\subsection{Smooth tests}

By \eqref{eq:Bexp} and \eqref{eq:identity}, \(\Ez\,\ee^{\ii h_R(g)}=\E\prod_\ell\cw(g_R(\Int\ell))\) if \(\int g=0\), where \(g_R(x)=R^{-2}g(x/R)\). The next lemma allows tests that move with \(R\) and tests with \(\int g\in\pi\Z\).

\begin{lemma}
\label{lem:tests}
Let \(\mathsf D\subset\R^2\) be a disc.
\begin{itemize}
\item[(i)] \(\Ez\,h_R(\varphi)^2\le C_{\mathsf D}\sup|\varphi|^2\) for \(R\ge1\) and every bounded \(\varphi\) with support in \(\mathsf D\) and \(\int\varphi=0\).
\item[(ii)] Let \(g\) be smooth, \(g_R\to g\) uniformly, all with supports in \(\mathsf D\), and \(\int g_R=\int g\in\pi\Z\). Then
\[
 \Ez\,\ee^{\ii h_R(g_R)}\longrightarrow\one_{\{\int g=0\}}\,\ee^{-\frac12K(g,g)}\qquad(R\to\infty).
\]
\end{itemize}
\end{lemma}

\begin{proof}
(i) Let \(a_\ell=\varphi_R(\Int\ell)\). The variable \(h_R(\varphi)^2\) is a bounded function of finitely many arrows. By \eqref{eq:heightloops}, \(h_R(\varphi)=\sum_\ell\xi_\ell a_\ell\) with finitely many nonzero \(a_\ell\). Since \(\BB(\xi_\ell\xi_{\ell'})=(\ii\tan\lambda)^2\) for \(\ell\ne\ell'\),
\[
 \BB\bigl(h_R(\varphi)^2\bigr)=\sum_\ell a_\ell^2-\tan^2\!\lambda\sum_{\ell\ne\ell'}a_\ell a_{\ell'}=\sec^2\!\lambda\sum_\ell a_\ell^2-\tan^2\!\lambda\Bigl(\sum_\ell a_\ell\Bigr)^2\le4\sum_\ell a_\ell^2 .
\]
If \(a_\ell\ne0\) then \(\ell\) meets \(R\mathsf D\). Let \(s\ge1\). The set \(R\mathsf D\) is covered by \(C_{\mathsf D}(R/s+1)^2\) boxes of radius \(\lceil s/10\rceil\), and a loop of diameter at least \(s\ge20\) that meets such a box contains a strand that crosses the annulus around it. By Lemma~\ref{lem:strands} the mean number of loops of diameter at least \(s\) that meet \(R\mathsf D\) is at most \(C_{\mathsf D}(R/s+1)^2\). For \(s<20\) this is clear. If the diameter of \(\ell\) is at most \(2s\) then \(|a_\ell|\le C\min(s/R,1)^2\sup|\varphi|\) up to a constant that depends on \(\mathsf D\). Summing over \(s=2^j\le R\), and using the bound for the number of loops of diameter at least \(R\), we get \(\E\sum_\ell a_\ell^2\le C_{\mathsf D}\sup|\varphi|^2\). By \eqref{eq:identity} this proves (i).

(ii) Since \(|\ee^{\ii h_R(g_R)}-\ee^{\ii h_R(g)}|\le|h_R(g_R-g)|\), (i) reduces the claim to \(g_R=g\). If \(\int g=0\) it is Theorem~\ref{thm:GFF}. Let \(\int g=\pi m\ne0\). Fix \(k\ge2\) and \(\Lambda\ge1\), and let \(g^1,\dots,g^k\) be translates of \(g\) by vectors \(e_{j}\) with mutual distances between \(\Lambda\) and \(k\Lambda\). Choose even vectors \(u_j\in\Z^2\) with \(|u_j-Re_j|\le2\) and let \(g_R^j\) be the translate of \(g\) by \(u_j/R\). By translation invariance under even vectors and the Cauchy--Schwarz inequality,
\[
 |\Ez\,\ee^{\ii h_R(g)}|^2=\Bigl|\Ez\,\frac1k\sum_j\ee^{\ii h_R(g_R^j)}\Bigr|^2\le\frac1{k^2}\sum_{j,l}\Ez\,\ee^{\ii h_R(g_R^j-g_R^l)} .
\]
For \(j\ne l\) the expectation on the right converges to \(\exp(-\frac12K(g^j-g^l,g^j-g^l))\) as \(R\to\infty\), by the neutral case. Here \(K(g^j-g^l,g^j-g^l)=2K(g,g)-2K(g^j,g^l)\) and \(-2K(g^j,g^l)=\frac{2\pi m^2}\theta\log\Lambda+O_{g,k}(1)\). Let \(R\to\infty\), then \(\Lambda\to\infty\). This gives \(\limsup_R|\Ez\,\ee^{\ii h_R(g)}|^2\le1/k\) for every \(k\).
\end{proof}

\section{The exact pair formula}
\label{sec:thmA}

\subsection{Reduction to the random-cluster model}

Put \(S'_w=U_-(w)-U_+(w)=-2\ii\eta\,\Ss_w\). By Proposition~\ref{prop:identity}, \(\Ez[U_+(v)U_+(w)]=\E[\omega_v\omega_w]\) for \(v\ne w\). This is the second formula of Theorem~\ref{thm:A}. For the first,
\[
 \Ez[U_+(v)U_-(w)]=\Ez[U_+(v)U_+(w)]+\Ez[U_+(v)S'_w]=\E[\omega_v\omega_w]+\E[\omega_v\,\BB(S'_w)].
\]
The four pairs of a primal and a dual face at \(w\) correspond to the four sides \(e\) of the tile \(w\). Let \(\ell(e)\) be the loop through \(e\). It has the primal face on one side and the dual face on the other. If its inner bank is dual, then the dual face is higher by \(\xi_{\ell(e)}\), and otherwise it is lower by \(\xi_{\ell(e)}\). So the increment from the primal to the dual face is \(\kappa_{\ell(e)}\xi_{\ell(e)}\), and
\begin{equation}
 \label{eq:kappaw}
 \BB(\Ss_w)=\ii\tan\lambda\,\kappa(w),\qquad\BB(S'_w)=2\eta\tan\lambda\,\kappa(w),\qquad\kappa(w)=\tfrac14\sum_e\kappa_{\ell(e)} .
\end{equation}
Hence
\begin{equation}
 \label{eq:pairkappa}
 \Ez[U_+(v)U_-(w)]=\E[\omega_v\omega_w]+2\eta\tan\lambda\;\E[\omega_v\,\kappa(w)]\qquad(v\ne w).
\end{equation}

\subsection{The average over one bond}

Let \(p,q\) be the primal and \(d,f\) the dual faces at \(w\). We use the following planar facts. Almost surely all clusters are finite. Let \(P\) be an open and \(D\) a dual cluster. If a loop runs between \(P\) and \(D\), then there is exactly one, because \(D\) lies in one component of the complement of \(P\), and exactly one loop follows \(P\) in this component. The inner bank of this loop is \(D\) if \(D\) lies in a bounded component of the complement of \(P\), and otherwise it is \(P\).

By planar duality exactly one of the following holds: \(p\) and \(q\) are joined by open bonds other than \(w\) (this is \(J_w\)), or \(d\) and \(f\) are joined by dual bonds other than that of \(w\). Given the bonds other than \(w\), the bond \(w\) is open with probability \(p_c\) on \(J_w\), and with probability \(1-p_c\) off \(J_w\), by \eqref{eq:looplaw} and the sentences after it, since \(\sqrt q/(1+\sqrt q)=p_c\).

Assume \(J_w\), and let \(w\) be closed. Then \(p,q\) belong to one open cluster \(P\) and \(d,f\) to one dual cluster \(D\), joined at least by the dual bond \(w\). Both strands of the tile run between \(P\) and \(D\), so they belong to one loop, which passes \(w\) twice. So \(\kappa(w)=k_w\). Now let \(w\) be open, all other bonds being the same. The bond \(w\) closes a circuit with an open path from \(p\) to \(q\), and this circuit separates \(d\) from \(f\). So \(d\) and \(f\) belong to different dual clusters \(D_d,D_f\), and each of them has one loop with the open cluster \(P\cup\{w\}\), which carries two of the four sides of \(w\). If \(k_w=1\), then \(D\) lies in a bounded component of the complement of \(P\). So \(D_d\) and \(D_f\) lie in bounded components of the complement of \(P\cup\{w\}\), and \(\kappa(w)=1\). If \(k_w=-1\), then \(D\) lies in the unbounded component of the complement of \(P\). The bond \(w\) cuts this component into a bounded and an unbounded part, and \(d,f\) lie in different parts. So one of the two loops has \(\kappa=1\), the other \(\kappa=-1\), and \(\kappa(w)=0\). Off \(J_w\) exchange the colours. This changes the signs of all \(\kappa_\ell\) and of \(k_w\), and it exchanges the open and the closed state of \(w\). In particular the single loop appears for exactly one state of \(w\), closed on \(J_w\) and open off \(J_w\). It appears with conditional probability \(1-p_c\) in both cases. The conditional mean \(\bar\kappa_w\) of \(\kappa(w)\) given the bonds other than \(w\) is therefore
\begin{equation}
 \label{eq:kappabar}
 \begin{array}{c|cc}
 \bar\kappa_w&k_w=1&k_w=-1\\\hline
 \text{on }J_w&1&-(1-p_c)\\
 \text{off }J_w&1-p_c&-1
 \end{array}
 \qquad\text{that is}\qquad\bar\kappa_w=\Bigl(1-\frac{p_c}2\Bigr)k_w+p_c\,\one_{J_w}-\frac{p_c}2 .
\end{equation}

\subsection{Monotonicity and the sign}

\(\one_{J_w}\) is nondecreasing in the bonds other than \(w\). For \(k_w\) we show:

\smallskip
\noindent\emph{Claim.} \(k_w=1\) if and only if there is a simple circuit of open bonds other than \(w\) that surrounds \(d\) and is contained in the cluster of \(p\) or of \(q\), the clusters being formed without \(w\).

\smallskip
Let \(P_p,P_q\) be these two clusters. On \(J_w\) they are equal, the single loop appears when \(w\) is closed, and \(k_w=1\) if and only if \(d\) lies in a bounded component of the complement of \(P_p\). This is equivalent to the existence of a circuit in \(P_p\) around \(d\). Off \(J_w\) the single loop appears when \(w\) is open, and \(k_w=1\) if and only if \(P_p\cup P_q\cup\{w\}\) contains a circuit around \(d\). A simple circuit does not use \(w\), because \(p\) and \(q\) are not joined without \(w\). So it lies in \(P_p\) or in \(P_q\). This proves the claim.

If a circuit as in the claim exists and a bond \(v\ne w\) is opened, then the circuit remains, and the cluster that contains it can only grow. So \(k_w\) is nondecreasing. By \eqref{eq:kappabar}, \(\bar\kappa_w\) is a nondecreasing function of the bonds other than \(w\).

\begin{proof}[Proof of Theorem~\ref{thm:A}(i)]
By self-duality \(\E\,\omega_v=0\). For \(v\ne w\) we have \(\E[\omega_v\kappa(w)]=\E[\omega_v\bar\kappa_w]\), and \eqref{eq:pairkappa} and \eqref{eq:kappabar} give the formula for \(\Ez[U_+(v)U_-(w)]\). The function \(\omega_v\) is nondecreasing with mean zero, so by (F2) its products with the nondecreasing functions \(\omega_w\), \(k_w\) and \(\one_{J_w}\) have nonnegative expectations.
\end{proof}

The upper bounds in Theorem~\ref{thm:A}(ii) are cases of Lemma~\ref{lem:raw} below, whose proof does not use the lower bound. The lower bound is proved in the next section.

\section{The lower bound for the pair}
\label{sec:lower}

\begin{proposition}
\label{prop:lower}
There is \(c>0\) with \(\E[\omega_v\bar\kappa_w]\ge c\,\pi_2(1,x)\,\mx(1,x)\) for all \(v\ne w\), \(x=|v-w|\).
\end{proposition}

By Theorem~\ref{thm:A}(i) this gives the lower bound in Theorem~\ref{thm:A}(ii). The proof has four steps. Write \(f=\bar\kappa_w\). By \eqref{eq:kappabar},
\begin{equation}
 \label{eq:fjump}
 f\ge1-p_c\ \text{ if }k_w=1,\qquad f\le-(1-p_c)\ \text{ if }k_w=-1 .
\end{equation}

\paragraph{Step 1: from one bond to a boosting pair.} Let \(\Lambda\) be a finite set of bonds that contains \(v\) and not \(w\), and let \(\zeta\) be the configuration of the bonds in \(\Lambda\setminus\{v\}\). Let \(g(\zeta,1)\) and \(g(\zeta,0)\) be the conditional means of \(f\) given \(\zeta\) and that \(v\) is open or closed. Both are nondecreasing in \(\zeta\), \(g(\zeta,1)\ge g(\zeta,0)\), and the law of \(\zeta\) given that \(v\) is open dominates the law given that \(v\) is closed, by (F2). Since \(\PP(\omega_v=1)=\frac12\),
\begin{equation}
 \label{eq:boost0}
 \begin{aligned}
 2\,\E[\omega_vf]&=\E[g(\zeta,1)\mid\omega_v=1]-\E[g(\zeta,0)\mid\omega_v=-1]\\
 &\ge\E[g(\zeta,1)-g(\zeta,0)\mid\omega_v=-1]\ge c_\Lambda\bigl(g(\zeta_*,1)-g(\zeta_*,0)\bigr)
 \end{aligned}
\end{equation}
for every fixed configuration \(\zeta_*\) of \(\Lambda\setminus\{v\}\), where \(c_\Lambda>0\) depends only on \(\Lambda\), because every configuration of finitely many bonds has a positive conditional probability.

\emph{Bounded \(x\).} Let \(r,s\) be the ends of \(v\). In the primal lattice without \(w\) choose disjoint simple paths, one from \(\{p,q\}\) to one end of \(v\) and one from the other end to a large circuit around \(v\) and \(w\), such that neither path uses \(v\) and the second one avoids \(p\) and \(q\). Let \(\Lambda\) be the set of the bonds other than \(w\) on or inside the circuit, and let \(\zeta_*\) have open bonds on the two paths and on the circuit, and only there. If \(v\) is closed, the clusters of \(p\) and of \(q\) contain no circuit around \(d\). If \(v\) is open one of them does. So \(k_w=\pm1\) according to the state of \(v\), whatever the other bonds are, and \(\E[\omega_vf]>0\) by \eqref{eq:boost0} and \eqref{eq:fjump}. There are finitely many cases up to translation, so the proposition holds for bounded \(x\).

\emph{Large \(x\).} In coordinates of the primal lattice let \(v\) be the bond from \((0,0)\) to \((1,0)\), and \(r_0=10\). Let \(\Lambda\) consist of all bonds in \(\Lambda_{r_0}\) except those on its upper and lower side. Let \(\zeta_*\) have open bonds on the left and the right side of \(\Lambda_{r_0}\) and on the two horizontal segments from \((-r_0,0)\) to \((0,0)\) and from \((1,0)\) to \((r_0,0)\), and only there. The bonds that are not in \(\Lambda\) form an outer flower domain \(\mathsf G\) on \(\Lambda_{r_0}\) with four petals, separated by the corners of \(\Lambda_{r_0}\). The left and the right side are the primal petals. They are wired together if \(v\) is open, and not if \(v\) is closed. So \((\zeta_*,v)\) induces on \(\mathsf G\) coherent boundary conditions \(\xi_1\) and \(\xi_0\), which form a boosting pair.

\paragraph{Step 2: outwards.} Let \(N=\lfloor x/(40K_0)\rfloor\), \(x\) so large that \(N>4r_0\), and apply Theorem~\ref{thm:DM} to \(\mathsf G\), \((\xi_0,\xi_1)\), \(n=r_0\) and \(N\). We stop the procedure at \(\tau\), or when \(\mathsf G\cap\Lambda_N\) is revealed if \(\tau=\infty\), and complete it by any increasing coupling \cite[Remark~2.8]{DM}. So \(g(\zeta_*,1)-g(\zeta_*,0)\) is the mean of \(f(\omega')-f(\omega)\), where \(v\) is open in \(\omega'\) and closed in \(\omega\). The difference is never negative. Let \(\tau<\infty\). Let \(\mathsf F\) be the set of the bonds that are not revealed at \(\tau\), and \((\zeta,\zeta')\) the boosting pair on \(\mathsf F\) induced by \(\omega\) and \(\omega'\). Let \(\zeta\le\xi<\xi'\le\zeta'\) with coherent \(\xi,\xi'\), and let \(P,P'\) be primal petals that are wired together in \(\xi'\) and not in \(\xi\). For a configuration \(\omega_{\mathsf F}\) in \(\mathsf F\) let \(f^+(\omega_{\mathsf F})\) and \(f^-(\omega_{\mathsf F})\) be the values of \(f\) when \(\omega_{\mathsf F}\) is completed by the revealed part of \(\omega'\), respectively of \(\omega\). Both are nondecreasing, and \(f^+\ge f^-\). By (F2) the conditional mean of \(f(\omega')-f(\omega)\) is
\[
 \phi_{\mathsf F}^{\zeta'}[f^+]-\phi_{\mathsf F}^\zeta[f^-]\ge\phi_{\mathsf F}^\xi[f^+]-\phi_{\mathsf F}^\xi[f^-]=\phi_{\mathsf F}^\xi[f^+-f^-].
\]
In Steps 3 and 4 we construct an event \(\mathcal H\) for \(\omega_{\mathsf F}\) with
\begin{equation}
 \label{eq:H}
 \phi_{\mathsf F}^\xi[\mathcal H]\ge c\,\pi_2(1,x),\qquad f^+-f^-\ge2(1-p_c)\ \text{ on }\mathcal H .
\end{equation}
With \(\PP(\tau<\infty)\ge c\,\mx(r_0,N)\ge c\,\mx(1,x)\) and \eqref{eq:boost0} this proves the proposition.

\paragraph{Step 3: the event \(\mathcal H\).} Let \(\Lambda=\Lambda_N(v)\) from now on, and let \(a_1,\dots,a_{2k}\in\partial\Lambda\) be the points between the petals of \(\mathsf F\), in cyclic order. Their mutual distances are larger than \(N/2\), so \(k\) is bounded. Let \(\Gamma_j\) be the petal between \(a_j\) and \(a_{j+1}\), a path in \(\Lambda\), and \(\sigma_j\) the part of \(\partial\Lambda\) between these points. The paths \(\Gamma_j\) divide \(\Lambda\) into the revealed part and the sets \(\mathsf D_j\subset\mathsf F\), where \(\mathsf D_j\) lies between \(\sigma_j\) and \(\Gamma_j\). The length of \(\sigma_j\) is larger than \(N/2\), so \(\sigma_j\) contains a segment of length at least \(N/4\) of one side of \(\Lambda\). Let \(m_j\) be a point next to the middle of this segment.

\emph{Reaching a petal.} Fix \(j\), let \(j'\ne j\), and let \(Q\) be a tube of width \(N/100\) along a polygon that starts at distance \(N/50\) outside \(\Lambda\), enters \(\Lambda\) at \(m_j\), stays in \(\Lambda\) until it leaves \(\Lambda\) at \(m_{j'}\), and ends at distance \(N/50\) outside. We take polygons with a bounded number of segments parallel to the axes of the primal lattice. Let \(S\) and \(T\) be the two ends of the tube. By (F1) and (F2), \(\phi^0_Q\) gives probability at least \(c_1\) to an open path in \(Q\) from \(S\) to \(T\). Let \(U\) be the set of the bonds in \(Q\) that lie in \(\mathsf D_j\) or outside \(\Lambda\) near \(m_j\), and \(\Gamma=\Gamma_j\). A path in \(Q\) from \(S\) to \(T\) enters \(\Lambda\) through \(\sigma_j\) near \(m_j\) and must leave it near \(m_{j'}\). So it meets \(\Gamma_j\), and before that it uses only bonds of \(U\). Also, \(U\) and \(Q\setminus U\) have common vertices only on \(\Gamma_j\). If \(\Gamma_j\) is a primal petal, then it is wired in \(\xi\), and Lemma~\ref{lem:attach} shows: given all bonds of \(\mathsf F\) outside \(U\), with \(\phi_{\mathsf F}^\xi\)-probability at least \(c_1\) an open path in \(U\) joins \(S\) to \(\Gamma_j\). In the same way a dual path in \(U\) joins \(S\) to a dual petal \(\Gamma_j\). The sets \(U\) for different \(j\) are disjoint if we choose disjoint tubes near the points \(m_j\) outside \(\Lambda\).

\emph{The arms at \(w\).} Let \(n=\lfloor N/8\rfloor\) and \(\Lambda'=\Lambda_{2n}(w)\). So \(\Lambda'\subset B(w,N)\), and the box \(B(w,2K_0N)\) does not meet \(\Lambda\). Let \(\mathcal A\) be the event that a strand that leaves the tile \(w\) through one of its sides reaches \(\partial\Lambda'\) before it returns to this tile. Its banks are then an open path that starts at \(p\) or \(q\) and a dual path that starts at \(d\) or \(f\), and neither uses \(w\). We call them the open and the dual arm of \(w\). By (F3) with a fixed inner radius and a change of finitely many bonds near \(w\), with probability at least \(c\,\pi_2(1,N)\) an open path from \(p\) or \(q\) and a dual path from \(d\) or \(f\) reach \(\partial\Lambda'\) and do not use \(w\). Then \(\mathcal A\) occurs, because the strand that leaves \(w\) through the side between the two starting points cannot cross these paths. So \(\PP(\mathcal A)\ge c\,\pi_2(1,N)\). On \(\mathcal A\) a strand that leaves \(w\) reaches \(\partial\Lambda_n(w)\). This event depends on the tiles in \(\Lambda_n(w)\) only, and its probability is at most \(C\pi_2(1,N)\le C'\,\PP(\mathcal A)\). Moreover, on \(\mathcal A\) the outer flower domain \(\mathsf F'\) on \(\Lambda'\), explored from \(\Lambda_n(w)\) as in Section~\ref{ssec:couplings}, exists. So by \eqref{eq:flower} with \(\varepsilon=1/(2C')\) there is \(\eta>0\), which depends on \(q\) only, such that the event \(\mathcal G\) that \(\mathcal A\) occurs and \(\mathsf F'\) is \(\eta\)-well-separated has probability at least \(\frac12\PP(\mathcal A)\). It depends on the tiles in \(B(w,N)\) only. By (F4) for arbitrary boundary conditions, \(\phi_{\mathsf F}^\xi[\mathcal G]\ge c\,\pi_2(1,x)\).

The tiles outside \(\mathsf F'\) determine whether \(\mathcal G\) occurs. Let it occur, and fix these tiles. The strand in the definition of \(\mathcal A\) ends at a point between two petals of \(\mathsf F'\). The open arm ends on one of them, a primal petal \(\Gamma'_+\), and the dual arm on the other one, a dual petal \(\Gamma'_-\). The argument for the petals of \(\mathsf F\) applies to \(\mathsf F'\), with all lengths multiplied by a small constant that depends on \(\eta\). It gives points \(m'_\pm\in\partial\Lambda'\) next to these petals and disjoint sets \(U'_\pm\) of bonds of \(\mathsf F'\), which lie in \(\Lambda'\) or near \(m'_\pm\), with the following property. Given all bonds of \(\mathsf F\) outside \(U'_+\), an open path in \(U'_+\) joins the outer end of a thin tube at \(m'_+\) to \(\Gamma'_+\) with conditional probability at least \(c\), and the same holds for dual paths, \(U'_-\), \(m'_-\) and \(\Gamma'_-\).

\emph{Connections.} Now draw the following curves in the plane outside \(\Lambda\) and \(\Lambda'\) (Figure~\ref{fig:lower}).
\begin{itemize}
\item[(a)] A curve \(\beta\) from \(m_P\), the point \(m_j\) for the petal \(\Gamma_j=P\), to \(m'_+\).
\item[(b)] For each primal petal \(Q\ne P'\) a curve \(\ell_Q\) from \(m_-\) to \(m_+\), the points \(m_j\) for the two dual petals next to \(Q\). For \(Q\ne P\) it runs close to \(\sigma_Q\) outside \(\Lambda\). For \(Q=P\) it goes around \(\beta\) and \(\Lambda'\), and a branch leads to \(m'_-\).
\item[(c)] A curve \(\beta'\) from \(m_{P'}\) to a circle \(O\) of radius \(4x\) about \(v\), and the circle \(O\) itself.
\end{itemize}
This is possible such that the open curves (a) and (c) do not meet the dual curves (b). Indeed \(\Lambda\cup\beta\cup\Lambda'\) is a disc, the curves (b) follow its boundary at a small distance, and \(P'\) remains accessible from outside. After rounding the positions of all points to multiples of \(c_\eta N\), \(c_\eta\) small, there are finitely many cases up to scaling, because \(x/N\) is bounded. So the curves can be chosen as polygons with a bounded number of segments, with mutual distances at least \(c'_\eta N\), except for common points of curves of the same colour. Let \(\mathcal U^+\) consist of thin tubes along (a) and (c), the sets \(U\) for \(P\) and \(P'\), and \(U'_+\). Let \(\mathcal U^-\) consist of thin tubes along (b), the sets \(U\) for all dual petals of \(\mathsf F\), and \(U'_-\). These two sets are disjoint. Let \(\widetilde A^+\) be the event that open paths follow the curves (a) and (c) and are joined to \(P\), \(P'\) and \(\Gamma'_+\) by open paths in the sets \(U\) and \(U'_+\). The event \(\widetilde A^-\) says the same for dual paths, the curves (b), all dual petals of \(\mathsf F\) and \(\Gamma'_-\). By (F1), (F2) and the bounds for the sets \(U\) and \(U'_\pm\) the events \(\widetilde A^\pm\) have conditional probability at least \(c\) given the fixed tiles and the bonds outside \(\mathcal U^\pm\). We apply Lemma~\ref{lem:colours} to the conditional law given the fixed tiles, where \(A^+\) and \(A^-\) are the sure event, and get
\[
 \phi_{\mathsf F}^\xi[\mathcal H]\ge c\,\phi_{\mathsf F}^\xi[\mathcal G]\ge c\,\pi_2(1,x),\qquad\mathcal H=\mathcal G\cap\widetilde A^+\cap\widetilde A^- .
\]
On \(\mathcal H\) the open arm of \(w\) is joined in \(\mathsf F\) to \(P\), and the dual arm to the dual path that follows \(\ell_P\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.62,line width=0.8pt]
\draw[gray!80,line width=0.6pt] (-2,-2) rectangle (2,2);
\draw[ink,line width=1.6pt] (2,1.2) .. controls (1.2,0.8) and (1.2,-0.8) .. (2,-1.2);
\draw[dualc,line width=1.6pt] (2,1.2) .. controls (1.5,1.5) and (-1.2,1.3) .. (-2,1.2);
\draw[dualc,line width=1.6pt] (2,-1.2) .. controls (1.5,-1.4) and (-1.2,-1.3) .. (-2,-1.2);
\draw[ink,line width=1.6pt] (-2,1.2) .. controls (-1.1,0.7) and (-1.1,-0.7) .. (-2,-1.2);
\foreach \p in {(2,1.2),(2,-1.2),(-2,1.2),(-2,-1.2)} \fill \p circle (2pt);
\node[font=\footnotesize] at (0,0.72) {revealed};
\node[ink,font=\small] at (1.05,0) {\(P\)};
\node[ink,font=\small] at (-1.0,0) {\(P'\)};
\draw[gray!80,line width=0.6pt] (7.1,-0.7) rectangle (8.5,0.7);
\fill (7.8,0) circle (2pt) node[above=1pt,font=\small] {\(w\)};
\draw[ink] (1.42,0) -- (7.8,0);
\node[ink,font=\small] at (4.6,-0.35) {\(\beta\)};
\draw[dualc,dashed] (0,1.38) -- (0,2.7) -- (10,2.7) -- (10,-2.7) -- (0,-2.7) -- (0,-1.36);
\draw[dualc,dashed] (7.8,0) -- (10,0);
\node[dualc,font=\small] at (5,3.1) {\(\ell_P\)};
\draw[ink] (-1.38,0) -- (-4,0);
\node[ink,font=\small] at (-2.8,0.35) {\(\beta'\)};
\draw[ink] (-4,-3.6) rectangle (11.5,3.8);
\node[ink,font=\small] at (-3.55,3.4) {\(O\)};
\end{tikzpicture}
\caption{The event \(\mathcal H\) in the case of four petals. Open paths are solid, dual paths are dashed. In \(\omega'\) the petals \(P\) and \(P'\) are joined in the revealed part, and the cluster of the open arm of \(w\) contains the circuit \(O\). In \(\omega\) they are not joined, and this cluster is enclosed by the dual path \(\ell_P\).}
\label{fig:lower}
\end{figure}

\paragraph{Step 4: the values of \(f^\pm\) on \(\mathcal H\).} Consider first \(f^+\). The petals \(P\) and \(P'\) are wired together in \(\xi'\le\zeta'\), so their vertices are joined in the revealed part of \(\omega'\). The cluster of \(p\) or of \(q\) without \(w\) contains the open arm of \(w\), \(P\), \(P'\) and the circuit \(O\) around everything. So \(k_w=1\) by the claim in Section~\ref{sec:thmA}, and \(f^+\ge1-p_c\).

Consider \(f^-\), so the revealed part is that of \(\omega\), and it induces \(\zeta\le\xi\). Let \(\mathcal L\) be the union of the dual paths that follow the curves (b). It is connected, since the paths for two neighbouring petals \(Q\) use the same path to the dual petal between them. For a primal petal \(Q\ne P'\) the set \(\mathcal L\) contains a dual path from the dual petal before \(Q\) to the one after \(Q\). This path divides \(\mathsf F\) into two parts. Let \(\mathsf R_Q\) be the part with \(Q\) on its boundary. It is bounded. Let \(\mathsf E\) be the unbounded component of \(\mathsf F\setminus\mathcal L\). It does not meet any \(\mathsf R_Q\). Suppose that \(k_w=1\). Then by the claim there is an open circuit \(\mathsf C\) that surrounds \(d\) and does not use \(w\), in the cluster of \(p\) or \(q\) formed without \(w\).

\emph{This cluster does not meet \(\mathsf E\).} The points \(p\) and \(q\) lie in \(\mathsf R_P\). An open path that starts there does not cross \(\mathcal L\). It can leave \(\mathsf R_P\) only through a boundary vertex of \(\mathsf F\), into the revealed part, and it can come back into \(\mathsf F\) only at another boundary vertex that is wired to the first one in \(\zeta\), hence in \(\xi\), or at the same vertex. The inner vertices of the dual petals are not wired to other vertices in \(\xi\). So the first vertex belongs to \(P\), and the second one belongs to a primal petal \(Q\) that is wired to \(P\) in \(\xi\). So \(Q\ne P'\), and the path continues in \(\mathsf R_Q\). There the argument can be repeated.

So \(\mathsf C\) does not meet \(\mathsf E\). As \(\mathsf C\) does not use \(w\) and surrounds \(d\), it also surrounds \(f\), and it surrounds the dual arm of \(w\) and the connected set \(\mathcal L\), because an open circuit does not cross dual paths. The set \(\mathsf E\) is connected, unbounded and disjoint from \(\mathsf C\), so it lies in the exterior of \(\mathsf C\). But \(\mathsf F\) is connected, so the closure of \(\mathsf E\) contains a point of \(\mathcal L\), which lies in the interior of \(\mathsf C\). This is a contradiction. Hence \(k_w=-1\) and \(f^-\le-(1-p_c)\). This proves \eqref{eq:H} and Proposition~\ref{prop:lower}. \qed

\section{Smeared charges}
\label{sec:smeared}

\subsection{Densities and patches}

\(\mathsf D(x,r)\) is the Euclidean disc. Fix a smooth radial probability density \(b\) with support in \(\mathsf D(0,\frac1{200K_0})\), \(K_0\) as in (F4), and let \(b_x^T(y)=T^{-2}b((y-x)/T)\). For a face centre \(x\) and \(T\ge T_0\) the \emph{patch} of \((x,T)\) is the set of tiles contained in \(\mathsf D(x,T/(10K_0))\). A loop is \emph{in} a patch if all its tiles are. Let
\[
 L_\pm(T)=\E\,\Pi_\pm(x,T),\qquad\Pi_\pm(x,T)=\prod_{\ell\text{ in the patch of }(x,T)}\cw\bigl(\pm\tfrac\pi8\,b_x^T(\Int\ell)\bigr).
\]
Since \(\lambda+\frac\pi8<\frac{11\pi}{24}<\frac\pi2\), all weights in this product, and all numbers \(\cw(\alpha)\) with \(|\alpha|\le\frac\pi8\), lie in \([m_0,2]\) with \(m_0=\cos\frac{11\pi}{24}>0\). By translation invariance \(L_\pm(T)\) does not depend on \(x\). Let \(T_0\) be so large that all faces that meet the support of \(b_x^T\) have their centres in \(\mathsf D(x,T/(100K_0))\). Then loops in a patch have weight one unless they meet or surround this disc.

We need a simple way to count the other loops. Let \(x_1,\dots,x_k\) have mutual distances at least \(T/4\), and let \(\mathsf E\) be a bounded set with \(\mathsf E\cap\mathsf D(x_i,T/(20K_0))=\emptyset\) for all \(i\). Put \(\sigma=\lfloor T/(2000K_0)\rfloor\) and cover \(\mathsf E\) by boxes \(B(y,\sigma)\), \(y\in Y\), whose centres are at distance at most one from \(\mathsf E\). If \(\mathsf E\subset B(z,\varrho)\) with \(\varrho\ge T\) we can take \(|Y|\le C(\varrho/T)^2\). Let
\begin{equation}
 \label{eq:VE}
 V_{\mathsf E}=\sum_{y\in Y}\Nst(y,\sigma).
\end{equation}
A loop of diameter at least \(T/(25K_0)\) that meets \(\mathsf E\) meets some \(B(y,\sigma)\) and leaves \(B(y,2\sigma)\). So the number of these loops is at most \(V_{\mathsf E}\). The function \(V_{\mathsf E}\) depends only on tiles at distance at most \(T/(200K_0)\) from \(\mathsf E\), and
\begin{equation}
 \label{eq:VEgood}
 \dist\bigl(y,\mathsf D(x_i,\tfrac T{100K_0})\bigr)\ge\tfrac T{25K_0}-2\ge32\sigma\qquad(y\in Y).
\end{equation}

\subsection{The field \texorpdfstring{\(D_\pm^t(w)\)}{D}}

Let \(w\) be a vertex and \(t\ge t_*\), a large constant. Let \(x_1,x_2\) be face centres nearest to \(w+\frac t2\) and \(w+\frac t2\ee^{\ii\pi/4}\), chosen by a rule for \(x_j-w\) that does not depend on \(w\), and let \(x_3,\dots,x_8\) be their images under the quarter turns about \(w\). Put
\[
 \rho_w^t=\frac18\sum_{i=1}^8b_{x_i}^t,\qquad D_\pm^t(w)=\exp\bigl(\pm\ii\pi(h(\rho_w^t)-h(p_w))\bigr),
\]
where \(h(\rho)=\int h\rho\) and \(p_w\) is a primal face at \(w\). Since \(h(p_w)\) is even, \(D_\pm^t(w)=\ee^{\pm\ii\pi h(\rho_w^t)}\). The density \(\rho_w^t\) is invariant under the quarter turns about \(w\). The centres \(x_i\) have mutual distances at least \(t/4\), since \(\sin\frac\pi8>\frac14\). So the patches of \((x_i,t)\) are disjoint, and the patch of \(x_i\) lies in \(B(x_i,t/(10K_0))\), while the other patches lie outside \(B(x_i,t/10)\). Let
\[
 \Pi_\pm=\prod_{i=1}^8\Pi_\pm(x_i,t),\qquad M_\pm(t)=L_\pm(t)^8 .
\]
By \eqref{eq:mix}, applied seven times, \(c\,M_\pm(t)\le\E\,\Pi_\pm\le C\,M_\pm(t)\). For a loop \(\ell\) in one of these patches the corresponding factor is \(\cw(\pm\pi\rho_w^t(\Int\ell))\). By \eqref{eq:Bexp} the weight of any loop in \(\BB(D_\pm^t(w))\) has modulus \(|\cw(\pm\pi\rho_w^t(\Int\ell))|\), because the term \(h(p_w)\) changes the charge by \(0\) or \(\mp\pi\). A loop is \emph{relevant} if \(0<\rho_w^t(\Int\ell)<1\). The other loops have weight \(\pm1\).

\begin{lemma}
\label{lem:relevant}
There is a function \(V\) of the tiles in \(B(w,2t)\) that bounds the number of relevant loops that are not in one of the eight patches, and \(\E[\Pi_\pm\Lambda^V]\le C_\Lambda M_\pm(t)\) for every \(\Lambda\ge1\).
\end{lemma}

\begin{proof}
Let \(V=V_{\mathsf E}\) with \(T=t\) and \(\mathsf E=B(w,t)\setminus\bigcup_i\mathsf D(x_i,t/(20K_0))\). Let \(\ell\) be relevant and not in a patch. Then \(\ell\) meets \(B(w,t)\), since otherwise it surrounds the whole support of \(\rho_w^t\) or no part of it. It meets or surrounds a disc \(\mathsf D(x_i,t/(100K_0))\) and has a point at distance at least \(t/(10K_0)-2\) from \(x_i\). So its diameter is at least \(t/(25K_0)\). If it did not meet \(\mathsf E\), it would be contained in one disc \(\mathsf D(x_j,t/(20K_0))\), hence in a patch. So \(\ell\) is counted by \(V\). For the moments apply Lemma~\ref{lem:charged} to \(W=\Pi_\pm\) with the discs \(\mathsf D(x_i,t/(100K_0))\), then \eqref{eq:VEgood}, Lemma~\ref{lem:tilt} and Hölder's inequality.
\end{proof}

\subsection{Comparison of charges}
\label{ssec:compare}

The Gaussian limit gives the size of a pair of opposite small charges, and Theorem~\ref{thm:nesting} the effect of the loops around one of them. Together they bound the product of \(M_-\) and \(M_+\).

\begin{lemma}
\label{lem:compare}
Let \(0<\tau\le1\) and \(\varepsilon>0\). There is \(C_{\tau,\varepsilon}\) such that for \(0<t\le1\) and \(R\ge R_0(t,\tau,\varepsilon)\)
\begin{equation}
 \label{eq:MM}
 M_-(tR)\,M_+(\tau R)\le C_{\tau,\varepsilon}\,t^{\lambda/\theta-\varepsilon}.
\end{equation}
The function \(R_0\) can be chosen bounded for \(t\) and \(\tau\) in compact subsets of \((0,1]\).
\end{lemma}

\begin{proof}
If we replace \(R\) by \(32R\), \(t\) by \(t/32\) and \(\tau\) by \(\tau/32\), the left side does not change. So we may assume \(t,\tau\le\frac1{32}\). Put \(u=\frac\pi8\), \(T=tR\), \(T'=\tau R\). Let \(x_0\) be a primal face next to the origin and \(x_1\) a face centre next to \(x_0+Re_1\), and
\[
 G=-u\,b_{x_0}^T+u\,b_{x_1}^{T'},\qquad W=\prod_\ell\cw(G(\Int\ell)) .
\]
All charges \(G(\Int\ell)\) are in \([-u,u]\), so the weights are in \([m_0,2]\). By \eqref{eq:Bexp} and \eqref{eq:identity}, \(\E\,W=\Ez\exp(\ii\int hG)\).

\emph{Upper bound.} In macroscopic units \(G\) is a density that converges uniformly, as \(R\to\infty\), to \(g=-ub^t_0+ub^\tau_{e_1}\). By Lemma~\ref{lem:tests}(ii) \(\E\,W\to\exp(-\frac12K(g,g))\), and
\[
 -\tfrac12K(g,g)=\frac1{2\pi\theta}\iint\log|z-z'|\,g(z)g(z')\,\dd z\,\dd z'=\frac{u^2}{2\pi\theta}\,\bigl(\log t+\log\tau+O(1)\bigr).
\]
The same is true along sequences \(t_R\to t\) and \(\tau_R\to\tau\), so the convergence is uniform on compact sets. Hence \(\E\,W\le C\,t^{u^2/(2\pi\theta)}\) for \(R\ge R_0(t,\tau)\).

\emph{Lower bound.} Let \(\Pi=\Pi_-(x_0,T)\,\Pi_+(x_1,T')\). Let \(\mathcal N\) be the set of the loops that surround \(\mathsf D(x_0,T)\) and are contained in \(\mathsf D(x_0,R/8)\), and \(N\) their number. Their weight in \(W\) is \(s=\cw(-u)=\cos(\lambda-u)/\cos\lambda\). Put
\[
 \mathsf E_0=B(x_0,2T)\setminus\mathsf D\bigl(x_0,\tfrac T{20K_0}\bigr),\qquad
 \mathsf E_1=B(x_0,2R)\setminus\Bigl(B(x_0,\tfrac R{16})\cup\mathsf D\bigl(x_1,\tfrac{T'}{20K_0}\bigr)\Bigr),
\]
where \(B(x_0,\cdot)\) is the box about a vertex next to \(x_0\), and let \(V=V_{\mathsf E_0}+V_{\mathsf E_1}\), at the scales \(T\) and \(T'\). We claim that every loop with weight different from one is in one of the two patches, or in \(\mathcal N\), or is counted by \(V\).

Let \(\ell\) have weight \(\ne1\) and suppose that it is in no patch. It does not surround both charged discs \(\mathsf D(x_0,T/(100K_0))\) and \(\mathsf D(x_1,T'/(100K_0))\), and it meets or surrounds one of them, so it meets \(B(x_0,2R)\). Suppose first that it meets or surrounds the second disc. Its diameter is at least \(T'/(25K_0)\), as in the proof of Lemma~\ref{lem:relevant}. It is contained neither in \(B(x_0,R/16)\) nor in \(\mathsf D(x_1,T'/(20K_0))\). As it is connected and meets \(B(x_0,2R)\), it meets \(\mathsf E_1\), and \(V\) counts it. Suppose now that it meets or surrounds only the first disc. If it meets \(\mathsf E_0\), then \(V\) counts it, since its diameter is at least \(T/(25K_0)\). Otherwise it does not meet \(B(x_0,2T)\), since it is not in a patch, and it surrounds this box. Then either \(\ell\in\mathcal N\), or \(\ell\) has a point outside \(\mathsf D(x_0,R/8)\). In the second case it meets \(\mathsf E_1\), because it is connected, meets \(B(x_0,2R)\) and is not contained in \(\mathsf D(x_1,T'/(20K_0))\). Its diameter is at least \(R/8\), and \(V\) counts it. This proves the claim. Consequently
\[
 W\ge\Pi\,s^N\,m_0^V .
\]
The function \(\Pi s^N\) is a product of loop weights as in Lemma~\ref{lem:charged}, with the two charged discs. By \eqref{eq:VEgood}, Lemma~\ref{lem:tilt} and since \(V\) has at most \(C_\tau\) terms, the mean \(\widetilde\E V\) for the law with density \(\Pi s^N/\E[\Pi s^N]\) is at most \(C_\tau\). By Jensen's inequality
\[
 \E\,W\ge\E[\Pi s^N]\;m_0^{\widetilde\E V}\ge c_\tau\,\E[\Pi s^N].
\]
The number \(N\) depends only on tiles in \(\mathsf D(x_0,R/8)\setminus\mathsf D(x_0,T-2)\). The two patches lie in boxes of radii \(T/(10K_0)\) and \(T'/(10K_0)\) about \(x_0\) and \(x_1\). So \eqref{eq:mix}, applied twice, gives \(\E[\Pi s^N]\ge\frac14L_-(T)\,L_+(T')\,\E[s^N]\). Finally \(s\le1/\cos\lambda=2/\sqrt q\) and \(\arccos(s\cos\lambda)=|\lambda-u|\). By Theorem~\ref{thm:nesting},
\[
 \E[s^N]\ge c_\varepsilon\,t^{\gamma+\varepsilon},\qquad\gamma=\frac{(\lambda-u)^2-\lambda^2}{2\pi\theta}=\frac{u^2}{2\pi\theta}-\frac{\lambda u}{\pi\theta},
\]
where the change of the unit of length and of the origin between the two lattices does not matter, since the bound in the theorem is uniform and depends on the ratio of the radii only.

\emph{Conclusion.} The two bounds give \(L_-(tR)L_+(\tau R)\le C_{\tau,\varepsilon}\,t^{\lambda u/(\pi\theta)-\varepsilon}\), and \(\lambda u/(\pi\theta)=\lambda/(8\theta)\). The eighth power is \eqref{eq:MM}, with \(8\varepsilon\) in place of \(\varepsilon\).
\end{proof}

\section{Words and their size}
\label{sec:responses}

\subsection{Letters}

The \emph{letters} are \(\omega_v\), \(S'_w\) and \(D_\pm^t(w)\), \(t\ge t_*\). A letter \(X\) has a centre \(w_X\) (\(v\) or \(w\)), a scale \(t_X\) (\(1\) for \(\omega_v\) and \(S'_w\), \(t\) for \(D_\pm^t(w)\)), and a \emph{target} \(\mathcal T_X\), the tile \(w_X\) in the first two cases and \(B(w,2t)\) in the third. For a word of letters with disjoint targets let
\[
 \langle X_1\cdots X_k\rangle=\E\Bigl[\prod_{i:X_i=\omega_{v_i}}\omega_{v_i}\;\BB\Bigl(\prod_{i:X_i\ne\omega_{v_i}}X_i\Bigr)\Bigr].
\]
By Proposition~\ref{prop:identity} this is \(\Ez[\prod_iX_i]\) with \(U_+(v)\) in place of \(\omega_v\). In particular \(\langle\,\cdots\omega_w\cdots\rangle+\langle\,\cdots S'_w\cdots\rangle\) is the expectation with \(U_-(w)\) at \(w\).

The \emph{size} of \(X\) is \(M_X=1\) for \(\omega_v,S'_w\) and \(M_X=M_\pm(t)\) for \(D_\pm^t(w)\). Its \emph{cost} at radius \(r\) is
\[
 \cost_\omega(r)=\mx(1,r),\qquad\cost_X(r)=M_X\,\pi_2(t_X,r)\quad(X=S'_w,\,D_\pm^t(w)).
\]
For \(D_\pm^t(w)\) let \(\Pi_X=\Pi_\pm\), and let \(V_X=V\) as in Lemma~\ref{lem:relevant}. For \(S'_w\) let \(\Pi_X=1\) and \(V_X=2\). In both cases \(\E[\Pi_X\Lambda^{V_X}]\le C_\Lambda M_X\).

We say that boxes \(B_i=B(w_i,R_i)\) are \emph{admissible} if \(B(w_i,K_0R_i)\cap B_j=\emptyset\) for \(i\ne j\).

\begin{lemma}[Raw bound]
\label{lem:raw}
Let the boxes \(B_i=B(w_{X_i},R_i)\) be admissible and \(\mathcal T_{X_i}\subset B_i\). Then
\[
 |\langle X_1\cdots X_k\rangle|\le C^k\prod_{i=1}^k\cost_{X_i}(R_i).
\]
The same bound holds if \(\prod_iX_i\) is multiplied by a function \(F_0\) of the arrows on \(j\) edges outside the boxes \(B_i\), with an additional factor \(2^j\sup|F_0|\).
\end{lemma}

With \(k=2\) and boxes of radius \(\lfloor x/(4K_0)\rfloor\) this lemma gives the upper bounds in Theorem~\ref{thm:A}(ii). If \(x\) is bounded they are trivial, since \(\pi_2(1,x)\) and \(\mx(1,x)\) are then bounded below. The rest of this section proves the lemma. For the letters \(S'\) and \(D_\pm\) we explore the boxes from the outside. For the letters \(\omega\) we use a coupling from the inside.

\subsection{Exploration of a box}
\label{ssec:explore}

Let \(X\ne\omega_v\) be a letter and \(B(w,R_0)\supset\mathcal T_X\) a box, where \(w\) is a vertex with \(|w-w_X|_\infty\le t\) for some number \(t\ge t_X\). In most cases \(w=w_X\) and \(t=t_X\). Let \(K_1\ge16K_0\) be a constant. Reveal the tiles of the box from the boundary inwards in dyadic steps: after step \(k\ge1\) the tiles in \(A(w;r_k,R_0)\), \(r_k=\lfloor2^{-k}R_0\rfloor\), are known. \emph{Stop} at the first \(r=r_k\ge K_1t\) such that at most two strands cross \(A(w;r,R_0)\). If there is no such \(r_k\), \emph{give up} and reveal the whole box.

If the exploration stops at \(r=r_k\) with \(k\ge2\), then at least four strands cross \(A(w;r_{k-1},R_0)\). So by \eqref{eq:four}, \eqref{eq:mix} and (F5), for every configuration of the tiles outside \(B(w,K_0R_0)\),
\begin{equation}
 \label{eq:stop}
 \PP(\text{stop at }r\mid\cdot\,)\le C\,\mx(r,R_0),\qquad\PP(\text{give up}\mid\cdot\,)\le C\,\mx(t,R_0).
\end{equation}
The event to give up depends only on tiles outside \(B(w,\frac12K_1t)\), if \(R_0\ge2K_1t\). If \(R_0<2K_1t\) we may give up at once, and the second bound still holds.

Suppose that the exploration stops at \(r\). The strands of \(A(w;r,R_0)\) that end on \(\partial B(w,r)\) either have both ends there or are crossing strands, and there are zero or two of the latter. Whatever the tiles in \(B(w,r)\) are, their arcs join these ends in pairs. So every strand with both ends on \(\partial B(w,r)\) becomes a part of a loop contained in \(B(w,R_0)\) or of the connection between the two crossing strands, and the two crossing strands are always joined to each other. We say that the loop through the two crossing strands is \emph{transmitted}. The loops that are not contained in \(B(w,R_0)\) are therefore determined by the revealed tiles and the tiles outside \(B(w,R_0)\), except for the course of the transmitted loop inside the box.

This course is irrelevant for other letters. Let \(\ell\) be the transmitted loop. A change of its course inside the box is a homotopy with fixed ends in the simply connected set \(B(w,R_0)\). So the position of a point outside the box, inside or outside of \(\ell\), does not change. For the same reason \(\kappa_\ell\) does not depend on the tiles in \(B(w,r)\): a tile of \(\ell\) outside the box has a bank of each colour, and whether the bank lies inside \(\ell\) is not changed. The loops contained in the box do not surround any point outside of it and give a factor one if no letter is affected by them.

\paragraph{Conditional independence.} Suppose that several disjoint boxes are explored in this way, and let \(\mathcal F\) be the information given by all revealed tiles and all tiles outside the boxes. The number of loops that visit the unrevealed tiles is a sum of numbers which each depend on the tiles in one stopped box \(B(w_i,r_i)\) and on \(\mathcal F\), plus a number that depends on \(\mathcal F\) only. By \eqref{eq:looplaw}, given \(\mathcal F\) the configurations inside the stopped boxes are independent, and each of them has the conditional law of \(\PP\) in \(B(w_i,r_i)\) given the tiles outside \(B(w_i,r_i)\). We denote it by \(\PP^\zeta\) and its expectation by \(\E^\zeta\), where \(\zeta\) stands for the configuration outside this one box.

\paragraph{Responses.} Let \(Y=\kappa_\ell\xi_\ell\) for the transmitted loop \(\ell\). This is the height of its dual bank minus the height of its primal bank. For fixed tiles let \(\BB'(X)\) be the sum over the orientations of the loops contained in \(B(w,R_0)\), with their weights. This turns \(X\) into a function of \(Y=\pm1\), or a number if there is no transmitted loop. We write its mean over the tiles in \(B(w,r)\) as
\[
 \resp(X)=\E^\zeta[\BB'(X)]=\mathfrak A+\mathfrak BY,\qquad|\resp(X)|:=|\mathfrak A|+|\mathfrak B|,
\]
with \(\mathfrak B=0\) if there is no transmitted loop. We call it the \emph{response} of \(X\). It is a function of \(\mathcal F\).

At fixed tiles the factors of the relevant loops in a patch are those in \(\Pi_\pm\), and all other loops have a factor at most \(2\). So the coefficients of \(1\) and \(Y\) in \(\BB'(X)\) are at most \(2\,\Pi_X2^{V_X}\).

\subsection{The mean of a letter}

In the case of independent bonds the part of the response from configurations in which no arc visits the target vanishes, because the quarter turn preserves the law of the tiles in the box. Under \(\PP^\zeta\) this is false. But it is true for the plane law, and the difference between the two laws is controlled by the mixing rate.

For \(\varrho\ge2t_X\) let \(\mathcal N_X^\varrho\) be the event that no arc of \(B(w_X,\varrho)\) visits \(\mathcal T_X\). The complement requires two strands that cross \(A(w_X;2t_X,\varrho)\). By \eqref{eq:mix}, \eqref{eq:mixcond} and Lemma~\ref{lem:relevant}, applied to the tiles in \(B(w_X,2t_X)\) and those outside \(B(w_X,2K_0t_X)\),
\begin{equation}
 \label{eq:unresolved}
 \E_0\bigl[\Pi_X2^{V_X};(\mathcal N_X^\varrho)^c\bigr]\le C\,M_X\,\pi_2(t_X,\varrho)\qquad\text{for }\E_0=\E\text{ and for }\E_0=\E^\zeta\text{ if }\varrho\le r .
\end{equation}

\begin{lemma}
\label{lem:zeromean}
Let \(X=S'_{w_X}\) or \(X=D_\pm^{t_X}(w_X)\), and suppose that the exploration of \(B(w,R_0)\) stops at \(r\). Let \(2t_X\le\varrho\le r/(4K_0)\). Then
\[
 \bigl|\E^\zeta[\BB'(X);\mathcal N_X^\varrho]\bigr|\le C\,M_X\,\pi_2(t_X,r)\Bigl(\frac\varrho r\Bigr)^{\varepsilon_0},\qquad|\resp(X)|\le C\,M_X\,\pi_2(t_X,r).
\]
\end{lemma}

\begin{proof}
A loop that does not visit \(\mathcal T_X\) gives a factor one: for \(S'_w\) this is clear, and for \(D_\pm^t(w)\) it surrounds the whole support of \(\rho_w^t\) together with \(p_w\), or no part of it. On \(\mathcal N_X^\varrho\) all loops that visit \(\mathcal T_X\) are contained in \(B(w_X,\varrho)\). So \(\BB'(X)=\BB(X)\) is there a function of the tiles in \(B(w_X,\varrho)\), a number without \(Y\).

\emph{The plane law.} A quarter turn about \(w_X\) preserves \(\mathcal N_X^\varrho\) and the law of the tiles under \(\PP\), and it changes the sign of \(\BB(X)\). For \(S'_w\) we have \(\BB(X)=2\eta\tan\lambda\,\kappa(w)\) by \eqref{eq:kappaw}, and the quarter turn exchanges the colours. For \(D_\pm^t(w)\) the density \(\rho_w^t\) is invariant, and \(p_w\) is replaced by a dual face \(d\) at \(w\). Since \(h(d)-h(p_w)\) is odd, this gives a factor \(-1\) for every orientation of the loops. So \(\E[\BB(X);\mathcal N_X^\varrho]=0\).

\emph{The difference.} We may assume that \(\varrho=2^nt_X\) with \(n\ge1\), after a change of \(t_X\) by a bounded factor in the definition of the first box. For \(u=2^mt_X\), \(1\le m\le n\), let \(f_u=\BB(X)\) on \(\mathcal N_X^u\setminus\mathcal N_X^{u/2}\), where \(\mathcal N_X^{t_X}=\emptyset\), and \(f_u=0\) elsewhere. Then \(f_u\) is a function of the tiles in \(B(w_X,u)\), and \(\BB(X)\one_{\mathcal N_X^\varrho}=\sum_uf_u\). By \eqref{eq:unresolved}, \(\E|f_u|\le CM_X\pi_2(t_X,u)\). By \eqref{eq:relmix}, with the box \(B(w_X,r-t)\subset B(w,r)\), and by \eqref{eq:gain} and \eqref{eq:quasi},
\[
 \bigl|\E^\zeta f_u-\E f_u\bigr|\le C\,\mx(u,r)\,M_X\,\pi_2(t_X,u)\le C\,M_X\Bigl(\frac ur\Bigr)^{\varepsilon_0}\pi_2(u,r)\,\pi_2(t_X,u)\le C\,M_X\Bigl(\frac ur\Bigr)^{\varepsilon_0}\pi_2(t_X,r).
\]
Sum over \(u\). This gives the first claim, since \(\sum_u\E f_u=0\). For the second claim let \(\varrho\) be comparable to \(r/(4K_0)\) and use \eqref{eq:unresolved} for the complement of \(\mathcal N_X^\varrho\).
\end{proof}

This lemma is the only place where the power gain \eqref{eq:gain} enters the estimate of a single letter \(S'\) or \(D_\pm\).

\subsection{The influence of one bond}

\begin{lemma}
\label{lem:onebond}
Let \(v\) be a vertex and \(R\ge1\). Let \(\Phi\) be a bounded function of the tiles outside \(B=B(v,R)\) and of the pairing \(\pi\) of the ends of the outer strands on \(\partial B\) that is induced by the arcs of \(B\). Then almost surely
\[
 \bigl|\E[\omega_v\Phi\mid\text{tiles outside }B]\bigr|\le C\,\mx(1,R)\,\sup_\pi|\Phi| .
\]
\end{lemma}

\begin{proof}
Let \(o\) be the configuration outside \(B\), \(\nu\) the law of the tiles in \(B\) under \(\PP\), and \(\nu_o\) their conditional law given \(o\). By \eqref{eq:looplaw}, \(\nu_o(\sigma)\) is \(\sqrt q\) to the number of loops of \(\sigma\) inside \(B\), times a function of the pairing \(\pi(\sigma)\) and \(o\). The average over \(o\) has the same form. So \(\nu_o=\mathsf d_o\,\nu\) with a density \(\mathsf d_o\) that is a function of \(\pi\) only. Hence
\[
 \E[\omega_v\Phi\mid o]=\int\omega_v\,\mathsf G\,\dd\nu=\tfrac12\bigl(\E\,\mathsf G(\omega^+)-\E\,\mathsf G(\omega^-)\bigr),\qquad\mathsf G=\Phi\,\mathsf d_o,
\]
where \(\omega^+\) and \(\omega^-\) have the law \(\nu\) conditioned on \(v\) being open, respectively closed. Here we used \(\PP(\omega_v=1)=\frac12\).

Let \(n=10\), and let \(N\) be comparable to \(R/K_0\) with \(\Lambda_N(v)\subset B(v,R/K_0)\). If \(R\) is so small that this is not possible with \(N>4n\), the claim is trivial. Couple \(\omega^-\le\omega^+\) as follows. In \(\Lambda_n(v)\) use any increasing coupling. Then run the procedure of Theorem~\ref{thm:DM} in \(\Lambda_N(v)\setminus\Lambda_n(v)\) for the free and the wired boundary condition on \(\partial\Lambda_n(v)\), and use the same variables for \(\omega^-\) and \(\omega^+\). If the partitions of \(\partial\Lambda_N(v)\) that are induced for the free and the wired condition agree, then those induced by \(\omega^-\) and \(\omega^+\) agree too. In this case choose the same tiles for \(\omega^-\) and \(\omega^+\) outside \(\Lambda_N(v)\). Then both induce the same pairing on \(\partial B\), and \(\mathsf G(\omega^+)=\mathsf G(\omega^-)\). Otherwise, an event of probability at most \(C\,\mx(n,N)\le C\,\mx(1,R)\), complete them independently. Given the configuration \(\sigma'\) of \(\omega^\pm\) in \(\Lambda_N(v)\), the mean of \(\mathsf d_o(\omega^\pm)\) is \(\nu_o(\sigma')/\nu(\sigma')\le\frac32\), by \eqref{eq:mix}. So the contribution of this event is at most \(2\cdot\frac32\,C\,\mx(1,R)\sup|\Phi|\).
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:raw}]
Explore the boxes of all letters \(X_i\ne\omega\), with \(w=w_{X_i}\) and \(t=t_{X_i}\), and let \(\mathcal F\) be the information as above. It determines the letters \(\omega_{v_i}\). Let
\[
 \overline\Phi=\E\Bigl[\BB\Bigl(F_0\prod_{X_i\ne\omega}X_i\Bigr)\Bigm|\mathcal F\Bigr].
\]
This is the sum over the orientations of the remaining loops of the product of \(F_0\), the responses \(\mathfrak A_i+\mathfrak B_iY_i\) of the stopped boxes, the letters in the boxes that gave up, and the weights of these loops. It is multilinear in the responses. We count the loops for which the factor is not \(\pm1\): at most one for each stopped box, at most two for each \(S'_w\) in a box that gave up, the relevant loops for each \(D_\pm^t(w)\) in a box that gave up, and at most \(j\) for \(F_0\). The moduli of the two weights of a loop add up to \(1/\cos\lambda<2\). With Lemma~\ref{lem:zeromean} this gives
\begin{equation}
 \label{eq:Phibar}
 |\overline\Phi|\le2^j\sup|F_0|\prod_{X_i\ne\omega}g_i,\qquad g_i=\begin{cases}CM_{X_i}\pi_2(t_{X_i},r_i)&\text{if the box stopped at }r_i,\\C\,\Pi_{X_i}2^{V_{X_i}}&\text{if it gave up.}\end{cases}
\end{equation}
The function \(g_i\) depends on the tiles in \(B_i\) only.

\emph{The letters \(\omega\).} Let \(v\) be the vertex of one of them and \(B\) its box. For fixed tiles outside \(B\), the function \(\overline\Phi\) depends on the tiles in \(B\) only through the pairing \(\pi\) on \(\partial B\). Indeed, loops contained in \(B\) do not visit a target or an edge of \(F_0\) and do not surround one. The stopping radii depend on the tiles in the other boxes. A change of the tiles in \(B\) that keeps \(\pi\) keeps all pairings outside, hence the laws \(\PP^\zeta\) in the stopped boxes, and it changes the course of the other loops only by a homotopy inside \(B\). By Lemma~\ref{lem:onebond}
\[
 \Phi_1=\E[\omega_v\overline\Phi\mid\text{tiles outside }B]\quad\text{satisfies}\quad|\Phi_1|\le C\,\mx(1,R)\,2^j\sup|F_0|\prod g_i .
\]
The function \(\Phi_1\) depends on the tiles in the box of any other letter \(\omega\) again only through their pairing, because the conditional law in \(B\) depends on the outside only through the pairing of the ends on \(\partial B\) by the outer strands. So the lemma can be applied to the letters \(\omega\) one after the other. This gives
\[
 |\langle F_0X_1\cdots X_k\rangle|\le2^j\sup|F_0|\prod_{X_i=\omega}C\,\mx(1,R_i)\;\E\prod_{X_i\ne\omega}g_i .
\]

\emph{The other letters.} The boxes are admissible, so by \eqref{eq:mix} the last expectation is at most \(\prod_i\frac32\E g_i\). By \eqref{eq:stop}, \eqref{eq:gain} and \eqref{eq:quasi}, and since the event to give up depends on tiles outside \(B(w_{X_i},\frac12K_1t_{X_i})\) while \(\Pi_X2^{V_X}\) depends on those in \(B(w_{X_i},2t_{X_i})\), \(\E g_i\) is at most
\[
 CM_X\Bigl(\sum_r\mx(r,R_i)\,\pi_2(t_X,r)+\mx(t_X,R_i)\Bigr)\le CM_X\,\pi_2(t_X,R_i)\sum_r(r/R_i)^{\varepsilon_0},
\]
where \(r\) runs over the numbers \(\lfloor2^{-k}R_i\rfloor\). The last sum is bounded.
\end{proof}

\subsection{One marked arc}
\label{ssec:onearc}

Let \(X=S'_w\) or \(X=D_\pm^t(w)\). Let \(B\supset\mathcal T_X\) be a box, and suppose that exactly one arc \(\gamma\) of \(B\) visits \(\mathcal T_X\). Let \(Y_\gamma=\pm1\) be the height of the dual bank of \(\gamma\) minus the height of its primal bank. Sum over the orientations of the loops contained in \(B\).

\emph{The letter \(D_\pm^t(w)\).} Take heights relative to the primal bank of \(\gamma\), which has an even height. The other arcs do not visit \(\mathcal T_X\), and a loop in \(B\) does not surround \(\gamma\). So the height of a face in \(\mathcal T_X\) is \(Y_\gamma\) if it lies on the dual side of \(\gamma\), and \(0\) otherwise, plus the contributions of the loops in \(B\) around it. Let \(\mathsf u\) be the \(\rho_w^t\)-mass of the dual side of \(\gamma\), and let \(\mathcal W=\prod\cw(\pm\pi\rho_w^t(\Int\ell))\) over the loops in \(B\) that visit \(\mathcal T_X\). Then \(D_\pm^t(w)\) becomes \(\mathcal W\,\ee^{\pm\ii\pi\mathsf uY_\gamma}=\mathfrak a+\mathfrak b\,Y_\gamma\) with
\begin{equation}
 \label{eq:abD}
 \mathfrak a=\mathcal W\cos\pi\mathsf u,\qquad\mathfrak b=\pm\ii\,\mathcal W\sin\pi\mathsf u,\qquad|\mathfrak a|+|\mathfrak b|\le2\,\Pi_\pm2^V .
\end{equation}

\emph{The letter \(S'_w\).} If both strands of the tile \(w\) belong to \(\gamma\), then \(\Ss_w=Y_\gamma\). If one of them belongs to a loop \(\ell\) in \(B\), then \(\Ss_w=\frac12(Y_\gamma+\kappa_\ell\xi_\ell)\). Since \(\BB(\xi_\ell)=\ii\tan\lambda\), \(S'_w\) becomes \(\mathfrak a+\mathfrak bY_\gamma\) with
\begin{equation}
 \label{eq:abS}
 (\mathfrak a,\mathfrak b)=(0,-2\ii\eta)\quad\text{or}\quad(\mathfrak a,\mathfrak b)=(\eta\tan\lambda\,\kappa_\ell,-\ii\eta).
\end{equation}

A quarter turn about \(w\) exchanges the colours and the two banks. So \(\mathsf u\) becomes \(1-\mathsf u\), \(\mathcal W\) does not change, and \(\kappa_\ell\) changes sign. Hence
\begin{equation}
 \label{eq:turn}
 \mathfrak a\mapsto-\mathfrak a,\qquad\mathfrak b\mapsto\mathfrak b\qquad\text{under a quarter turn about }w.
\end{equation}
In the same way \(\mathfrak b\) is invariant under every translation by a vector of \(\Z^2\), even or odd, if the letter is moved along: an odd translation exchanges the colours, and \(\sin\pi(1-\mathsf u)=\sin\pi\mathsf u\). The numbers \(\mathfrak b\) are in \(\ii\R\).

\section{Forgetting the start of an arc}
\label{sec:forget}

Far away from its target, a letter \(S'_w\) or \(D_\pm^t(w)\) acts through one arc, with the coefficient \(\mathfrak b\) of Section~\ref{ssec:onearc}. In this section we show that the law of the continuation of the arc does not depend on the letter, up to an error that is a power of the ratio of scales. So the influence of the letter is given by one number.

That arms forget their start, with an error that is a power of the ratio of scales, is known. For two arms and \(1\le q<4\), \cite[Proposition 6.2]{OA-NOM} couples different starts through an annulus with exactly two crossing strands. That statement concerns probabilities. We need a version with the signed coefficients \(\mathfrak b\), with letters at different scales, and for the conditional laws \(\PP^\zeta\), and we give a complete proof. The unrefereed manuscript \cite{OA-NOM} is not used here.

\subsection{Setting}
\label{ssec:setting}

Fix a vertex \(w\), \(t\ge1\) and \(s\ge K_1t\), where \(K_1\) is a large constant that will be increased several times. Let \(\PP_0\), with expectation \(\E_0\), be either the plane law \(\PP\), or the conditional law of \(\PP\) given some configuration of the tiles outside a box \(B(w,r)\) with \(r\ge4K_0s\). By \eqref{eq:mix} and \eqref{eq:mixcond} all estimates below hold with the same constants in both cases.

Let \(X\) be a letter \(S'_{w_X}\) or \(D_\pm^{t_X}(w_X)\) with \(|w_X-w|_\infty\le t\) and \(t_X\le t\). So \(\mathcal T_X\subset B(w,3t)\). Put \(l_0=\lceil t^{3/4}s^{1/4}\rceil\). Let \(\mathcal U_X\) be the event that exactly one arc of \(B(w,l_0)\) visits \(\mathcal T_X\). This arc is called \(\gamma\), and \(\mathfrak b_X\) is its coefficient \(\mathfrak b\) for \(B=B(w,l_0)\).

For an arc \(\gamma\) of a box \(B(w,l)\) let \(e(\gamma)\) be the smallest integer \(l'\) such that the loop of \(\gamma\) is contained in \(B(w,l')\). For \(l'\ge l\) we say that \(\gamma\) \emph{reaches} \(l'\), and write \(\gamma\to l'\), if \(l'<e(\gamma)\). Then the maximal piece of the loop in \(B(w,l')\) that contains \(\gamma\) is an arc of \(B(w,l')\), which we call the continuation of \(\gamma\) in \(B(w,l')\).

On \(\mathcal U_X\) the coefficient \(\mathfrak b\) of the continuation in a larger box is the same \(\mathfrak b_X\). Indeed no other arc of \(B(w,l_0)\) visits the target, so the pieces of loops in the target and the loops to which they belong are the same for the larger box.

If \(\gamma\to l'\), then two strands cross \(A(w;l,l')\), and the banks of the continuation of \(\gamma\) are an open and a dual arm. So by \eqref{eq:mixcond}, for every configuration \(\zeta\) of the tiles in \(B(w,l)\) and \(l\le l'\le s\),
\begin{equation}
 \label{eq:reachup}
 \PP_0(\gamma\to l'\mid\zeta)\le C\,\pi_2(l,l').
\end{equation}

\subsection{Extension of an arc}

For \(l\ge1\) put \(R_2=16K_0l\) and \(R_3=K_3R_2\), with a constant \(K_3\ge K_0\) that is chosen below. Let \(A_l=A(w;R_2,R_3)\). Let
\[
 T_1=w+[12K_0l,16K_0l]\times[-K_0l,K_0l],\qquad Z_1=w+[12K_0l,13K_0l]\times[-K_0l,K_0l],
\]
and let \(T_2,Z_2\) be their images under the reflection \(x_1-w_1\mapsto w_1-x_1\). Let \(F_1\) be the event that an open path in \(Z_1\) joins the bottom to the top of \(Z_1\) and is joined to \(\partial B(w,R_3)\) by an open path in \(T_1\cup A_l\). Let \(F_2\) be the same event for dual paths with \(Z_2\) and \(T_2\cup A_l\).

\begin{lemma}[Extension]
\label{lem:extension}
One can choose \(K_3\) such that the following holds for every \(\PP_0\) as above. Let
\[
 q_l(\xi)=\PP_0\bigl(F_1\cap F_2\mid\xi\bigr)\,\one_{\{\text{exactly two strands cross }A_l\}},
\]
where \(\xi\) is the configuration in \(A_l\). For every \(\vartheta\in(0,1)\) there are \(c_\vartheta>0\) and \(l_\vartheta\) with these properties.
\begin{itemize}
\item[(a)] Let \(l\ge l_\vartheta\), \(R_3\le s\), and let \(\zeta\) be a configuration of the tiles in \(B(w,l)\) with an arc \(\gamma\) such that \(\PP_0(\gamma\to12l\mid\zeta)\ge\vartheta\). Let \(G_l\) be the event that exactly two strands cross \(A_l\) and that both belong to the continuation of \(\gamma\) in \(B(w,R_3)\). Then \(\PP_0(G_l\mid\zeta,\xi)\ge c_\vartheta\,q_l(\xi)\) for almost every \(\xi\).
\item[(b)] Let \(l\ge l_\vartheta\) and \(2R_3\le s\). Let \(\mathcal V_s\) be the event that exactly two strands cross \(A_l\) and that these two strands, if they are joined to each other by the tiles of \(B(w,R_2)\), do not belong to a loop contained in \(B(w,s)\). This event depends on the tiles outside \(B(w,R_2)\) only, and \(\E_0[q_l\one_{\mathcal V_s}]\ge c\,\pi_2(l,s)\) with \(c>0\) that does not depend on \(\vartheta\).
\end{itemize}
\end{lemma}

\begin{proof}
\emph{Step 1: exit points.} Let \(\Diamond\) be the set of tiles \(v\) with \(|v-w|_1\le10l\). Its boundary follows four lines parallel to the bonds, up to distance one, and \(B(w,l)\subset\Diamond\subset B(w,10l)\). Given \(\zeta\), follow the loop of \(\gamma\) from each of the two ends of \(\gamma\) outwards until it leaves \(\Diamond\) for the first time. If \(\gamma\to12l\) this gives two disjoint strands \(\lambda,\lambda'\) in \(\Diamond\), which end at points \(e,e'\in\partial\Diamond\). Let \(\delta_1\le1/K_0\) and \(0<\delta\le\frac18\delta_1\). We call \((\lambda,\lambda')\) \emph{good} if \(e\) has distance at least \(\delta_1l\) from the corners of \(\Diamond\), and if exactly one strand contained in \(\lambda\cup\lambda'\) crosses the half annulus \(\{\delta l\le|x-e|\le\frac14\delta_1l\}\cap\Diamond\).

We claim that for \(\delta_1\) and then \(\delta\) small, depending on \(\vartheta\), the \(\PP_0(\,\cdot\mid\zeta)\)-probability that \(\lambda,\lambda'\) exist and are not good is at most \(\frac12\vartheta\). If \(e\) is close to a corner, then a bank of \(\lambda\) joins the disc of radius \(2\delta_1l\) around the corner to distance \(l\). By \eqref{eq:onearm} this has probability at most \(C\delta_1^c\). If two or more strands cross the half annulus at \(e\), then between them and on both sides of them there are at least three arms of alternating colours in the half annulus. Choose at most \(C/\delta\) points on \(\partial\Diamond\) with spacing \(\delta l\). The discs of radius \(\delta_1l\) around these points have distance at least \(3l\) from \(B(w,l)\). So by \eqref{eq:mix} their configurations have, given \(\zeta\), at most \(3\) times the probability under \(\PP\). By (F6) for the half annuli of radii \(2\delta l\) and \(\frac18\delta_1l\) around these points, the probability is at most \(C\delta^{-1}(\delta/\delta_1)^2\). This proves the claim. So \((\lambda,\lambda')\) exists and is good with conditional probability at least \(\frac12\vartheta\), given \(\zeta\). This event depends on the tiles in \(\Diamond\subset B(w,10l)\), and \(\xi\) on tiles outside \(B(w,16K_0l)\). So by \eqref{eq:mix} its conditional probability given \(\zeta\) and \(\xi\) is at least \(\frac16\vartheta\).

\emph{Step 2: leaving \(\Diamond\).} Fix \(\zeta\), \(\xi\) and a good pair \((\lambda,\lambda')\). They reveal the tiles in \(B(w,l)\), in \(A_l\), and those visited by \(\lambda\) and \(\lambda'\). All other tiles are called unvisited. Let \(\mathsf M=\mathsf D(e,\frac14\delta_1l)\), and let \(\phi\) be the polar angle around \(e\), with \(0<\phi<\pi\) outside \(\Diamond\), up to the error of size one in the position of \(\partial\Diamond\). Let \(\lambda^*\) be the last piece of \(\lambda\), from its last visit to \(\partial\mathsf M\) to \(e\). Since the pair is good, no other part of \(\lambda\cup\lambda'\) meets the disc \(\mathsf D(e,\delta l)\). Let \(\rho\) be the ray \(\phi=\frac\pi2\) from \(e\) to \(\partial\mathsf M\). The curves \(\lambda^*\) and \(\rho\) meet only at \(e\), and they cut \(\mathsf M\) into two Jordan domains. Let \(O_+\) be the one that contains the sector \(\frac\pi2<\phi<\pi\) outside \(\Diamond\), and \(O_-\) the other one. They lie on different sides of \(\lambda^*\). Assume that \(O_+\) is on the side of the open bank of \(\lambda^*\) and \(O_-\) on the side of the dual bank. The other case is a reflection.

Let \(a=\frac14\delta l\), and let \(Q\) be the set of the tiles in the slit annulus
\[
 \{a\le|x-e|\le3a\}\setminus\{\tfrac{5\pi}{16}<\phi<\tfrac{11\pi}{16}\} .
\]
Let \(U_+\) and \(U_-\) be the sets of the unvisited tiles of \(Q\) in \(O_+\) and in \(O_-\). For large \(l\) no tile of \(Q\) meets \(\rho\), and an unvisited tile in \(\mathsf D(e,\delta l)\) does not meet \(\lambda^*\). So \(U_+\cup U_-\) are all unvisited tiles of \(Q\). Let \(S_+\) be the set of the primal vertices of \(Q\) in the sector \(\frac{3\pi}4\le\phi\le\frac{5\pi}6\) and \(T_+\) the set of those in the sector \(\frac\pi6\le\phi\le\frac\pi4\). Let \(\Gamma_+\) be the set of the vertices of the open bank of \(\lambda^*\). We check the assumptions of Lemma~\ref{lem:attach} for \(Q\), \(S_+\), \(T_+\), \(U_+\), \(\Gamma_+\).

\emph{The probability in \(Q\).} The set \(Q\) is connected and contains a chain of boundedly many rectangles, parallel to the primal lattice and at distance at least \(ca\) from the boundary of \(Q\), from \(S_+\) through \(\Diamond\) to \(T_+\). By (F1) and (F2), \(\phi^0_Q\) gives probability at least a constant \(c_1\) to an open path in \(Q\) from \(S_+\) to \(T_+\).

\emph{Condition (i).} A path in \(Q\) from \(S_+\) to \(T_+\) starts in \(O_+\) and ends in \(O_-\), and it does not meet \(\rho\). So it meets \(\lambda^*\), and this is possible only in a visited tile. Let \(x\) be the vertex of the path before the first bond in a visited tile \(T\). All bonds before \(x\) belong to \(U_+\), and \(x\in O_+\). The vertex \(x\) belongs to the open bank of \(\lambda^*\). To see this, let first \(T\) be open. Then both primal corners of \(T\) belong to the open bank of every strand in \(T\). Let \(T\) be closed. Each of its strands cuts off one primal corner, and this corner belongs to its open bank. If \(x\) were not cut off by a strand of \(\lambda^*\), then \(x\) could be joined inside \(T\), without crossing \(\lambda^*\), to the dual side of the strand of \(\lambda^*\) in \(T\). As \(T\) does not meet \(\rho\), \(x\) would not lie in \(O_+\), a contradiction.

\emph{Condition (ii).} Let \(x\) be a common vertex of a bond of \(U_+\) and a bond of \(Q\setminus U_+\). Then \(x\in O_+\), because strands do not pass through vertices. The second bond is not in \(U_-\), so its tile is visited, and \(x\in\Gamma_+\) by the argument above.

\emph{The wiring.} Two consecutive vertices of the open bank of \(\lambda^*\) are equal or joined by an open bond in a visited tile. So all vertices of \(\Gamma_+\) are joined outside \(U_+\).

By the lemma, given \(\zeta,\xi,\lambda,\lambda'\) and any configuration of the unvisited tiles outside \(U_+\), an open path in \(U_+\) joins \(S_+\) to the open bank of \(\lambda^*\) with probability at least \(c_1\). In the same way a dual path in \(U_-\) joins \(S_-\), the set of the dual vertices of \(Q\) in the sector \(\frac\pi6\le\phi\le\frac\pi4\), to the dual bank of \(\lambda^*\).

\emph{Step 3: corridors.} An open path in \(\{\frac a2\le|x-e|\le4a,\ \frac{5\pi}6\le\phi\le\frac{11\pi}{12}\}\) from the inner to the outer circle meets every open path in \(U_+\) from \(S_+\) to \(\Gamma_+\), because the latter must leave the sector \(\frac\pi2<\phi<\frac{11\pi}{12}\) between the two circles. In the same way for dual paths and the sector \(\frac\pi{12}\le\phi\le\frac\pi6\). The set \(B(w,12K_0l)\setminus\Diamond\) is an annulus of width at least \(l\). So there are two disjoint curves in it, one from the point \(|x-e|=4a\), \(\phi=\frac{7\pi}8\) to the left side of \(Z_1\) and one from the point \(|x-e|=4a\), \(\phi=\frac\pi8\) to the right side of \(Z_2\). They may wind around \(\Diamond\). They can be thickened to disjoint corridors that are covered by a number \(C_\vartheta\) of rectangles of size at least \(c_\vartheta l\), and which inside \(\mathsf M\) stay in \(O_+\setminus\Diamond\) and in \(O_-\setminus\Diamond\). Let \(\mathcal U^+\) be the union of \(U_+\), the first sector, the first corridor and \(T_1\), and \(\mathcal U^-\) the union of \(U_-\), the second sector, the second corridor and \(T_2\). These sets are disjoint and contain unvisited tiles only. Let \(\widetilde A^+\) be the event that an open path starts at the open bank of \(\lambda^*\), runs through \(U_+\), the sector and the corridor, and crosses \(Z_1\) from the left to the right side. Let \(\widetilde A^-\) be the same event for dual paths, the dual bank and \(Z_2\). By Step 2, (F1) and (F2), \(\widetilde A^\pm\) has conditional probability at least \(c'_\vartheta\) given all tiles outside \(\mathcal U^\pm\).

\emph{Step 4: proof of (a).} Given \(\xi\), the event \(F_1\) depends on the tiles in \(T_1\subset\mathcal U^+\) and is increasing, and \(F_2\) depends on those in \(T_2\subset\mathcal U^-\) and is decreasing. By Lemma~\ref{lem:colours}
\[
 \PP_0\bigl(F_1\cap F_2\cap\widetilde A^+\cap\widetilde A^-\mid\zeta,\xi,\lambda,\lambda'\bigr)\ge(c'_\vartheta)^2\,\PP_0\bigl(F_1\cap F_2\mid\zeta,\xi,\lambda,\lambda'\bigr).
\]
The condition \(\zeta,\lambda,\lambda'\) concerns tiles in \(B(w,10l)\), while \(T_1,T_2\) and \(A_l\) lie outside \(B(w,12K_0l-1)\). By \eqref{eq:mix} the conditional law of the tiles in \(T_1\cup T_2\cup A_l\) given \(\zeta,\lambda,\lambda'\) and the unconditional one differ by a density between \(\frac13\) and \(3\). So the last probability is at least \(\frac19\,\PP_0(F_1\cap F_2\mid\xi)\). With Step 1 we get a lower bound \(c_\vartheta q_l(\xi)\) for the conditional probability, given \(\zeta\) and \(\xi\), that all these events occur, if exactly two strands cross \(A_l\).

Assume that they occur. The open path through \(Z_1\) from left to right meets the one from the bottom to the top. So the open bank of the loop of \(\gamma\) is joined to \(\partial B(w,R_3)\) by an open path in this box, and in the same way for the dual bank. If the loop of \(\gamma\) were contained in the box, one of its banks would lie inside the loop and could not be joined to \(\partial B(w,R_3)\). So \(\gamma\to R_3\), and the continuation of \(\gamma\) contains two strands that cross \(A_l\). These are the only ones, and \(G_l\) occurs. This proves (a).

\emph{Step 5: proof of (b).} Let \(\mathcal H\) be the event that an open path crosses \(Z_1\) from the bottom to the top and is joined to \(\partial B(w,s)\) by an open path in \(T_1\cup A(w;R_2,s)\), and that the same holds for dual paths with \(Z_2,T_2\). We show \(\PP_0(\mathcal H)\ge c_2\pi_2(R_2,s)\). By \eqref{eq:mixcond} it is enough to do this for \(\PP\). Let \(n=2R_2\), so \(B(w,R_2)\subset\Lambda_n(w)\) and \(\Lambda_{2n}(w)\subset B(w,9R_2)\subset B(w,s)\). Let \(\mathcal A\) be the event that a strand joins \(\partial B(w,s)\) to \(\partial\Lambda_n(w)\) in \(B(w,s)\setminus\Lambda_n(w)\). It occurs if two strands cross \(A(w;R_2,s)\), so \(\PP(\mathcal A)\ge\pi_2(R_2,s)\). On \(\mathcal A\) a strand joins \(\partial B(w,s)\) to \(\partial\Lambda_{2n}(w)\). This event depends on the tiles outside \(\Lambda_{2n}(w)\) only and has probability at most \(C\pi_2(R_2,s)\). Moreover, on \(\mathcal A\) the inner flower domain \(\mathsf F'\) on \(\Lambda_n(w)\), explored from \(\Lambda_{2n}(w)\) as in Section~\ref{ssec:couplings}, exists. As in Step 3 of Section~\ref{sec:lower}, \eqref{eq:flower} gives an \(\eta>0\), which depends on \(q\) only, such that with probability at least \(\frac12\PP(\mathcal A)\) the event \(\mathcal A\) occurs and \(\mathsf F'\) is \(\eta\)-well-separated. Let this be the case, and fix the tiles outside \(\mathsf F'\). The strand in the definition of \(\mathcal A\) ends between a primal and a dual petal of \(\mathsf F'\), and its banks join these petals to \(\partial B(w,s)\) outside \(\mathsf F'\). The argument for the petals in Section~\ref{sec:lower}, with the inside and the outside of \(\Lambda_n(w)\) exchanged, gives a point of \(\partial\Lambda_n(w)\) next to each of the two petals, and two disjoint sets of bonds in which an open path and a dual path join the petals to thin tubes in \(\Lambda_n(w)\) that start at these points. In \(\Lambda_n(w)\setminus B(w,R_2)\) there are two disjoint curves from the two points to \(T_1\) and \(T_2\), with finitely many cases up to scaling after rounding. Lemma~\ref{lem:colours} for the conditional law given the fixed tiles, with tubes along the curves, the two sets of bonds, \(T_1\) and \(T_2\), gives the bound for \(\PP\).

On \(\mathcal H\) at least two strands cross \(A_l\) and at least two cross \(A(w;R_3,s)\). By \eqref{eq:mix}, \eqref{eq:four} and \eqref{eq:quasi}, the probability of \(\mathcal H\) together with four strands that cross \(A_l\) is at most
\[
 C\,\pi_4(R_2,R_3/K_0)\,\pi_2(R_3,s)\le CK_3^{-\varepsilon_0}\pi_2(R_2,s).
\]
Choose \(K_3\) such that this is at most \(\frac12c_2\pi_2(R_2,s)\). Suppose that \(\mathcal H\) occurs and exactly two strands cross \(A_l\). If they are joined by the tiles of \(B(w,R_2)\), then the open and the dual bank of the resulting strand are both joined to \(\partial B(w,s)\), so the strand is not part of a loop contained in \(B(w,s)\). Hence \(\mathcal V_s\) occurs. The events \(F_1\) and \(F_2\) also occur. So \(\PP_0(F_1\cap F_2\cap\mathcal V_s)\ge\frac12c_2\pi_2(R_2,s)\).

If exactly two strands cross \(A_l\), then these are joined to each other by the tiles in \(B(w,R_2)\), whatever these are. As in Section~\ref{ssec:explore}, \eqref{eq:looplaw} shows that given such a \(\xi\) the tiles in \(B(w,R_2)\) and those outside \(B(w,R_3)\) are conditionally independent. The event \(F_1\cap F_2\) depends on \(\xi\) and the former, \(\mathcal V_s\) on \(\xi\) and the latter. So \(\E_0[q_l\one_{\mathcal V_s}]=\PP_0(F_1\cap F_2\cap\mathcal V_s)\), and \(\pi_2(R_2,s)\ge c\,\pi_2(l,s)\).
\end{proof}

\subsection{Coupling}

Let \(\Phi\) be a function, with values in \(\C\) or \(\C^2\), of an arc \(\gamma\) of \(B(w,l_0)\) and of all tiles, with the following properties.
\begin{itemize}
\item[(\(\Phi\)1)] \(|\Phi|\le1\), and \(\Phi=0\) unless \(\gamma\to s\).
\item[(\(\Phi\)2)] Let \(l_0\le l'\le l''\le s\), and suppose that exactly two strands cross \(A(w;l',l'')\) and that they belong to the continuation of \(\gamma\). Then \(\Phi\) is a function of the tiles outside \(B(w,l')\) only. This function does not depend on \(\gamma\) or on \(X\).
\end{itemize}
The reference is the letter \(X_0=S'_w\). For it
\begin{equation}
 \label{eq:reference}
 \PP_0(\mathcal U_{X_0},\,\gamma\to2s)\ge c\,\pi_2(1,s).
\end{equation}
To see this, let an open path join a primal corner of the tile \(w\) to \(\partial B(w,2s)\) and a dual path a dual corner. By (F3), a change of finitely many tiles, and \eqref{eq:mixcond}, this has probability at least \(c\,\pi_2(1,s)\). These corners are joined by a side of the tile, and the loop through this side has both its banks joined to \(\partial B(w,2s)\). So it is not contained in \(B(w,2s)\), and an arc of \(B(w,l_0)\) visits the tile \(w\) and reaches \(2s\). If two arcs of \(B(w,l_0)\) visit the tile, then four strands cross \(A(w;1,l_0)\). By \eqref{eq:mix}, \eqref{eq:four} and \eqref{eq:quasi} this and \(\gamma\to2s\) have together probability at most \(Cl_0^{-\varepsilon_0}\pi_2(1,s)\), and \(l_0\ge K_1^{1/4}\) is large.

\begin{lemma}[Forgetting the start]
\label{lem:forget}
There are constants \(C,\beta>0\) such that for every \(\PP_0\), every \(\Phi\) with \((\Phi1)\) and \((\Phi2)\) and every letter \(X\) as in Section~\ref{ssec:setting}
\[
 \Bigl|\E_0[\mathfrak b_X\Phi;\mathcal U_X]-\overline\Phi\;\E_0[\mathfrak b_X;\mathcal U_X,\,\gamma\to s]\Bigr|\le CM_X\,\pi_2(t_X,s)\,(t/s)^\beta,\qquad
 \overline\Phi=\frac{\E_0[\Phi;\mathcal U_{X_0}]}{\PP_0(\mathcal U_{X_0},\gamma\to s)} .
\]
The number \(\overline\Phi\) does not depend on \(X\).
\end{lemma}

\begin{proof}
\emph{Step 1: trials.} Let \(H=32K_0K_3\) and \(l_i=H^il_0\) for \(0\le i<k\), where \(k\) is the largest integer with \(H^kl_0\le s\). Since \(l_0\le2t^{3/4}s^{1/4}\), \(k\ge c\log(s/t)\) for \(s\ge K_1t\). The \emph{state} \(\zeta_i\) consists of the tiles in \(B(w,l_i)\) and the continuation of \(\gamma\) in \(B(w,l_i)\), if \(\gamma\to l_i\). The trial \(i\) is \emph{bad} if \(\gamma\to l_i\) and \(\PP_0(\gamma\to12l_i\mid\zeta_i)<\vartheta\).

By \eqref{eq:abD}, \eqref{eq:abS} and \eqref{eq:unresolved}, \(\E_0[|\mathfrak b_X|;\mathcal U_X]\le CM_X\pi_2(t_X,l_0)\). For a set \(J\) of trials, successive conditioning gives
\[
 \E_0[|\mathfrak b_X|;\,\mathcal U_X,\,\text{all trials in }J\text{ are bad},\,\gamma\to s]\le CM_X\,\pi_2(t_X,l_0)\,\vartheta^{|J|}.
\]
There is a constant \(C_1\), independent of \(\vartheta\), with \(\pi_2(l_0,s)\ge C_1^{-k-1}\), so \(\pi_2(t_X,l_0)\le CC_1^k\pi_2(t_X,s)\). Let \(\mathcal N\) be the event that more than \(k/3\) trials are bad. Summing over the at most \(2^k\) sets \(J\) with \(|J|\ge k/3\),
\begin{equation}
 \label{eq:manybad}
 \E_0[|\mathfrak b_X|;\,\mathcal U_X,\,\mathcal N,\,\gamma\to s]\le CM_X\,\pi_2(t_X,s)\,(2C_1\vartheta^{1/3})^k .
\end{equation}
Fix \(\vartheta\) with \(2C_1\vartheta^{1/3}\le\frac12\). Then the last factor is at most \(C(t/s)^\beta\). Let \(K_1\) be so large that \(l_0\ge l_\vartheta\).

\emph{Step 2: a common part.} Let \(\zeta\) be a state at \(l_i\), \(\gamma\to l_i\), for which the trial \(i\) is not bad. Condition on \(\zeta\) and on \(\gamma\to s\). Consider the configuration \(\xi\) in \(A_{l_i}\) on the event \(G_{l_i}\) of Lemma~\ref{lem:extension}. On \(G_{l_i}\) the event \(\gamma\to s\) coincides with \(\mathcal V_s\), which depends on \(\xi\) and on the tiles outside \(B(w,R_3)\), \(R_3=16K_0K_3l_i\). Given \(\xi\) with exactly two crossing strands, these tiles are conditionally independent of those in \(B(w,R_2)\), \(R_2=16K_0l_i\), as we saw in the last proof. So the law of \(\xi\) on \(G_{l_i}\) under this conditioning is
\[
 \frac{\PP_0(\dd\xi\mid\zeta)\,\PP_0(G_{l_i}\mid\zeta,\xi)\,\PP_0(\mathcal V_s\mid\xi)}{\PP_0(\gamma\to s\mid\zeta)}\ \ge\ \frac{c_\vartheta\,q_{l_i}(\xi)\,\PP_0(\mathcal V_s\mid\xi)\,\PP_0(\dd\xi)}{C\,\pi_2(l_i,s)}\ \ge\ c_3\,\mu_i(\dd\xi).
\]
Here \(\mu_i\) is the probability law with density proportional to \(q_{l_i}(\xi)\PP_0(\mathcal V_s\mid\xi)\) with respect to \(\PP_0(\dd\xi)\), and \(c_3>0\) is a constant. We used \(\PP_0(\dd\xi\mid\zeta)\ge\frac13\PP_0(\dd\xi)\), \eqref{eq:reachup} and part (b) of Lemma~\ref{lem:extension}. The law \(\mu_i\) does not depend on \(\zeta\). Given \(\xi\), \(G_{l_i}\) and \(\gamma\to s\), the tiles outside \(B(w,R_3)\) have the law \(\PP_0(\,\cdot\mid\xi,\mathcal V_s)\), which does not depend on \(\zeta\) either.

\emph{Step 3: coupling.} For a state \(\zeta\) at \(l_0\) with \(\PP_0(\gamma\to s\mid\zeta)>0\) let \(\widehat\PP_\zeta=\PP_0(\,\cdot\mid\zeta,\gamma\to s)\), \(\widehat\Phi(\zeta)=\widehat\E_\zeta\Phi\) and \(\nu(\zeta)=\widehat\PP_\zeta(\mathcal N)\). Let \(\zeta,\zeta'\) be two such states. Run the laws \(\widehat\PP_\zeta\) and \(\widehat\PP_{\zeta'}\) from \(l_0\) outwards, independently until a trial \(i\) that is bad for neither of the two. At such a trial use the common part of Step 2: with probability \(c_3\) both configurations have the same \(\xi\) with law \(\mu_i\), \(G_{l_i}\) occurs for both, and we choose the same tiles outside \(B(w,16K_0K_3l_i)\). With probability \(1-c_3\) sample \(\xi\) and the event \(G_{l_i}\) from the remaining parts of the two laws, and continue with the next trial. If the coupling succeeds at trial \(i\), then the two configurations agree outside \(B(w,16K_0l_i)\), and by \((\Phi2)\) with \(l'=16K_0l_i\) and \(l''=16K_0K_3l_i\) the two values of \(\Phi\) agree. If \(\mathcal N\) occurs for none of the two configurations, there are at least \(k/3-1\) trials that are bad for neither. So
\[
 |\widehat\Phi(\zeta)-\widehat\Phi(\zeta')|\le2\bigl((1-c_3)^{k/3-1}+\nu(\zeta)+\nu(\zeta')\bigr).
\]

\emph{Step 4: conclusion.} The number \(\overline\Phi\) is the mean of \(\widehat\Phi(\zeta')\) for the law of the state \(\zeta'\) at \(l_0\) given \(\mathcal U_{X_0}\) and \(\gamma\to s\). The mean of \(\nu(\zeta')\) for this law is at most \(C(t/s)^\beta\), by \eqref{eq:manybad} for \(X_0\), \eqref{eq:reference} and \(|\mathfrak b_{X_0}|\ge\eta\). So \(|\widehat\Phi(\zeta)-\overline\Phi|\le C(t/s)^\beta+2\nu(\zeta)\) for every \(\zeta\). The coefficient \(\mathfrak b_X\) is a function of the state at \(l_0\). Hence the left side of the claim is at most
\begin{multline*}
 \E_0\bigl[|\mathfrak b_X|\,(C(t/s)^\beta+2\nu(\zeta_0));\,\mathcal U_X,\,\gamma\to s\bigr]\\
 \le C(t/s)^\beta\,\E_0[|\mathfrak b_X|;\,\mathcal U_X,\,\gamma\to s]+2\,\E_0[|\mathfrak b_X|;\,\mathcal U_X,\,\mathcal N,\,\gamma\to s].
\end{multline*}
The first expectation is at most \(CM_X\pi_2(t_X,s)\) by \eqref{eq:unresolved}, and the second is bounded in \eqref{eq:manybad}.
\end{proof}

The signed coefficient \(\mathfrak b_X\) is a function of the start and is never conditioned on. All errors are measured by the mean of \(|\mathfrak b_X|\), not by the modulus of the mean of \(\mathfrak b_X\). So nothing has to be known about cancellations in the second mean when \(X=D_\pm^t(w)\).

\section{The strength of a letter}
\label{sec:strength}

\subsection{Definition and properties}

For \(X=S'_{w_X}\) or \(X=D_\pm^{t_X}(w_X)\) and an integer \(\varrho\) with \(\mathcal T_X\subset B(w_X,\varrho)\) let \(\mathcal U_X^\varrho\) be the event that exactly one arc of \(B(w_X,\varrho)\) visits \(\mathcal T_X\), and \(\mathfrak a_X^\varrho,\mathfrak b_X^\varrho\) its coefficients from Section~\ref{ssec:onearc}. The \emph{strength} of \(X\) at \(s\) is
\[
 \beta_X(s)=\text{average over the integers }\varrho\in[s,2s]\text{ of }\E[\mathfrak b_X^\varrho;\mathcal U_X^\varrho].
\]
This is defined with the plane law. By the end of Section~\ref{ssec:onearc}, \(\beta_X(s)\in\ii\R\), and \(\beta_X(s)\) does not change if the letter is translated by a vector of \(\Z^2\), even or odd. So there are numbers \(\beta_{S'}(s)\) and \(\beta_{D_\pm^t}(s)\).

We keep the setting of Section~\ref{ssec:setting}: \(w,t,s\) with \(s\ge K_1t\), letters \(X\) with \(|w_X-w|_\infty\le t\) and \(t_X\le t\), and \(l_0,\mathcal U_X,\mathfrak b_X\). In the explorations of Section~\ref{ssec:explore} we use from now on the constant \(K_1^2\) in place of \(K_1\), so \(r\ge K_1^2t\) if an exploration stops at \(r\). All bounds of Section~\ref{sec:responses} hold for this constant.

\begin{lemma}
\label{lem:strength}
Let \(X\) be a letter as in Section~\ref{ssec:setting}. There are \(C,c,\beta>0\) such that the following holds for \(s\ge K_1t\).
\begin{itemize}
\item[(i)] \(|\beta_X(s)|\le CM_X\,\pi_2(t_X,s)\) and \(|\beta_{S'}(s)|\ge c\,\pi_2(1,s)\).
\item[(ii)] For \(s'\ge s\), \(\beta_X(s')=\varpi\,\beta_X(s)+O\bigl(M_X\pi_2(t_X,s')(t/s)^\beta\bigr)\), with a number \(0\le\varpi\le C\pi_2(s,s')\) that depends on \(t,s,s'\) but not on \(X\).
\item[(iii)] Suppose that the exploration of \(B(w,R_0)\) with the parameter \(t\) stops at \(r\). There is \(s\in[K_1t,r]\) that depends on \(r\) and \(t\) only, such that
\begin{equation}
 \label{eq:shift}
 \pi_2(u,s)\,(t/s)^\beta\le C\,\pi_2(u,r)\,(t/r)^{\beta/4}\qquad(1\le u\le t)
\end{equation}
and
\[
 \resp(X)=(\psi_0+\psi_1Y)\,\beta_X(s)+O\bigl(M_X\,\pi_2(t_X,r)\,(t/r)^{\beta'}\bigr)
\]
with a constant \(0<\beta'\le\frac\beta4\) and numbers \(|\psi_0|,|\psi_1|\le C\) that depend on the tiles outside \(B(w,r)\), on \(w\), \(t\) and \(r\), but not on \(X\).
\end{itemize}
\end{lemma}

\begin{proof}
\emph{Change of the box.} Let \(\PP_0\) be as in Section~\ref{ssec:setting}, and let \(s'\ge s\), with \(r\ge4K_0s'\) if \(\PP_0\) is a conditional law. Let \(\theta_{s'}(\gamma)\) be the fraction of the integers \(\varrho\in[s',2s']\) with \(\varrho<e(\gamma)\). Let \(\Psi\) be a function of the tiles and of the loop of the arc, \(|\Psi|\le2\). We show that the average over the integers \(\varrho\in[s',2s']\) of \(\E_0[\mathfrak b_X^\varrho\Psi;\mathcal U_X^\varrho]\) is
\begin{equation}
 \label{eq:changebox}
 \E_0[\mathfrak b_X\,\theta_{s'}(\gamma)\Psi;\mathcal U_X]+O\bigl(M_X\,\pi_2(t_X,s')\,(t/s)^{\varepsilon_0/4}\bigr).
\end{equation}
Let \(\varrho\in[s',2s']\). For large \(K_1\), \(B(w,l_0)\subset B(w_X,\varrho)\). An arc of \(B(w_X,\varrho)\) that visits \(\mathcal T_X\) contains an arc of \(B(w,l_0)\) that visits \(\mathcal T_X\). So on \(\mathcal U_X\) at most one arc of \(B(w_X,\varrho)\) visits \(\mathcal T_X\). It exists if and only if the loop of \(\gamma\) is not contained in \(B(w_X,\varrho)\), and then \(\mathfrak b_X^\varrho=\mathfrak b_X\). If \(\mathcal U_X^\varrho\) occurs but not \(\mathcal U_X\), then at least two arcs of \(B(w,l_0)\) visit \(\mathcal T_X\). In this case four strands cross \(A(w_X;2t_X,l_0-t)\), and two strands cross \(A(w;l_0,\varrho-t)\). By \eqref{eq:abD}, \eqref{eq:abS}, Lemma~\ref{lem:relevant} and \eqref{eq:mixcond}, and then by \eqref{eq:four} and \eqref{eq:quasi}, the contribution is at most
\[
 CM_X\,\pi_4(t_X,l_0)\,\pi_2(l_0,s')\le CM_X\,(t/l_0)^{\varepsilon_0}\,\pi_2(t_X,s')\le CM_X\,(t/s)^{\varepsilon_0/4}\,\pi_2(t_X,s').
\]
Finally, let \(e_X(\gamma)\) be defined like \(e(\gamma)\) with boxes centred at \(w_X\). Then \(|e_X(\gamma)-e(\gamma)|\le t\). So replacing \(e_X\) by \(e\) changes the fraction of the \(\varrho\) by at most \(Ct/s'\), and only if \(\gamma\) reaches \(s'-t\). This changes the expectation by at most \(CM_X\pi_2(t_X,s')\,t/s'\), and \eqref{eq:changebox} is proved.

The function \(\theta_s\) satisfies \((\Phi1)\) and \((\Phi2)\). Indeed, in the situation of \((\Phi2)\) the loop of \(\gamma\) is the loop through the two crossing strands, and a change of its course inside \(B(w,l')\) does not change \(e(\gamma)>l''\). Since \(\theta_s=1\) if \(\gamma\to2s\), and by \eqref{eq:reference} and \eqref{eq:reachup}, \(\overline{\theta_s}\ge c\). So \eqref{eq:changebox} with \(s'=s\) and \(\Psi=1\), and Lemma~\ref{lem:forget} with \(\Phi=\theta_s\), both for the plane law, give
\begin{equation}
 \label{eq:reach}
 \E[\mathfrak b_X;\mathcal U_X,\,\gamma\to s]=\overline{\theta_s}^{\,-1}\beta_X(s)+O\bigl(M_X\,\pi_2(t_X,s)\,(t/s)^\beta\bigr).
\end{equation}

\emph{(i)} On \(\mathcal U_X^\varrho\) two strands cross from the target to distance \(\varrho\ge s\). So the upper bound follows from \eqref{eq:unresolved}. By \eqref{eq:abS}, \(\ii\,\mathfrak b_X^\varrho\ge\eta\) for \(X=S'_w\). So \(|\beta_{S'}(s)|\) is at least \(\eta\) times the smallest of the probabilities \(\PP(\mathcal U_X^\varrho)\), \(s\le\varrho\le2s\). If exactly one arc of \(B(w,l_0)\) visits the tile \(w\) and \(\gamma\to2s\), then \(\mathcal U_X^\varrho\) occurs for all these \(\varrho\). The lower bound follows from \eqref{eq:reference}, applied with \(t=1\).

\emph{(ii)} By \eqref{eq:reachup} for the plane law there is a constant \(C_2\) such that
\[
 \Phi=\frac1{C_2\,\pi_2(s,s')}\;\E\bigl[\theta_{s'}(\gamma)\bigm|\text{tiles in }B(w,s)\bigr]
\]
satisfies \((\Phi1)\). The conditional law of the tiles outside \(B(w,s)\), given those inside, depends only on the pairing of the ends of strands on \(\partial B(w,s)\) by the arcs of this box. In the situation of \((\Phi2)\) this pairing is determined by the tiles in \(A(w;l',s)\), and \(\gamma\) belongs to the loop through the two crossing strands. So \((\Phi2)\) holds. By \eqref{eq:changebox}, Lemma~\ref{lem:forget} and \eqref{eq:reach},
\begin{align*}
 \beta_X(s')&=C_2\,\pi_2(s,s')\,\E[\mathfrak b_X\Phi;\mathcal U_X]+O\bigl(M_X\pi_2(t_X,s')(t/s)^{\varepsilon_0/4}\bigr)\\
 &=C_2\,\pi_2(s,s')\,\overline\Phi\;\overline{\theta_s}^{\,-1}\beta_X(s)+O\bigl(\pi_2(s,s')M_X\pi_2(t_X,s)(t/s)^\beta\bigr)+O\bigl(M_X\pi_2(t_X,s')(t/s)^{\varepsilon_0/4}\bigr),
\end{align*}
and \eqref{eq:quasi} gives (ii), if \(\beta\le\frac{\varepsilon_0}4\), as we may assume.

\emph{(iii)} There is a constant \(C_3\) with \(\pi_2(u,s)\le C_3(r/s)^{C_3}\pi_2(u,r)\) for \(u\le s\le r\), by \eqref{eq:quasi} and (F1). Let
\[
 s=\bigl\lceil r\,(t/r)^\mu\bigr\rceil,\qquad\mu=\min\Bigl(\frac12,\frac\beta{4C_3}\Bigr).
\]
Since \(r\ge K_1^2t\), we have \(s\ge\sqrt{rt}\ge K_1t\), and \(s\le\frac r{8K_0}\) if \(K_1\) is large. The exponent \(\beta\) of Lemma~\ref{lem:forget} does not change if \(K_1\) is increased, so this choice is possible. Moreover \((r/s)^{C_3}(t/s)^\beta\le(r/t)^{\mu C_3}(t/r)^{\beta/2}\le(t/r)^{\beta/4}\). This is \eqref{eq:shift}.

Fix the tiles outside \(B(w,r)\), and let \(\varrho\in[s,2s]\) be an integer. We split \(\resp(X)=\E^\zeta[\BB'(X)]\) into four parts.

First, Lemma~\ref{lem:zeromean} shows that the configurations in which no arc of \(B(w_X,\varrho)\) visits \(\mathcal T_X\) contribute at most \(CM_X\pi_2(t_X,r)(s/r)^{\varepsilon_0}\).

Second, if at least two such arcs exist, four strands cross \(A(w_X;2t_X,\varrho)\). By Lemma~\ref{lem:relevant}, \eqref{eq:mixcond} and \eqref{eq:four} the contribution is at most \(CM_X\pi_4(t_X,s)\le CM_X\pi_2(t_X,s)(t/s)^{\varepsilon_0}\).

On \(\mathcal U_X^\varrho\) the letter becomes \(\mathfrak a_X^\varrho+\mathfrak b_X^\varrho Y_\gamma\) with the arc \(\gamma\) of \(B(w_X,\varrho)\). If the loop \(\ell\) of \(\gamma\) is contained in \(B(w,R_0)\), then the sum over its orientations replaces \(Y_\gamma=\kappa_\ell\xi_\ell\) by \(\ii\tan\lambda\,\kappa_\ell\). Otherwise \(\ell\) is the transmitted loop, and \(Y_\gamma=Y\). Let \(\Psi=\ii\tan\lambda\,\kappa_\ell\) in the first case and \(\Psi=Y\) in the second, considered as a vector of the two coefficients of \(1\) and \(Y\). Then \(|\Psi|\le2\).

The third part is \(\E^\zeta[\mathfrak a_X^\varrho;\mathcal U_X^\varrho]\). Under the plane law this expectation is zero by \eqref{eq:turn}, because the quarter turn about \(w_X\) preserves \(\mathcal U_X^\varrho\) and the law of the tiles. The function \(\mathfrak a_X^\varrho\one_{\mathcal U_X^\varrho}\) depends on the tiles in \(B(w_X,\varrho)\). By \eqref{eq:relmix}, \eqref{eq:gain} and \eqref{eq:quasi} the third part is at most
\[
 C\,\mx(s,r)\,\E\bigl[|\mathfrak a_X^\varrho|;\mathcal U_X^\varrho\bigr]\le C\,\mx(s,r)\,M_X\,\pi_2(t_X,s)\le CM_X\,\pi_2(t_X,r)\,(s/r)^{\varepsilon_0}.
\]

The fourth part is \(\E^\zeta[\mathfrak b_X^\varrho\Psi;\mathcal U_X^\varrho]\). Average over \(\varrho\in[s,2s]\) and use \eqref{eq:changebox} with \(\PP_0=\PP^\zeta\) and \(s'=s\). The result is \(\E^\zeta[\mathfrak b_X\theta_s(\gamma)\Psi;\mathcal U_X]\) up to an error \(O(M_X\pi_2(t_X,s)(t/s)^\beta)\). The function \(\Phi=\frac12\theta_s\Psi\) satisfies \((\Phi1)\) and \((\Phi2)\). Indeed, in the situation of \((\Phi2)\) the tiles outside \(B(w,l')\) determine whether the loop through the two crossing strands is transmitted, and otherwise they determine \(\kappa_\ell\). By Lemma~\ref{lem:forget} for \(\PP^\zeta\)
\[
 \E^\zeta[\mathfrak b_X\theta_s\Psi;\mathcal U_X]=2\,\overline\Phi\;\E^\zeta[\mathfrak b_X;\mathcal U_X,\gamma\to s]+O\bigl(M_X\,\pi_2(t_X,s)\,(t/s)^\beta\bigr),
\]
and the vector \(\overline\Phi\) does not depend on \(X\). The function \(\mathfrak b_X\one_{\mathcal U_X}\one_{\{\gamma\to s\}}\) depends on the tiles in \(B(w,s)\). By \eqref{eq:relmix} as before, its mean under \(\PP^\zeta\) differs from its mean under \(\PP\) by at most \(CM_X\pi_2(t_X,r)(s/r)^{\varepsilon_0}\). Now use \eqref{eq:reach}.

Together, \(\resp(X)=2\,\overline\Phi\;\overline{\theta_s}^{\,-1}\beta_X(s)\) up to errors
\[
 O\bigl(M_X\,\pi_2(t_X,r)\,(s/r)^{\varepsilon_0}\bigr)+O\bigl(M_X\,\pi_2(t_X,s)\,(t/s)^\beta\bigr).
\]
The first is \(O(M_X\pi_2(t_X,r)(t/r)^{\mu\varepsilon_0})\), and the second is bounded by \eqref{eq:shift}. This proves (iii) with \(\beta'=\min(\mu\varepsilon_0,\frac\beta4)\).
\end{proof}

At \(q=1\) the tiles in \(B(w,r)\) do not depend on the outside, and one can take \(s\) comparable to \(r\). For \(q>1\) the choice of \(s\) balances two errors: the influence of the outside on \(B(w,s)\), which is small if \(s\ll r\), and the memory of the start, which is small if \(s\gg t\).

\subsection{Comparison of letters}

\begin{proposition}
\label{prop:compare}
For \(t\ge t_*\) the limit
\[
 b(t)=\lim_{s\to\infty}\frac{\beta_{D_-^t}(s)}{\beta_{S'}(s)}
\]
exists. It is real, and \(|b(t)|\le CM_-(t)/\pi_2(1,t)\). There is \(\beta>0\) such that the following holds. Let \(R_0\ge3t\), and let \(F\) be a word in \(j\) letters with boxes \(B(w_i,R_i)\) that contain their targets and which together with \(B(w,R_0)\) are admissible. Then
\begin{itemize}
\item[(a)] for \(t\ge t_*\), \(\displaystyle\bigl|\langle D_-^t(w)\,F\rangle-b(t)\,\langle S'_w\,F\rangle\bigr|\le C^{j+1}\,(t/R_0)^\beta\,M_-(t)\,\pi_2(t,R_0)\prod_i\cost_i(R_i)\);
\item[(b)] for \(1\le|w-w'|_\infty\le t\), \(\displaystyle\bigl|\langle S'_w\,F\rangle-\langle S'_{w'}\,F\rangle\bigr|\le C^{j+1}\,(t/R_0)^\beta\,\pi_2(1,R_0)\prod_i\cost_i(R_i)\).
\end{itemize}
\end{proposition}

\begin{proof}
Let \(D=D_-^t\), \(M=M_-(t)\) and \(Q(s)=\beta_D(s)/\beta_{S'}(s)\), a real number. By Lemma~\ref{lem:strength}(i) and \eqref{eq:quasi}, \(|Q(s)|\le CM/\pi_2(1,t)\) for \(s\ge K_1t\). For \(s'\ge s\ge K_1t\) part (ii) for \(D\) and for \(S'\), with the same \(\varpi\), gives
\[
 |Q(s')-Q(s)|=\frac{|\beta_D(s')-Q(s)\beta_{S'}(s')|}{|\beta_{S'}(s')|}\le\frac{C\bigl(M\pi_2(t,s')+|Q(s)|\pi_2(1,s')\bigr)(t/s)^\beta}{\pi_2(1,s')}\le\frac{CM}{\pi_2(1,t)}\,(t/s)^\beta .
\]
So the limit exists, it satisfies the stated bound, and
\begin{equation}
 \label{eq:bmatch}
 |\beta_D(s)-b(t)\beta_{S'}(s)|\le CM\,\pi_2(t,s)\,(t/s)^\beta\qquad(s\ge K_1t).
\end{equation}

If \(R_0\le K_1^3t\), then (a) and (b) follow from Lemma~\ref{lem:raw} for the single terms, with \(B(w',\frac12R_0)\) as the box of \(S'_{w'}\), and from the bound for \(b(t)\). Let \(R_0\ge K_1^3t\).

(a) Explore \(B(w,R_0)\) with the parameter \(t\), and the boxes of the letters \(\ne\omega\) of \(F\). Suppose that the exploration of \(B(w,R_0)\) stops at \(r\), and take \(s\) as in Lemma~\ref{lem:strength}(iii). By this lemma for \(D_-^t(w)\) and for \(S'_w\), with the same \(\psi_0,\psi_1\), by \eqref{eq:bmatch}, \eqref{eq:shift} and the bound for \(b(t)\),
\begin{equation}
 \label{eq:respdiff}
 \bigl|\resp(D_-^t(w))-b(t)\resp(S'_w)\bigr|\le CM\,\pi_2(t,r)\,(t/r)^{\beta'} .
\end{equation}
The conditional expectation of the word given the revealed tiles is multilinear in the responses. So \(\langle DF\rangle-b(t)\langle S'_wF\rangle\), restricted to the event that the exploration stops, is given by the same formula with \(\resp(D)-b(t)\resp(S')\) as the response in \(B(w,R_0)\). The proof of Lemma~\ref{lem:raw} applies to it, with the right side of \eqref{eq:respdiff} as the function \(g\) of this box. By \eqref{eq:stop}, \eqref{eq:gain} and \eqref{eq:quasi} the mean of this function is at most
\[
 C\sum_r\mx(r,R_0)\,M\,\pi_2(t,r)\,(t/r)^{\beta'}\le CM\,\pi_2(t,R_0)\sum_r(r/R_0)^{\varepsilon_0}(t/r)^{\beta'}\le CM\,\pi_2(t,R_0)\,(t/R_0)^{\beta'},
\]
where \(r\) runs over the numbers \(\lfloor2^{-k}R_0\rfloor\), and we take \(\beta'<\varepsilon_0\).

If the exploration gives up, we estimate the two letters separately. For \(D_-^t(w)\) the function \(g\) is \(C\,\Pi_X2^{V_X}\), and its mean on this event is at most \(CM\,\mx(t,R_0)\), as in the proof of Lemma~\ref{lem:raw}. For \(S'_w\) we explore in addition the box \(B(w,\lfloor t\rfloor)\) with the parameter \(1\). By \eqref{eq:stop}, given the event to give up, the new exploration stops at \(r'\) with probability at most \(C\,\mx(r',t)\), and gives up with probability at most \(C\,\mx(1,t)\). By Lemma~\ref{lem:zeromean} the mean of \(g\) is at most
\[
 C\,\mx(t,R_0)\Bigl(\sum_{r'}\mx(r',t)\,\pi_2(1,r')+\mx(1,t)\Bigr)\le C\,\mx(t,R_0)\,\pi_2(1,t).
\]
With the factor \(b(t)\) this is at most \(CM\,\mx(t,R_0)\). By \eqref{eq:gain} the contributions of both letters are at most \(CM\pi_2(t,R_0)(t/R_0)^{\varepsilon_0}\). This proves (a), with \(\beta'\) as the new \(\beta\).

(b) Explore \(B(w,R_0)\) with the parameter \(t\), for both letters. If the exploration stops at \(r\), Lemma~\ref{lem:strength}(iii) with \(\beta_{S'_w}(s)=\beta_{S'_{w'}}(s)\) shows that the two responses differ by at most \(C\pi_2(1,r)(t/r)^{\beta'}\). Sum over \(r\) as before. If it gives up, explore \(B(w,\lfloor t\rfloor)\) or \(B(w',\lfloor t\rfloor)\) with the parameter \(1\). For each letter the mean of \(g\) is at most \(C\,\mx(t,R_0)\,\pi_2(1,t)\le C\,(t/R_0)^{\varepsilon_0}\pi_2(1,R_0)\).
\end{proof}

By part (b) a letter \(S'\) may be moved over a small distance. The vertices \(w\) and \(w'\) can be of different types, one with a horizontal and one with a vertical primal bond in a fixed drawing of the rotated lattice. This is why the strength was defined such that it is invariant under odd translations.

\section{The pair limit and the mixing exponent}
\label{sec:pair}

We write \(a_R=\pi_2(1,R)\) and \(\delta_R=\mx(1,R)\). By \eqref{eq:gain}, \(\delta_R/a_R\to0\). In this section and the next one, \(D_\pm^{tR}\) is used at scales \(tR\) with fixed macroscopic \(t\). Limits are taken for \(R\to\infty\) at fixed \(t,\tau\) and fixed macroscopic positions, unless we say otherwise. \(\varepsilon>0\) is an arbitrarily small number, and \(\beta\) is the exponent of Proposition~\ref{prop:compare}. We may assume \(\beta\le\frac12\).

\subsection{Smeared pairs}

Let \(\rho\) be the limit density at scale one, the average of the eight densities \(b\) centred at \(\frac12\ee^{\ii\pi k/4}\), \(0\le k<8\), and let \(\rho_z^t\) be its image under \(x\mapsto z+tx\). Its support lies in the unit disc. Let \(C_\rho\) be as in \eqref{eq:Vdef}. For \(x\in\R^2\) and \(t,\tau\ge0\) put
\[
 \mathcal K_{\tau,t}(x)=\exp\Bigl(-2\xe\iint\log|x+\tau y-ty'|\,\rho(y)\rho(y')\,\dd y\,\dd y'\Bigr).
\]
Then \(\mathcal K_{\tau,t}(x)=|x|^{-2\xe}\bigl(1+O((t+\tau)/|x|)\bigr)\) if \(|x|\ge2(t+\tau)\). Let \(v,w\) be vertices with \(v-w=Rx+o(R)\), \(x\ne0\). By Lemma~\ref{lem:tests}
\begin{equation}
 \label{eq:gausspair}
 \langle D_+^{\tau R}(v)\,D_-^{tR}(w)\rangle\longrightarrow C_\rho^2\,(t\tau)^{\xe}\,\mathcal K_{\tau,t}(x)\qquad(R\to\infty).
\end{equation}
Indeed, for \(g=\pi(\rho_x^\tau-\rho_0^t)\) we have \(-\frac12K(g,g)=\xe\iint\log|z-z'|\,\pi^{-2}g(z)g(z')\,\dd z\,\dd z'\), because \(\pi^2/(2\pi\theta)=\xe\). The convergence is uniform for \(t\), \(\tau\) and \(x\) in compact sets, because the lemma allows moving tests.

Put \(P_\tau=\langle D_+^{\tau R}(v)\,S'_w\rangle\). This number depends on \(R,v,w\). It is real: the orientation sum for a loop is \(\cw(\alpha)\) if it does not carry the mark \(\kappa_\ell\xi_\ell\) of \(S'_w\), with this mark it is \(\ii\kappa_\ell\sin(\lambda+\alpha)/\cos\lambda\), and \(S'_w\) has the factor \(-2\ii\eta\). Assume that \(0<t,\tau\le1\) and \(|x|\ge12K_0(t+\tau)\). Boxes of radius \(\lfloor|x|R/(4K_0)\rfloor\) around \(v\) and \(w\) are admissible and contain the targets. So Proposition~\ref{prop:compare}(a) gives
\begin{align*}
 \bigl|\langle D_+^{\tau R}(v)D_-^{tR}(w)\rangle-b(tR)P_\tau\bigr|&\le C_x\,t^\beta\,M_-(tR)\,M_+(\tau R)\,\pi_2(tR,R)\\
 &\le C_{\tau,x,\varepsilon}\,t^{\beta+\lambda/\theta+x_2-2\varepsilon}=C_{\tau,x,\varepsilon}\,t^{\beta+\xe-2\varepsilon}
\end{align*}
for \(R\ge R_0(t,\tau)\), by \eqref{eq:MM}, Theorem~\ref{thm:twoarm} and \eqref{eq:match}. With \(\varepsilon=\frac\beta4\) and \eqref{eq:gausspair},
\begin{equation}
 \label{eq:bP}
 b(tR)\,P_\tau=C_\rho^2\,(t\tau)^{\xe}\,\mathcal K_{\tau,t}(x)+O_{\tau,x}\bigl(t^{\xe+\frac\beta2}\bigr)+o(1).
\end{equation}
The error of the approximation is smaller than the Gaussian value by a power of \(t\). Here the identity \(\frac\lambda\theta+x_2=\xe\) is needed.

\subsection{The normalization}

Let \(\tau_0=\frac1{24K_0}\), and let \(P_{\tau_0}^*\) be \(P_{\tau_0}\) for the reference positions \(w=0\) and \(v=w_R\). By \eqref{eq:bP} with \(x=e_1\), \(P^*_{\tau_0}\ne0\) for large \(R\). Let
\[
 \nu_R=\frac{|P^*_{\tau_0}|}{C_\rho\,\tau_0^{\xe}\,\mathcal K_{\tau_0,0}(e_1)}>0,\qquad\varsigma_R=\operatorname{sgn}P^*_{\tau_0}.
\]
Since \(\mathcal K_{\tau_0,t}(e_1)=\mathcal K_{\tau_0,0}(e_1)(1+O(t))\), \eqref{eq:bP} gives for \(t\le\tau_0\)
\begin{equation}
 \label{eq:bnu}
 \varsigma_R\,\nu_R\,b(tR)=C_\rho\,t^{\xe}\bigl(1+O(t^{\beta/2})\bigr)+o(1).
\end{equation}
If we insert this in \eqref{eq:bP} for general \(\tau\) and \(x\), divide by \(t^{\xe}\), and let \(R\to\infty\) and then \(t\downarrow0\), we obtain
\begin{equation}
 \label{eq:Plimit}
 \varsigma_R\,\nu_R^{-1}\,P_\tau\longrightarrow C_\rho\,\tau^{\xe}\,\mathcal K_{\tau,0}(x)\qquad(0<\tau\le1,\ |x|>12K_0\tau).
\end{equation}

\emph{The sign.} The \(o(1)\) in \eqref{eq:bnu} is uniform for \(t\) in compact subsets of \((0,\tau_0]\), by the last statement of Lemma~\ref{lem:compare}. So there are \(t_1>0\) and \(R_1\) such that \(\varsigma_Rb(T)>0\) for \(R\ge R_1\) and \(\frac12t_1R\le T\le t_1R\). Hence \(b\) has constant sign on each interval \([\frac12T',T']\), \(T'\ge t_1R_1\), and therefore on a half line \([T_1,\infty)\). Let \(\varsigma\) be this sign. Then \(\varsigma_R=\varsigma\) for all large \(R\).

\emph{A bound without cancellation.} By Lemma~\ref{lem:raw}, \(|P^*_{\tau_0}|\le CM_+(\tau_0R)\,a_R\). So \eqref{eq:bnu} gives \(|b(tR)|\ge c\,t^{\xe}/(M_+(\tau_0R)\,a_R)\) for \(t\le t_0\) and \(R\ge R_0(t)\). With \eqref{eq:MM}, Theorem~\ref{thm:twoarm} and \eqref{eq:match},
\begin{equation}
 \label{eq:Mb}
 M_-(tR)\,\pi_2(tR,R)\le\frac{C_\varepsilon\,t^{\lambda/\theta-\varepsilon}}{M_+(\tau_0R)}\,C_\varepsilon\,t^{x_2-\varepsilon}\le C_\varepsilon\,t^{-2\varepsilon}\,|b(tR)|\,a_R
\end{equation}
for \(t\le t_0\) and \(R\ge R_0(t,\varepsilon)\).

\subsection{From one smeared charge to none}

\begin{proposition}
\label{prop:pair}
If \(v-w=Rx+o(R)\) with \(x\ne0\), then \(\nu_R^{-2}\,\Ez[U_+(v)U_-(w)]\to|x|^{-2\xe}\). In particular \(\nu_R/n(R)\to1\).
\end{proposition}

\begin{proof}
\emph{Step 1.} We have \(\Ez[D_+^{\tau R}(v)U_-(w)]=P_\tau+\langle D_+^{\tau R}(v)\,\omega_w\rangle\). By Lemma~\ref{lem:raw} the last term is at most \(C_xM_+(\tau R)\,\delta_R\). By \eqref{eq:bnu} at a fixed small \(t\) and the bound for \(b\) in Proposition~\ref{prop:compare}, \(\nu_R^{-1}\le C_t|b(tR)|\le C'_tM_-(tR)/a_R\) for large \(R\). So by \eqref{eq:MM}
\[
 \nu_R^{-1}\,|\langle D_+^{\tau R}(v)\,\omega_w\rangle|\le C_{t,\tau,x}\,\delta_R/a_R\longrightarrow0 .
\]
With \eqref{eq:Plimit}, \(\varsigma\nu_R^{-1}\Ez[D_+^{\tau R}(v)U_-(w)]\to C_\rho\tau^{\xe}\mathcal K_{\tau,0}(x)\). The law \(\Pz\) is a real measure and the limit is real. So complex conjugation of the functions of the arrows gives
\begin{equation}
 \label{eq:Domega}
 \varsigma\,\nu_R^{-1}\,\langle D_-^{\tau R}(v)\,\omega_w\rangle=\varsigma\,\nu_R^{-1}\,\Ez[D_-^{\tau R}(v)U_+(w)]\longrightarrow C_\rho\,\tau^{\xe}\,\mathcal K_{\tau,0}(x).
\end{equation}

\emph{Step 2.} Now replace \(D_-^{\tau R}(v)\) by \(S'_v\). Let \(G_R=\Ez[U_+(v)U_-(w)]\). It is real by Theorem~\ref{thm:A}, so \(G_R=\Ez[U_-(v)U_+(w)]\). Hence
\[
 \langle S'_v\,\omega_w\rangle=\Ez[U_-(v)U_+(w)]-\Ez[U_+(v)U_+(w)]=G_R-\E[\omega_v\omega_w]=G_R\,\bigl(1+O_x(\delta_R/a_R)\bigr),
\]
because \(\E[\omega_v\omega_w]\le C_x\delta_R^2\) and \(G_R\ge c_x\,a_R\delta_R\) by Theorem~\ref{thm:A}(ii). By Proposition~\ref{prop:compare}(a) at \(v\) with \(F=\omega_w\), then by \eqref{eq:Mb} with \(\varepsilon=\frac\beta4\) and again the lower bound for \(G_R\),
\begin{align*}
 \bigl|\langle D_-^{\tau R}(v)\,\omega_w\rangle-b(\tau R)\,\langle S'_v\,\omega_w\rangle\bigr|&\le C_x\,\tau^\beta M_-(\tau R)\,\pi_2(\tau R,R)\,\delta_R\\
 &\le C_x\,\tau^{\beta/2}\,|b(\tau R)|\,a_R\,\delta_R\le C'_x\,\tau^{\beta/2}\,|b(\tau R)|\,G_R .
\end{align*}
So \(\varsigma\nu_R^{-1}\langle D_-^{\tau R}(v)\omega_w\rangle=\varsigma\nu_Rb(\tau R)\cdot\nu_R^{-2}G_R\,\bigl(1+O_x(\tau^{\beta/2})+o(1)\bigr)\). By \eqref{eq:Domega} and \eqref{eq:bnu}, letting \(R\to\infty\) and then \(\tau\downarrow0\), \(\nu_R^{-2}G_R\) converges to \(\lim_{\tau\downarrow0}\mathcal K_{\tau,0}(x)=|x|^{-2\xe}\). For \(x=e_1\) this is \(n(R)^2/\nu_R^2\to1\).
\end{proof}

The lower bound in Theorem~\ref{thm:A}(ii) is needed here. The error of the comparison is bounded by means of absolute values, and it must be small compared with the pair itself. All vertices are treated at once, those with a horizontal and those with a vertical primal bond, since \(b\) does not depend on the type of the vertex.

\begin{corollary}
\label{cor:nR}
\begin{itemize}
\item[(i)] If \(v-w=Rx+o(R)\) with \(x\ne0\), then \(n(R)^{-2}\,\Ez[U_+(v)U_-(w)]\to|x|^{-2\xe}\), uniformly for \(x\) in compact subsets of \(\R^2\setminus\{0\}\).
\item[(ii)] \(n(R)=R^{-\xe+o(1)}\), and for each \(\varepsilon>0\) there is \(C_\varepsilon\) with \(n(r)\le C_\varepsilon(R/r)^{\xe+\varepsilon}n(R)\) for \(1\le r\le R\).
\item[(iii)] \(n(R)^2\asymp\pi_2(1,R)\,\mx(1,R)\) for \(R\ge1\).
\end{itemize}
\end{corollary}

\begin{proof}
(i) is Proposition~\ref{prop:pair}. For \(\varrho>0\) it gives \(n(\varrho R)^2/n(R)^2\to\varrho^{-2\xe}\), uniformly for \(\varrho\) in compact subsets of \((0,\infty)\). So \(n\) is regularly varying with exponent \(-\xe\). Iterating over a fixed ratio gives (ii). (iii) is Theorem~\ref{thm:A}(ii).
\end{proof}

Part (ii) contains Theorem~\ref{thm:B}(i).

\subsection{Proof of Theorem~\ref{thm:C}}

Theorem~\ref{thm:mix} was used only for \eqref{eq:gain}, so everything above holds under the hypothesis of Theorem~\ref{thm:C}, and so does Section~\ref{sec:products}. By Corollary~\ref{cor:nR} and Theorem~\ref{thm:twoarm}
\[
 \mx(1,R)\asymp\frac{n(R)^2}{\pi_2(1,R)}=R^{-2\xe+x_2+o(1)}=R^{-\iota+o(1)} .
\]
The proof used Theorems~\ref{thm:GFF}, \ref{thm:twoarm} and \ref{thm:nesting}, the results in Table~\ref{tab:inputs}, \cite[Lemma 2.2]{PeiN} and \cite[Theorem 1.2]{PeiU}. Of these only Theorem~\ref{thm:twoarm} rests on the convergence of an interface, namely of a single one. This proves Theorem~\ref{thm:C}. With \eqref{eq:quasi}, \eqref{eq:quasim} and the regular variation of \(n\) the same argument gives \(\mx(r,R)=(r/R)^{\iota+o(1)}\) as \(R/r\to\infty\), uniformly in \(r\ge1\).\qed

\section{Products and averages}
\label{sec:products}

We first bound all products, then compare averages of the fields with averages of smeared charges in \(L^2\), and finally return to sharp points.

\subsection{A bound for all products}

\begin{lemma}
\label{lem:products}
Theorem~\ref{thm:B}(iii) holds. If \(k\ge1\), \(\sum_is_i\ne0\), \(v_i=Rz_i+o(R)\) and the \(z_i\) are distinct, then \(n(R)^{-k}\,\Ez\prod_iU_{s_i}(v_i)\to0\).
\end{lemma}

\begin{proof}
Let \(v_1,\dots,v_k\) and \(d_i\) be as in Theorem~\ref{thm:B}(iii). Call \(i\) \emph{near} if \(d_i<4K_0\) and \emph{far} otherwise. For far \(i\) let \(R_i=\lfloor d_i/(4K_0)\rfloor\ge1\). For \(j\ne i\) we have \(|v_i-v_j|_\infty\ge\max(d_i,d_j)/\sqrt2\). So the boxes \(B(v_i,R_i)\) of the far points are admissible, and the edges at the near points lie outside of them. Let \(F_0\) be the product of the \(U_{s_i}(v_i)\) over the near points. This is a function of the arrows on at most four edges for each near point, and \(|F_0|\le1\), since \(\eta<1\). At the far points write \(U_-=U_++S'\) and use Proposition~\ref{prop:identity}. The expectation becomes a sum of at most \(2^k\) words in the letters \(\omega\) and \(S'\) at the far points, multiplied by \(F_0\). By Lemma~\ref{lem:raw}, and since \(\mx\le C\pi_2\) by \eqref{eq:gain},
\begin{equation}
 \label{eq:wordbound}
 \Bigl|\Ez\prod_iU_{s_i}(v_i)\Bigr|\le C^k\prod_{\substack{i\text{ far}\\s_i=+}}\mx(1,d_i)\prod_{\substack{i\text{ far}\\s_i=-}}\pi_2(1,d_i).
\end{equation}
The complex conjugate has the same modulus and all signs exchanged. So the bound also holds with the roles of \(\pi_2\) and \(\mx\) exchanged. The geometric mean of the two bounds and Corollary~\ref{cor:nR} give
\[
 \Bigl|\Ez\prod_iU_{s_i}(v_i)\Bigr|\le C^k\prod_{i\text{ far}}n(d_i)\le C_\varepsilon^k\prod_{i\text{ far}}n(R)\Bigl(\frac R{d_i}\Bigr)^{\xe+\varepsilon} .
\]
For a near point \(1\le C_\varepsilon n(R)R^{\xe+\varepsilon}\) and \(\max(d_i,1)\le4K_0\). This proves the first claim.

For the second claim let \(k_\pm\) be the numbers of the two signs. If \(k=1\), the expectation is \(\E\,\omega_{v_1}=0\) or its complex conjugate. Let \(k\ge2\). For large \(R\) all points are far, and the smaller one of the two bounds is at most \(C(a_R\delta_R)^{k/2}(\delta_R/a_R)^{|k_+-k_-|/2}\), with \(C\) depending on the \(z_i\) and \(k\). Divide by \(n(R)^k\asymp(a_R\delta_R)^{k/2}\).
\end{proof}

\subsection{Averaged fields}

Let \(f\) be bounded with compact support in \(\R^2\), \(s=\pm1\), and
\[
 \mathsf U_s^R(f)=\varsigma\,n(R)^{-1}\int f(z)\,U_s(\lfloor Rz\rceil)\,\dd z,\qquad
 \Theta_s^{R,t}(f)=C_\rho^{-1}t^{-\xe}\int f(z)\,D_s^{tR}(\lfloor Rz\rceil)\,\dd z .
\]
Here \(D_s^{tR}\) is \(D_\pm^{tR}\) for \(s=\pm1\).

\begin{lemma}[Moments]
\label{lem:moments}
Let \(|f|\le1\) with support in a disc of radius one. Then \(\Ez|\mathsf U_s^R(f)|^{2j}\le(Cj)^{2j}\) for all \(j\ge1\) and \(R\ge1\).
\end{lemma}

\begin{proof}
Let \(p=\frac12(1+\xe)\), so \(\xe<p<1\). Write the moment as an integral over \(z_1,\dots,z_{2j}\) of a product of \(2j\) fields, and use Theorem~\ref{thm:B}(iii) with \(\varepsilon=p-\xe\). Let \(v_i=\lfloor Rz_i\rceil\). Since \(R|z_i-z_l|\le|v_i-v_l|+2\le3\max(|v_i-v_l|,1)\) and \(|z_i-z_l|\le2\), the integrand is at most \(C^{2j}\prod_i\bigl(\min_{l\ne i}|z_i-z_l|\bigr)^{-p}\). For almost every configuration let \(l(i)\) be the index of the point nearest to \(z_i\). There are at most \((2j)^{2j}\) maps \(i\mapsto l(i)\). For a map of this kind the graph with edges \(\{i,l(i)\}\) is a forest in which each component contains exactly one pair with \(l(l(i))=i\). A leaf of the forest gives an integral \(\int|z|^{-p}\dd z\) over a disc of radius two. When all leaves outside the pairs are removed, one after the other, there remain the pairs with \(l(l(i))=i\), and each gives \(\iint|z-z'|^{-2p}\,\dd z\,\dd z'\). Both integrals are finite, since \(2p<2\).
\end{proof}

\begin{lemma}
\label{lem:L2}
\(\displaystyle\lim_{t\downarrow0}\limsup_{R\to\infty}\Ez\bigl|\mathsf U_s^R(f)-\Theta_s^{R,t}(f)\bigr|^2=0\).
\end{lemma}

\begin{proof}
By complex conjugation we may take \(s=-1\). Expand the square and consider the four terms. Put \(I(f)=\iint f(z)\overline{f(z')}\,|z-z'|^{-2\xe}\,\dd z\,\dd z'\). The integral converges, since \(\xe<1\).

\emph{The term \(\Ez|\mathsf U^R_-(f)|^2\)} is the integral of \(f(z)\overline{f(z')}\,n(R)^{-2}\,\Ez[U_-(\lfloor Rz\rceil)U_+(\lfloor Rz'\rceil)]\). By Corollary~\ref{cor:nR}(i) the integrand converges for \(z\ne z'\), and by Theorem~\ref{thm:B}(iii) it is at most \(C_{f,\varepsilon}|z-z'|^{-2\xe-2\varepsilon}\). So the term tends to \(I(f)\).

\emph{The term \(\Ez|\Theta^{R,t}_-(f)|^2\).} At fixed \(t\) the integrand is bounded, and by Lemma~\ref{lem:tests} the term tends to \(\iint f(z)\overline{f(z')}\,\mathcal K_{t,t}(z-z')\,\dd z\,\dd z'\) as \(R\to\infty\). Since \(\rho\) is bounded, \(\mathcal K_{t,t}(x)\le C(|x|+t)^{-2\xe}\) for all \(x\). As \(t\downarrow0\) the integral tends to \(I(f)\).

\emph{The mixed terms.} It is enough to consider the integral of \(f(z)\overline{f(z')}\,k_R(z,z')\) with
\[
 k_R(z,z')=\varsigma\,n(R)^{-1}C_\rho^{-1}t^{-\xe}\,\Ez\bigl[U_-(\lfloor Rz\rceil)\,D_+^{tR}(\lfloor Rz'\rceil)\bigr].
\]
Let \(K_4=13K_0\). By Step 1 in the proof of Proposition~\ref{prop:pair}, \(k_R(z,z')\to\mathcal K_{t,0}(z'-z)\) for \(|z-z'|\ge K_4t\), uniformly on compact sets, and \(\mathcal K_{t,0}(x)\le C|x|^{-2\xe}\) there. Cut the plane into squares \(\Sigma\) of side \(t\), and let \(\mathcal N_t\) be the set of ordered pairs \((\Sigma,\Sigma')\) of squares that meet the support of \(f\) and have distance at most \(K_4t\). There are at most \(C_ft^{-2}\) such pairs. For one pair the Cauchy--Schwarz inequality gives
\[
 \Bigl|\iint_{\Sigma\times\Sigma'}f(z)\overline{f(z')}\,k_R(z,z')\,\dd z\,\dd z'\Bigr|\le\bigl(\Ez|\mathsf U^R_-(f\one_\Sigma)|^2\bigr)^{1/2}\bigl(\Ez|\Theta^{R,t}_-(f\one_{\Sigma'})|^2\bigr)^{1/2}.
\]
By the bounds for the first two terms, for large \(R\) the first expectation is at most \(C_{f,\varepsilon}\,t^{4-2\xe-2\varepsilon}\) and the second at most \(C_f\,t^{4-2\xe}\). So all pairs in \(\mathcal N_t\) together contribute at most \(C_{f,\varepsilon}\,t^{2-2\xe-\varepsilon}\), and \(2-2\xe>\frac12\). For the other pairs of squares \(|z-z'|\ge K_4t\), and their contribution tends to the integral of \(f(z)\overline{f(z')}\,\mathcal K_{t,0}(z'-z)\) over these pairs as \(R\to\infty\). As \(t\downarrow0\) this tends to \(I(f)\), by dominated convergence.

So the four terms cancel in the limit \(R\to\infty\), then \(t\downarrow0\).
\end{proof}

\subsection{The continuum fields}

A field with \eqref{eq:compact} can be constructed as follows. Let \(H_0\) be the centered Gaussian field with covariance \(K\) on functions with integral zero, \(\rho_*\) a smooth compactly supported probability density, and \(\chi\) an independent variable that is uniform on the unit circle. For \(\int g=\pi m\), \(m\in\Z\), put \(\ee^{\ii H(g)}=\chi^m\,\ee^{\ii H_0(g-\pi m\rho_*)}\). This is multiplicative in \(g\) and satisfies \eqref{eq:compact}, and \eqref{eq:compact} determines all joint laws of these variables and of the \(H(g)\) with \(\int g=0\).

Let \(\varrho,\varrho'\) be two bounded, compactly supported probability densities, and let \(\Theta_s^{t}(f)[\varrho]=C_\varrho^{-1}t^{-\xe}\int f(z)\,\ee^{\ii s\pi H(\varrho_z^t)}\,\dd z\). By \eqref{eq:compact},
\begin{align*}
 \mathbf E\bigl[\Theta_s^t(f)[\varrho]\,\overline{\Theta_s^{t'}(f')[\varrho']}\bigr]
 =\iint f(z)\overline{f'(z')}\exp\Bigl(-2\xe\iint\log|&z-z'+ty-t'y'|\\
 &\varrho(y)\varrho'(y')\,\dd y\,\dd y'\Bigr)\dd z\,\dd z' .
\end{align*}
The exponential is at most \(C(|z-z'|+t+t')^{-2\xe}\) and tends to \(|z-z'|^{-2\xe}\) as \(t,t'\downarrow0\). So the right side tends to \(\iint f\overline{f'}|z-z'|^{-2\xe}\), for all choices of \(\varrho,\varrho'\). Hence \(\Theta_s^t(f)[\varrho]\) converges in \(L^2\) as \(t\downarrow0\), and the limit \(V_s(f)\) does not depend on \(\varrho\). This proves the statements after \eqref{eq:Vdef}.

\begin{proof}[Proof of Theorem~\ref{thm:B}(iv)]
Fix \(t>0\). For bounded \(f_i\) with compact support and real smooth \(g_j\) with \(\int g_j=0\) we claim that
\begin{equation}
 \label{eq:jointTheta}
 \bigl(\Theta^{R,t}_{s_i}(f_i)\bigr)_i,\ \bigl(h_R(g_j)\bigr)_j\ \longrightarrow\ \bigl(\Theta^t_{s_i}(f_i)[\rho]\bigr)_i,\ \bigl(H(g_j)\bigr)_j\qquad(R\to\infty)
\end{equation}
in law. The variables \(\Theta^{R,t}\) are bounded, and the \(h_R(g_j)\) are tight. So it is enough that the expectation of every product of variables \(\Theta^{R,t}_{s_i}(f_i)\), their complex conjugates and a character \(\exp(\ii\sum_j\mu_jh_R(g_j))\) converges. This expectation is an integral over the points \(z\) of bounded expectations \(\Ez\,\ee^{\ii h_R(g_R)}\), where \(g_R\) converges uniformly to a combination of the \(\pm\pi\rho_z^t\) and \(\sum_j\mu_jg_j\). By Lemma~\ref{lem:tests}(ii) and \eqref{eq:compact} it converges to the corresponding expectation for \(H\).

Let \(R\to\infty\) and then \(t\downarrow0\). By \eqref{eq:jointTheta}, Lemma~\ref{lem:L2} and the \(L^2\) convergence of \(\Theta^t_s(f)[\rho]\) to \(V_s(f)\), the vector of the \(\mathsf U^R_{s_i}(f_i)\) and \(h_R(g_j)\) converges in law to the vector of the \(V_{s_i}(f_i)\) and \(H(g_j)\), since the expectation of every bounded Lipschitz function converges. The limit law is invariant under \(\chi\mapsto-\chi\), that is, under a common change of sign of all \(V_{s_i}(f_i)\), because \(\int g_j=0\). So the factor \(\varsigma\) in \(\mathsf U^R_{s_i}(f_i)\) can be dropped, which gives the vector in the theorem. All moments of the \(\mathsf U_s^R(f)\) are bounded: write \(f\) as a finite sum of bounded functions with supports in discs of radius one, and use Lemma~\ref{lem:moments}. The variables \(h_R(g_j)\) have bounded exponential moments by the next lemma. So all joint moments converge.
\end{proof}

\begin{lemma}
\label{lem:expmoments}
Let \(g\) be real, bounded and compactly supported with \(\int g=0\). For every \(\mu\in\R\) the expectations \(\Ez\,\ee^{\mu h_R(g)}\), \(R\ge1\), are bounded.
\end{lemma}

\begin{proof}
Let \(a_\ell=g_R(\Int\ell)\). By \eqref{eq:identity}, \(\Ez\,\ee^{\mu h_R(g)}=\E\prod_\ell(\cosh\mu a_\ell+\ii\tan\lambda\,\sinh\mu a_\ell)\). The modulus of a factor is \((1+\sec^2\!\lambda\,\sinh^2\mu a_\ell)^{1/2}\le\exp(C_{\mu,g}a_\ell^2)\). As in the proof of Lemma~\ref{lem:tests}(i), the loops \(\ell\) with \(a_\ell\ne0\) and diameter between \(2^{-i}R\) and \(2^{1-i}R\), \(i\ge1\), have \(a_\ell^2\le C_g4^{-2i}\), and their number is at most a sum \(\sum_{y\in Y_i}\Nst(y,\sigma_i)\) with \(|Y_i|\le C_g4^i\), as long as \(2^{-i}R\ge20\). The number of the loops with diameter at least \(R\) is bounded by a sum of the same kind with \(|Y_0|\le C_g\) and \(a_\ell^2\le C_g\). The loops of diameter at most \(40\) contribute at most \(C_gR^2\cdot R^{-4}\) to \(\sum_\ell a_\ell^2\). So \(\sum_\ell a_\ell^2\le C_g+C_g\sum_{i\ge0}4^{-2i}\sum_{y\in Y_i}\Nst(y,\sigma_i)\). By Hölder's inequality with the exponents \(2^{i+1}\), and again for the at most \(C_g4^i\) terms at each \(i\), \(\E\exp(C\sum_\ell a_\ell^2)\) is at most
\[
 \ee^{C'}\prod_{i\ge0}\sup_{y}\Bigl(\E\exp\bigl(C'2^{i+1}4^{-2i}4^i\,\Nst(y,\sigma_i)\bigr)\Bigr)^{2^{-i-1}},
\]
and this is finite by Lemma~\ref{lem:strands}, uniformly in \(R\).
\end{proof}

\subsection{Sharp points}

\begin{lemma}
\label{lem:continuum}
Let \(\sum_is_i=0\), and let \(f_1,\dots,f_k\) be bounded functions with disjoint compact supports. Then
\[
 \mathbf E\prod_{i=1}^kV_{s_i}(f_i)=\int\prod_if_i(x_i)\prod_{i<l}|x_i-x_l|^{2\xe s_is_l}\prod_i\dd x_i .
\]
\end{lemma}

\begin{proof}
Since \(V_s\) does not depend on the density, take \(\varrho\) to be the uniform density on the unit disc. Let \(I_\varrho=\iint\log|y-y'|\varrho(y)\varrho(y')\,\dd y\,\dd y'\) and \(L_t(x)=\iint\log|x+t(y-y')|\,\varrho(y)\varrho(y')\,\dd y\,\dd y'\). By the mean value property of the logarithm, \(L_t(x)=\log|x|\) for \(|x|\ge2t\). By \eqref{eq:compact}
\[
 \mathbf E\prod_i\Theta^t_{s_i}(f_i)[\varrho]=\int\prod_if_i(x_i)\exp\Bigl(2\xe\sum_{i<l}s_is_lL_t(x_i-x_l)\Bigr)\prod_i\dd x_i,
\]
which for small \(t\) is the right side of the claim. Since \(\Theta_s^t(f)[\varrho]\to V_s(f)\) in \(L^2\), it is enough that \(\mathbf E|\Theta_s^t(f)[\varrho]|^{2j}\) is bounded for \(0<t\le1\), for each \(j\) and each bounded \(f\) with compact support. This moment is at most \(\sup|f|^{2j}\) times the integral over \(x_1,\dots,x_{2j}\) in the support of \(f\) of \(\exp(2\xe\sum_{i<l}s_is_lL_t(x_i-x_l))\), with \(j\) signs of each kind. Let \(d_i\) be the distance from \(x_i\) to the nearest other point and \(r_i=\max(t,\frac14d_i)\). Let \(\mu_i\) be the uniform probability measure on the disc \(\mathsf D(x_i,r_i)\), and \(\mu=\sum_is_i\mu_i\). If \(r_i=r_l=t\), then \(\iint\log|z-z'|\,\mu_i(\dd z)\mu_l(\dd z')=L_t(x_i-x_l)\). If \(r_i>t\) or \(r_l>t\), then \(r_i,r_l\le\frac14|x_i-x_l|\), the discs are disjoint, and both sides are equal to \(\log|x_i-x_l|\). So
\[
 \sum_{i\ne l}s_is_lL_t(x_i-x_l)=\iint\log|z-z'|\,\mu(\dd z)\mu(\dd z')-\sum_i(\log r_i+I_\varrho)\le-\sum_i(\log r_i+I_\varrho),
\]
because \(\mu\) has total mass zero, and \(-\log|z-z'|\) is positive definite on such measures of finite energy. Hence the integrand is at most \(C^{2j}\prod_ir_i^{-\xe}\le C'^{2j}\prod_id_i^{-\xe}\), and its integral is finite by the argument in the proof of Lemma~\ref{lem:moments}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}(ii)]
If \(\sum_is_i\ne0\), the claim is in Lemma~\ref{lem:products}. Let \(\sum_is_i=0\), and let \(4d_0\) be the smaller one of \(1\) and the smallest distance between the points \(z_i\). Let \(b_\delta\) be a smooth probability density with support in the disc of radius \(\delta\) around \(0\), \(\delta\) small. We compare \(\Ez\prod_iU_{s_i}(v_i)\) with the average
\[
 \int\Ez\prod_iU_{s_i}(\lfloor R(z_i+y_i)\rceil)\,\prod_ib_\delta(y_i)\,\dd y_i .
\]
Replace the points one after the other. In one step the vertex \(v_i\) is replaced by a vertex \(v_i'\) with \(|v_i-v_i'|_\infty\le2\delta R\), and the other vertices \(u_l\) are fixed, with \(|u_l-Rz_l|\le2\delta R\). We may assume \(s_i=-1\), since otherwise we take the complex conjugate of the whole product. Write \(U_-=U_++S'\) at \(v_i\) and \(v_i'\) and at all other points with \(s_l=-1\), and expand. In the terms with \(S'_{v_i}\) and \(S'_{v_i'}\) use Proposition~\ref{prop:compare}(b) with \(t=2\delta R\) and boxes of radius \(\lfloor d_0R/K_0\rfloor\) around all points. These boxes are admissible for small \(\delta\) and large \(R\). At least \(k/2\) letters are \(\omega\). So these terms differ by at most
\[
 C\,\delta^\beta\,a_R^{k/2}\,\delta_R^{k/2}\le C\,\delta^\beta\,n(R)^k,
\]
with \(C\) depending on \(k\) and \(d_0\). In the terms with \(\omega_{v_i}\) or \(\omega_{v_i'}\) at least one more factor \(a_R\) is replaced by \(\delta_R\). By Lemma~\ref{lem:raw} they are \(o(n(R)^k)\). So the change in all steps together is at most \((C\delta^\beta+o(1))\,n(R)^k\).

Divided by \(n(R)^k\), the average is \(\varsigma^{-k}\,\Ez\prod_i\mathsf U_{s_i}^R(b_\delta(\,\cdot-z_i))\), and \(\varsigma^k=1\) since \(k\) is even. By Theorem~\ref{thm:B}(iv) it converges to \(\mathbf E\prod_iV_{s_i}(b_\delta(\,\cdot-z_i))\) as \(R\to\infty\). By Lemma~\ref{lem:continuum} with \(f_i=b_\delta(\,\cdot-z_i)\) this is
\[
 \int\prod_{i<l}|z_i-z_l+y_i-y_l|^{2\xe s_is_l}\prod_ib_\delta(y_i)\,\dd y_i,
\]
and it tends to \(\prod_{i<l}|z_i-z_l|^{2\xe s_is_l}\) as \(\delta\downarrow0\).
\end{proof}

\section{Remarks}

\paragraph{The limit \(\Delta\to-\frac12\).} At \(\Delta=-\frac12\) the bonds are independent, \(\mx\) vanishes identically, and the pair has the size \(\pi_2(1,x)\,\pi_4(1,x)\) \cite[Lemma~5.1]{PeiEl}. For \(q>1\) the mixing rate is larger than \(\pi_4\) by a power of the scale \cite[Theorem~1.6(iv)]{DM}, so the two regimes are different. The exponents fit together nevertheless: as \(\Delta\uparrow-\frac12\), that is \(\kappa\uparrow6\), the exponent \(\iota=\frac{3\kappa}8-1\) tends to \(\frac54\), the four-arm exponent of critical percolation.

\paragraph{The other end.} As \(\Delta\downarrow-1\) the exponents \(x_2\) and \(\iota\) both tend to \(\frac12\). The gain \(\iota-x_2=4\xe-2\) tends to zero, and with it all exponents of error terms in this paper. At \(\Delta=-1\) the sum over scales in the proof of Lemma~\ref{lem:raw} would no longer be dominated by the largest scale.

\paragraph{What is used about the loops.} Convergence of loops enters this paper through Theorem~\ref{thm:mix}, and convergence of a single interface through Theorem~\ref{thm:twoarm}. A direct proof of \eqref{eq:gain} would remove the first. By Theorem~\ref{thm:C} such a proof would also give the exponent of the mixing rate.

\paragraph{Use of AI.}
Anthropic's Claude developed the proofs, searched the literature and prepared the manuscript under the author's direction. Two separate Claude runs refereed the complete paper, one for each half, without reading the work that led to it, and checked the revised passages. The two formulas in Theorem~\ref{thm:A}(i) and the conditional law of a tile that is used in their proof were tested by exact enumeration on small boxes, for several values of \(q\). These checks are not a substitute for review by a human referee.

\appendix

\section{The increasing couplings without separation of four arms}
\label{app:dm}

Theorem~\ref{thm:DM} is proved in \cite{DM} with a lower bound for a success probability in which the four-arm probability appears, as a consequence of the separation of four arms \cite[Lemma~4.4, (4.3) and pp.~41--42]{DM}. For \(1\le q<4\) this separation is also stated in \cite[Proposition~6.2]{DMT}, where the proof refers to the one for \(q=2\), and a proof for \(1\le q\le4\) is now available \cite[Theorem~8]{GMM}. So this appendix is only a safeguard. We show here that a weaker bound is enough, which follows from (F1) and (F2). No other step in the proofs of the statements of \cite{DM} that we use, namely Theorems 4.1 and 4.8, Lemmas 4.9 to 4.11, Corollary 4.12, (1.18), (4.17) and (4.24), needs the four-arm probability. The bound (4.32) of \cite{DM}, whose proof uses \(\pi_4\), is not used in this paper.

We recall what is needed from \cite[Section~4.1]{DM}. Let \(p=p_c\), \(R=4^kr\), and consider inner flower domains. The coupling explores from outside inwards in stages \(j=0,\dots,k\). In the middle of stage \(j+1\) the unexplored region \(\mathsf F\) contains \(\Lambda_\varrho\), \(\varrho=2\cdot4^{k-j-1}r\), and the time is called promising, with a threshold \(\delta>0\), if a certain connection from the boundary of \(\mathsf F\) has probability at least \(\delta\). Then \(\mathsf F\) is a \(\delta\)-well-separated inner flower domain on \(\Lambda_\varrho\), or the boundary condition on it is free for \(\omega\). Lemma~4.4 of \cite{DM} says that from a promising time the coupling can be continued so that it ends, with probability at least \(c(\delta)\,\pi_4(r,4^{k-j}r)\), with a boosting pair on a \(\frac12\)-well-separated flower domain on \(\Lambda_r\). Then \(\varepsilon>0\) is fixed such that \(\pi_4(r,4^jr)\ge(2\varepsilon)^j\) for all \(j\), and \(\delta\) is chosen as a function of \(\varepsilon\). In the rest of the proof only the lower bound \(c(\delta)(2\varepsilon)^{k-j}\) is used, up to a constant factor.

\begin{lemma}
\label{lem:corridors}
There is \(c_2\in(0,1)\) that depends on \(q\) only, and for each \(\delta>0\) there is \(c(\delta)>0\), such that Lemma~4.4 of \cite{DM} holds with \(c(\delta)\,c_2^{k-j}\) in place of \(c(\delta)\,\pi_4(r,4^{k-j}r)\).
\end{lemma}

With this lemma one takes \(\varepsilon=\frac12c_2\), then \(\delta=\delta(\varepsilon)\) from \cite[Lemma~4.3]{DM}, and the proof of \cite[Theorem~4.1]{DM} on pp.~39--40 there is valid without change. It is essential that \(c_2\) does not depend on \(\delta\).

We first show how a path reaches a petal. The boundary of a flower domain can be rough.

\begin{lemma}
\label{lem:petal}
Let \(\mathsf F\) be a \(\delta\)-well-separated inner flower domain on \(\Lambda_\varrho\), \(\varrho\ge C(\delta)\), let \(P\) be a primal petal and \(a\in\partial\Lambda_\varrho\) one of its ends. Let \(\mathsf N=\mathsf D(a,\frac\delta4\varrho)\), let \(\sigma\) be the line segment from \(a\) to \(\partial\mathsf N\) in the direction of the centre of \(\Lambda_\varrho\), and let \(\mathsf N_P\) be the part of \((\Lambda_\varrho\cap\mathsf N)\setminus\sigma\) that borders on the side of \(a\) on which \(P\) starts. There are a set \(S\) of vertices of \(\mathsf N_P\), in a disc of radius \(c\delta\varrho\) in \(\mathsf N_P\), and a set \(U\) of bonds of \(\mathsf F\cap\mathsf N\), such that for every boundary condition on \(\mathsf F\) in which \(P\) is wired, and every configuration of the bonds of \(\mathsf F\) outside \(U\), an open path in \(U\) joins \(S\) to \(P\) with conditional probability at least \(c\). Here \(c>0\) depends on \(q\) only. The same holds for dual petals and dual paths, with the other part \(\mathsf N\cap\Lambda_\varrho\setminus(\sigma\cup\mathsf N_P)\), and the two sets \(U\) for the two petals that end at \(a\) are disjoint. The same is true for outer flower domains.
\end{lemma}

\begin{proof}
Let \(Q\) be the set of all bonds of the lattice in the annulus \(\{\frac\delta8\varrho\le|x-a|\le\frac\delta4\varrho\}\) that have distance at least \(2\) from \(\sigma\). Going around \(a\) in this slit annulus one starts at one side of \(\sigma\) and ends at the other. Let \(S\) be the set of the vertices of \(Q\) in a small disc close to \(\sigma\) in \(\mathsf N_P\), and \(T\) the corresponding set on the other side of \(\sigma\). By (F1) and (F2), \(\phi_Q^0\) gives probability at least \(c\) to an open path in \(Q\) from \(S\) to \(T\).

The domain \(\mathsf F\) is the union of \(\Lambda_\varrho\) and of the domains \(\mathsf F_j\) that are bounded by the petals \((a_ja_{j+1})\) and the arcs of \(\partial\Lambda_\varrho\) between \(a_j\) and \(a_{j+1}\). Let \(\mathsf F_P\) be the one that belongs to \(P\). The other end of \(P\) has distance larger than \(\delta\varrho\) from \(a\). So \(\mathsf N_P\) borders, within \(\partial\Lambda_\varrho\), only on \(\mathsf F_P\), and \(P\) connects \(a\) to the outside of \(\mathsf N\). Let \(U\) be the set of the bonds of \(Q\) in \(\mathsf F\) that lie in \(\mathsf N_P\cup\mathsf F_P\). A path in \(Q\) from \(S\) to \(T\) starts in \(\mathsf N_P\) and does not meet \(\sigma\). It cannot stay in \(\mathsf N_P\cup\mathsf F_P\), because \(T\) lies in the other part of \(\Lambda_\varrho\cap\mathsf N\). It leaves this set for the first time through the boundary of \(\mathsf F_P\) outside \(\Lambda_\varrho\), and this is \(P\). A vertex that belongs to a bond of \(U\) and a bond of \(Q\setminus U\) also lies on \(P\). So the conditions (i) and (ii) of Lemma~\ref{lem:attach} hold with \(\Gamma=P\), and this lemma, whose proof applies to \(\mathsf F\) with a boundary condition that wires \(P\), gives the claim. The dual statement follows by duality. The two sets \(U\) lie in \(\mathsf N_P\cup\mathsf F_P\) and in the corresponding set for the other petal. For outer flower domains the roles of the inside and the outside of \(\Lambda_\varrho\) are exchanged.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:corridors}]
As in \cite{DM} explore first the double four-petal flower domain between \(\Lambda_r\) and \(\Lambda_{2r}\) for \(\omega\). It exists with probability at least a constant that depends on \(q\) only \cite[Lemma~3.4]{DM}. Its outer part is a \(\frac12\)-well-separated outer flower domain with four petals \(P_1^{\mathrm{out}},\dots,P_4^{\mathrm{out}}\), the first and the third primal. Let \(\mathsf F'\) be an inner flower domain on \(\Lambda_{\varrho'}\), with \(\varrho'\) comparable to \(\varrho\) and well separated with a constant \(\delta'\), and let \(P_1',\dots,P_4'\) be four of its petals in cyclic order, the first and the third primal, the other two dual. We show that with conditional probability at least \(c(\delta')\,c_2^{k-j}\) the following event \(\mathcal H\) occurs: \(P_i^{\mathrm{out}}\) is joined to \(P_i'\), \(i=1,\dots,4\), by open paths of \(\omega\) for \(i=1,3\) and by dual paths for \(i=2,4\), and each of the other primal petals of \(\mathsf F'\) is separated from all \(P_i^{\mathrm{out}}\) by a dual path that joins the two dual petals next to it.

Choose disjoint curves from \(P_i^{\mathrm{out}}\) to \(P_i'\), and further curves around the other primal petals, close to \(\partial\Lambda_{\varrho'}\). They can be thickened to corridors which consist of rectangles as in (F1) and, at the petals, of the sets \(U\) of Lemma~\ref{lem:petal}. Corridors of different colours are disjoint. Corridors of one colour may overlap. We use a bounded number of rectangles at scale \(r\) near the petals \(P_i^{\mathrm{out}}\). In each annulus \(A_l=\{4^lr\le|x|\le4^{l+1}r\}\), \(1\le l\le k-j-3\), we use one fixed picture of four corridors, scaled by \(4^l\), with at most \(n_0\) rectangles, \(n_0\) absolute. Outside of these annuli the positions of the petals \(P_i'\) are arbitrary, and we use at most \(C(\delta')\) rectangles of size at least \(c(\delta')\varrho\). Let \(\mathcal U^+\) and \(\mathcal U^-\) be the unions of the corridors for open and for dual paths. Given the configuration outside \(\mathcal U^+\), the paths in the rectangles and in the sets \(U\) exist with probability at least \(\eta_0\) or \(c\) each, by (F1) and Lemma~\ref{lem:petal}, and by (F2) they exist all together with at least the product of these probabilities. The same holds for \(\mathcal U^-\). By Lemma~\ref{lem:colours} the probability of \(\mathcal H\) is at least \(c(\delta')\,\eta_0^{n_0(k-j)}\). Let \(c_2=\eta_0^{n_0}\).

Now consider the three cases in the proof of \cite[Lemma~4.4]{DM}.

\emph{Case 1: \(\mathsf F\) is a flower domain with two primal petals that are wired in \(\omega'\) and not in \(\omega\).} Take \(\mathsf F'=\mathsf F\), \(\delta'=\delta\), let \(P_1',P_3'\) be these two petals, and \(P_2',P_4'\) one dual petal in each of the two boundary arcs between them. If \(\mathcal H\) occurs, then in \(\omega\) the petals \(P_1'\) and \(P_3'\) are not joined by an open path in the revealed region, by the dual connections of \(P_2^{\mathrm{out}}\) and \(P_4^{\mathrm{out}}\). They are not joined through other primal petals either, because these are cut off. So \(P_1^{\mathrm{out}}\) and \(P_3^{\mathrm{out}}\) are not joined in \(\omega\). In \(\omega'\ge\omega\) they are joined, through \(P_1'\) and \(P_3'\).

\emph{Cases 2 and 3: \(\omega\) induces the free boundary condition on \(\mathsf F\), or all primal petals are wired in \(\omega\).} In \cite{DM} one explores in addition a double four-petal flower domain \((\overline{\mathsf F}^{\mathrm{in}},\overline{\mathsf F}^{\mathrm{out}})\) at the scale of \(\varrho\). Take \(\mathsf F'=\overline{\mathsf F}^{\mathrm{in}}\). It has four petals and is well separated with an absolute constant. The event called \(H\) in \cite[(4.6)]{DM} is our \(\mathcal H\), and its probability is at least \(c\,c_2^{k-j}\). The second step in \cite{DM}, the event \(H'\) in \(\mathsf F\cap\overline{\mathsf F}^{\mathrm{out}}\), has conditional probability at least \(c(\delta)\), by \cite[Claim~4.6]{DM} and Proposition~4.7 there. It does not use the four-arm probability.

If \(k-j\) is bounded, there are no annuli \(A_l\), and the same argument gives a bound \(c(\delta)\). For bounded radii one uses in place of Lemma~\ref{lem:petal} that every bond is open, and closed, with a conditional probability that is bounded below.
\end{proof}

\section{Steps for the results of Liu, Wu and Zhuang}
\label{app:lwz}

Theorem~\ref{thm:mix} uses \cite[Propositions 1.7 and 3.3]{LWZ} for \(4<\kappa<6\), the first one only for inner radius \(\varepsilon R\) and \(R\to\infty\) at fixed \(\varepsilon\). Proposition~3.3 is derived in \cite{LWZ} from Theorem~1.5 there, which is proved with Liouville quantum gravity. That proof quotes results of Sun, Xu and Zhuang \cite{SXZ} and of Ang, Cai, Sun and Wu \cite{ACSW}, which are preprints. In this appendix we write out the steps that are not in print in our range, or are only indicated. No statement changes. The other steps are used as printed.

The numbering of \cite{LWZ,SXZ,ACSW} is that of the second arXiv versions. We write
\[
 \gamma=\frac4{\sqrt\kappa}\in(\sqrt2,2),\qquad Q=\frac\gamma2+\frac2\gamma,\qquad g=\frac4\kappa=\frac{\gamma^2}4,\qquad\chi=\pi(1-g)\in\Bigl(0,\frac\pi2\Bigr),
\]
and use the quantum surfaces, their conformal welding and the forested surfaces as defined in \cite[Section~4]{LWZ} and \cite[Section~2]{ACSW}. The arguments hold for all \(\kappa\in(4,8)\). For a loop, the points with nonzero index are called inside.

\subsection{Circuits}

The lower bound in \cite[Proposition~1.7]{LWZ} rests on Proposition~2.7 there. It says that \(\phi_{\mathsf F}^{\xi'}[\mathcal A]-\phi_{\mathsf F}^{\xi}[\mathcal A]\ge c>0\) for a boosting pair \(\xi\le\xi'\) of boundary conditions. Here \(\mathcal A\) is the event that \(\Lambda_{(1+\delta)r}\setminus\Lambda_r\) contains a circuit around \(\Lambda_r\) which is open and surrounds a dual circuit around \(\Lambda_r\). We recall the coupling of \cite[p.~10]{LWZ}. The configurations \(\omega'\) and \(\omega\) with boundary conditions \(\xi'\) and \(\xi\) are explored from outside with \(\omega\le\omega'\), until the outermost open circuit \(\eta'\) of \(\omega'\) in the annulus is found. Then \(\omega\) alone is explored until its outermost open circuit \(\eta\) is found. In the interior \(D(\eta)\) of \(\eta\) the coupling has \(\omega'\le\omega\), because the boundary condition of \(\omega\) there is wired. Given \(\eta\) and \(\eta'\), the law of \(\omega'\) in \(D(\eta')\) is \(\phi^1_{D(\eta')}\). In this coupling \(\{\omega\in\mathcal A\}\subset\{\omega'\in\mathcal A\}\).

Let \(\mathcal E_{s,t}\) be the event of an open circuit in \(\Lambda_t\setminus\Lambda_s\) around \(\Lambda_s\). It is shown in \cite[(2.9)]{LWZ} that there are \(\delta_1,c>0\), which depend on \(\delta\) and \(q\), and a radius \(s\in[(1+\frac\delta3)r,(1+\frac{2\delta}3)r]\) with
\[
 \PP(\mathcal F)\ge\frac c2,\qquad\mathcal F=\{\omega'\in\mathcal E_{s+\delta_1r,(1+\delta)r},\ \omega\notin\mathcal E_{s,(1+\delta)r}\}.
\]
In \cite{LWZ} the event \(\omega\notin\mathcal E_{s,(1+\delta)r}\) is then replaced by the event that \(\eta\) does not exist or lies in \(\Lambda_s\). But \(\eta\) can also cross \(\partial\Lambda_s\). The following change covers this case. The event \(\mathcal F\) is a function of \((\eta',\eta)\), and on it \(\eta'\) lies outside \(\Lambda_{s+\delta_1r}\). Let \(\mathcal H\) be the event that \(\omega'\) has

(a) a dual circuit around \(\Lambda_r\) in \(\Lambda_{s+\frac23\delta_1r}\setminus\Lambda_{s+\frac13\delta_1r}\),

(b) an open circuit \(\mathcal C\) around \(\Lambda_r\) in \(\Lambda_{s+\frac14\delta_1r}\setminus\Lambda_{s+\frac1{12}\delta_1r}\), and an open path \(\mathcal P\) from \(\partial\Lambda_r\) to \(\mathcal C\).

By (F1) and (F2), \(\PP(\mathcal H\mid\eta',\eta)\ge c_2(\delta,q)>0\) on \(\mathcal F\), if \(r\ge C(\delta,q)\). On \(\mathcal F\cap\mathcal H\) we have \(\omega'\in\mathcal A\) by (a). We show that \(\omega\notin\mathcal A\). This is clear if \(\eta\) does not exist. Otherwise \(\eta\) surrounds \(\Lambda_r\) and meets \(\Lambda_s\). If \(\mathcal P\cup\mathcal C\) did not meet \(\eta\), then \(\mathcal C\) would lie inside \(\eta\), and \(\eta\) would not meet \(\Lambda_s\). So \(\mathcal P\cup\mathcal C\) contains a path from \(\partial\Lambda_r\) to \(\eta\) that is in \(D(\eta)\) up to its end. It is open for \(\omega'\), hence for \(\omega\), and excludes a dual circuit of \(\omega\) around \(\Lambda_r\) inside \(\eta\). Therefore the difference of the two probabilities is at least \(\PP(\mathcal F\cap\mathcal H)\ge\frac12c\,c_2\), as claimed in \cite[Proposition~2.7]{LWZ}.

\subsection{Loops of the second level}

The proof of \cite[Theorem~4.12]{LWZ} uses that the loops of level at least two around a point do not touch the boundary of the domain. It refers to \cite[Proposition~4.9]{IG4}. By (4.4) there, the maximal number of visits of a boundary point is \(\max(\lceil\kappa/(2(\kappa-4))\rceil-1,1)\) for the exploration process. This is \(1\) for \(\kappa\ge\frac{16}3\) and larger for \(\kappa<\frac{16}3\). We give a proof for all \(\kappa\in(4,8)\).

Let \(\zeta\) be a chordal \(\mathrm{SLE}_\kappa\) in the upper half plane \(\mathbb H\) from \(0\) to \(\infty\), and let \(\mathbb H_s\) be the unbounded component of \(\mathbb H\setminus\zeta[0,s]\). The left arc of \(\partial\mathbb H_s\) is the part of its boundary, as a set of prime ends, between \(\zeta(s)\) and \(\infty\) that contains a neighbourhood of \(-\infty\) in \(\R\).

\begin{lemma}
\label{lem:left}
Almost surely \(\overline U\cap(0,\infty)=\varnothing\) for every component \(U\) of \(\mathbb H\setminus\zeta\) that is cut off from \(\infty\) by a hit of \(\zeta\) on the left arc.
\end{lemma}

\begin{proof}
The left boundary of \(\zeta\) is the boundary of the union of the components of \(\mathbb H\setminus\zeta\) that have an interval of \((-\infty,0)\) on their boundary. By duality \cite[Theorem~1.4]{IG1} it is the flow line of angle \(\frac\pi2\) of the Gaussian free field that is coupled with \(\zeta\). With \(\kappa_*=16/\kappa\) this is an \(\mathrm{SLE}_{\kappa_*}(\kappa_*-4;\frac{\kappa_*}2-2)\) from \(\infty\) to \(0\), as one reads off from the boundary values in \cite[Theorem~1.1]{IG1}, and the second weight belongs to the side of \((0,\infty)\). A flow line does not meet a boundary interval on which the sum of the weights is at least \(\frac{\kappa_*}2-2\) \cite[Lemma~5.2]{IG1}. So the left boundary of \(\zeta\) does not meet \((0,\infty)\).

Fix \(s>0\). We claim that almost surely no point \(x\in(0,\infty)\) with \(x\ne\zeta(s)\) lies on the left arc of \(\partial\mathbb H_s\). Otherwise, with positive probability, there are such an \(x\) and a compact piece \(J\) of the left arc, from a countable family, that contains \(x\) and an interval of \((-\infty,0)\) but not the tip. Given \(\zeta[0,s]\), the rest of \(\zeta\) is a chordal \(\mathrm{SLE}_\kappa\) in \(\mathbb H_s\) and avoids \(J\) with positive probability. Then one component of \(\mathbb H\setminus\zeta\) has all of \(J\) on its boundary, and \(x\) lies on the left boundary of \(\zeta\). This is a contradiction. So the claim holds for all rational \(s\) at once.

Let \(U\) be as in the lemma, cut off at time \(\sigma\), and \(x\in\overline U\cap(0,\infty)\). The boundary of \(U\) is formed by the part of the left arc of \(\partial\mathbb H_{\sigma-}\) between the tip and the point \(\zeta(\sigma)\). So \(x\) lies on the left arc of \(\partial\mathbb H_s\) for all \(s<\sigma\) close to \(\sigma\), and for a rational one of them \(\zeta(s)\ne x\). This contradicts the claim.
\end{proof}

\begin{lemma}
\label{lem:second}
Let \(\kappa\in(4,8)\), and consider the nested \(\mathrm{CLE}_\kappa\) in a Jordan domain \(D\). Almost surely, for every loop \(L\) of the first level and every component \(U\) of \(\C\setminus L\) that is inside \(L\), we have \(\overline U\cap\partial D=\varnothing\). In particular no loop of level at least two touches \(\partial D\).
\end{lemma}

\begin{proof}
The loops of level at least two lie in the closures of the components \(U\). So it is enough to prove the first statement. We use the exploration described in \cite[Section~3.1]{LWZ}, which is due to Sheffield \cite{She}. Let \(w\) be a point of \(U\) from a fixed countable dense set, and let \(\zeta^w\) be the branch towards \(w\), an \(\mathrm{SLE}_\kappa(\kappa-6)\). Let \(t_0\) be the time at which it starts to trace \(L\), at a point \(z\), and \(\sigma\) the time at which \(U\) is cut off from \(z\). Between these times \(\zeta^w\) traces \(L\), counterclockwise, and the force point stays at \(z\). Write \(D_t\) for the component of \(D\setminus\zeta^w[0,t]\) that contains \(w\). By target invariance, given the past up to a time \(t\in(t_0,\sigma)\), the rest of \(L\) is a chordal \(\mathrm{SLE}_\kappa\) in \(D_t\) from \(\zeta^w(t)\) to \(z\). Hence almost surely Lemma~\ref{lem:left} holds, for all rational times \(t\) of this kind, with \((D_t,\zeta^w(t),z)\) in place of \((\mathbb H,0,\infty)\). Here the left arc of \(\partial D_t\) is the left side of \(L\) traced so far, and the right arc contains the part of \(\partial D_{t_0}\) that belongs to \(\partial D_t\). A component that is cut off by a hit on the right arc lies to the right of \(L\) and is not inside. So \(U\) is cut off by a hit on the left arc.

Suppose that there is a point \(x\in\overline U\cap\partial D\). Since \(U\subset D_{t_0}\), it lies on \(\partial D_{t_0}\). The boundary of \(U\) is locally connected, so there is a path in \(U\) that ends at \(x\). It determines a prime end \(p\) of \(D_{t_0}\). If \(p\ne z\), then there is a rational \(t\in(t_0,\sigma)\) such that \(L\) has not visited \(p\) up to time \(t\). Then \(p\) lies on the right arc of \(\partial D_t\) and in the closure of \(U\), against Lemma~\ref{lem:left}. Let \(p=z\), and let \(t\in(t_0,\sigma)\) be rational. Two prime ends of \(D_t\) belong to \(z\): the target of the chordal \(\mathrm{SLE}_\kappa\), and the corner on the other side of the start of \(L\). The corner lies on the right arc of \(\partial D_t\), so it is not in the closure of \(U\), by Lemma~\ref{lem:left}. So \(U\) has the target \(z\) in its closure. In the coordinates in which \(D_t\) is \(\mathbb H\) and \(z\) is \(\infty\), it is unbounded. But it is cut off at a finite time, and is bounded.
\end{proof}

By the same lemma, applied inside a loop, two loops around a point whose levels differ by at least two do not touch. This is used in \cite[Section~3]{LWZ} for loops of the same parity.

\subsection{Laws of the boundary lengths}

Let \(\mathcal{QA}\) and \(\mathcal{QA}_T\) be the annular surfaces of \cite[Proposition~4.21]{SXZ} for the outermost loop around the marked point and for its restriction to the event \(T\) that the loop touches the boundary. Their boundary lengths are used in \cite[(4.15) and Proposition~4.15]{LWZ} for all \(\gamma\in(\sqrt2,2)\). They are proved in \cite[Lemma~5.3]{SXZ} for \(\gamma=\sqrt{8/3}\), that is \(\kappa=6\). The proof works in general, as is said in \cite{LWZ}. We give the computation.

Let \(\mathrm{CR}\) be the conformal radius, seen from the marked point, of the component inside the loop that contains it, for the unit disc. Replace the insertion \(\gamma\) at the marked point by \(\alpha\), as in the proof of \cite[Lemma~5.3]{SXZ}. With \(z=\frac2\gamma(\alpha-Q)\) and \(\Delta_\alpha=\frac\alpha2(Q-\frac\alpha2)\) this gives
\begin{equation}
 \label{eq:CRlength}
 \int_0^\infty|\mathcal{QA}(\ell_1,\ell)|\,\ell^{z}\,\dd\ell=\E\bigl[\mathrm{CR}^{2\Delta_\alpha-2}\bigr]\,\ell_1^{z-1},
\end{equation}
and the same with \(\mathcal{QA}_T\) and \(\one_T\). For \(\alpha=\gamma\) one has \(\Delta_\gamma=1\), so there is no further constant. Now
\[
 (\kappa-4)^2-8\kappa(2\Delta_\alpha-2)=\frac{64}{\gamma^2}(Q-\alpha)^2=16z^2 .
\]
The law of the conformal radius of Schramm, Sheffield and Wilson \cite[Theorem~1]{SSW}, and the formula (1.3) of Ang, Sun, Yu and Zhuang \cite[Theorem~1.2]{ASYZ} for the part on \(T\), hold for \(\kappa\in(4,8)\) and give for real \(z\)
\[
 \E\bigl[\mathrm{CR}^{2\Delta_\alpha-2}\bigr]=\frac{\cos\chi}{\cos(\pi gz)}\quad(|z|<\tfrac1{2g}),\qquad
 \E\bigl[\mathrm{CR}^{2\Delta_\alpha-2}\one_T\bigr]=\frac{2\cos\chi\,\sin(\pi(1-g)z)}{\sin(\pi z)}\quad(|z|<1).
\]
The value \(z=1-\frac1g\) that belongs to \(\alpha=\gamma\) lies in both intervals, because \(g>\frac12\). The left side of \eqref{eq:CRlength} is the moment function of a positive measure and is finite on these intervals. So it is analytic in the strips \(|\operatorname{Re}z|<\frac1{2g}\) and \(|\operatorname{Re}z|<1\), and the formulas hold there. At \(z=\ii x\), \(x\in\R\), they are
\begin{align*}
 \int_0^\infty|\mathcal{QA}(\ell_1,\ell)|\,\ell^{\ii x}\,\dd\ell&=\frac{\cos\chi}{\cosh(\pi gx)}\,\ell_1^{\ii x-1},\\
 \int_0^\infty|\mathcal{QA}_T(\ell_1,\ell)|\,\ell^{\ii x}\,\dd\ell&=\frac{2\cos\chi\,\sinh(\pi(1-g)x)}{\sinh(\pi x)}\,\ell_1^{\ii x-1} .
\end{align*}
These are the two formulas used in the proofs of \cite[Propositions 4.14 and 4.15]{LWZ}.

\subsection{The length of a loop}

The symmetry of the quantum annulus \cite[Proposition~7.6]{ACSW} is used in \cite[Proposition~4.18]{LWZ}. It rests on the welding theorem for the SLE loop \cite[Theorem~3.3]{ACSW}. In its proof \cite[(3.5)]{ACSW} it is used, without a reference, that the generalized quantum length of a loop is a Gaussian multiplicative chaos with parameter \(\frac2\gamma\) over the Minkowski content of dimension \(1+\frac\kappa8\). What is needed is the following. Let \(\sigma^{\eta,\varphi}\) be the generalized quantum length of \(\eta\) with respect to the field \(\varphi\), \(\mathrm{Cont}_\eta\) the Minkowski content, and \(\mathsf{LF}_{\C}\) the Liouville field on \(\C\). For a two-pointed SLE loop \(\eta\) that is independent of \(\varphi\),
\begin{equation}
 \label{eq:chaos}
 \sigma^{\eta,\varphi}(\dd z)\,\mathsf{LF}_{\C}(\dd\varphi)=C\,\mathrm{Cont}_\eta(\dd z)\,\mathsf{LF}_{\C}^{(\frac2\gamma,z)}(\dd\varphi),
\end{equation}
and the same if \(\mathsf{LF}_\C\) has already an insertion at another point. We derive this from a theorem of Miller and Schoug \cite{MS}.

First let \(\eta\) be a chordal \(\mathrm{SLE}_\kappa\) in \(\mathbb H\), and \(h\) an independent free field with zero boundary values and covariance \(G\). By \cite[Theorem~1.4]{MS}, for all \(\kappa\in(4,8)\),
\begin{equation}
 \label{eq:MSmean}
 \E[\sigma^{\eta,h}(\dd z)\mid\eta]=C\,r_{\mathbb H}(z)^{\kappa/8}\,\mathrm{Cont}_\eta(\dd z),
\end{equation}
where \(r_{\mathbb H}\) is the conformal radius. The theorem is stated with the natural parametrization, which is a multiple of the Minkowski content \cite{LR}. Next, for a continuous function \(f\),
\begin{equation}
 \label{eq:shift-length}
 \sigma^{\eta,h+f}=\ee^{\frac2\gamma f}\,\sigma^{\eta,h}.
\end{equation}
Indeed \(\sigma^{\eta,h}\) is the limit of \(\varepsilon^{4/\gamma^2}\) times the number of the domains cut out by \(\eta\) whose boundary length is in \([\varepsilon,2\varepsilon]\). Cut \(\mathbb H\) into cells on which \(f\) varies by at most \(\delta\). The small domains have small diameter. So up to factors \(\ee^{\pm\gamma\delta/2}\) in the lengths, one counts in each cell the domains whose length for \(h\) is in \(\ee^{-\gamma f/2}[\varepsilon,2\varepsilon]\). The lengths are the jumps of a stable process of index \(\frac4{\gamma^2}\), and the law of large numbers gives the factor \((\ee^{-\gamma f/2})^{-4/\gamma^2}=\ee^{2f/\gamma}\). Now let \(\delta\to0\).

Let \(\rho\) be a smooth function with compact support and \(f=G\rho\). By the Cameron--Martin formula and \eqref{eq:shift-length},
\[
 \E\bigl[\ee^{(h,\rho)-\frac12\operatorname{Var}(h,\rho)}\sigma^{\eta,h}(\dd z)\mid\eta\bigr]=\E\bigl[\sigma^{\eta,h+f}(\dd z)\mid\eta\bigr]=\ee^{\frac2\gamma f(z)}\,\E\bigl[\sigma^{\eta,h}(\dd z)\mid\eta\bigr].
\]
So under the measure \(\sigma^{\eta,h}(\dd z)\,P(\dd h)\), given \(z\), the field has the law of \(h+\frac2\gamma G(z,\cdot)\). With \eqref{eq:MSmean} this is \eqref{eq:chaos} for the zero-boundary field and a chordal curve. The free field on \(\C\), restricted to a ball, is a zero-boundary field plus an independent harmonic function, and \eqref{eq:shift-length} takes care of the latter. The statement is covariant under conformal maps, and given one of the two arcs of the loop the other one consists of chordal \(\mathrm{SLE}_\kappa\)'s. This gives \eqref{eq:chaos}. The factor \(r^{\kappa/8}\) becomes the factor in the definition of the insertion, because \(\frac12(\frac2\gamma)^2=\frac\kappa8\). With an insertion at another point, the field changes by a function that is continuous away from that point, and \(\sigma^{\eta,\varphi}\) has no atoms.

\subsection{Symmetry of the annulus}

Let \(\mathrm{GQD}_{1,0}(a)\) be the generalized quantum disc with boundary length \(a\) and one marked point in the bulk, and \(\mathrm{GA}(a,b)\) the surface between its boundary and the outermost loop around the marked point of an independent \(\mathrm{CLE}_\kappa\), when the length of the loop is \(b\). By \cite[Definition~5.14 and Proposition~5.15]{ACSW},
\begin{equation}
 \label{eq:GAweld}
 \mathrm{GQD}_{1,0}(a)\otimes\mathrm{CLE}_\kappa=\int_0^\infty b\,\mathrm{Weld}\bigl(\mathrm{GA}(a,b),\mathrm{GQD}_{1,0}(b)\bigr)\,\dd b,\qquad|\mathrm{GA}(a,b)|=\frac{\cos(\pi(1-g))}{\pi\sqrt{ab}\,(a+b)} .
\end{equation}
The claim is that \(\mathrm{GA}(a,b)\) and \(\mathrm{GA}(b,a)\) agree when the two boundary components are exchanged. The printed proof goes through \cite[Theorem~1.1]{ACSW}. It uses Lemma~6.13 there, on the convergence of a chain of nested loops in total variation. The proof of this lemma gives a coupling that succeeds with positive probability, without a bound that is uniform in the domains. It also uses that the welding along a non-simple loop is unique, and quotes for this a paper on chordal curves. We show that neither is needed. It is enough to know the law of the surface inside a loop.

We consider loops around \(0\) in \(\C\), normalized by \(\dist(0,\eta)=1\). Let \(\mathsf{LF}\) be the Liouville field with insertions \(\gamma\) at \(0\) and \(\infty\) \cite[Definition~2.10]{ACSW}, and let \(\widetilde{\mathcal L}\) be the law of the normalized loops of the nested \(\mathrm{CLE}_\kappa\) in the plane, that is, the counting measure on the loops around \(0\) is a multiple of the law of \(\ee^t\eta\), where \(\eta\) has law \(\widetilde{\mathcal L}\) and \(t\) is an independent variable with the Lebesgue measure on \(\R\) as its law. Let \(\nu=\int_0^\infty a\,|\mathrm{GQD}_{1,0}(a)|\,\mathrm{GQD}_{1,0}(a)\,\dd a\).

\begin{lemma}
\label{lem:inner}
Under \(\mathsf{LF}\times\widetilde{\mathcal L}\) the surface inside the loop, with marked point \(0\), has law \(C\nu\).
\end{lemma}

\begin{proof}
\emph{Step 1: a chain of loops.} Let \(\mathcal L\) be the law of the normalized SLE loop around \(0\). By the welding theorem \cite[Proposition~6.15]{ACSW} the surface inside the loop has law \(C\nu\) under \(\mathsf{LF}\times\mathcal L\). Let \(P_n\) be the law of the normalized \(n\)-th loop of the chain in which each loop is the outermost loop around \(0\) of a \(\mathrm{CLE}_\kappa\) in the component of \(0\) of the complement of the loop before. Under \(\mathsf{LF}\times P_n\) the surface inside the loop has law \(C\nu\) for every \(n\), with the same \(C\). This follows by induction \cite[Lemmas 6.16 and 6.17]{ACSW}. By \eqref{eq:GAweld} the next law is \(C\int b\,\mathrm{GQD}_{1,0}(b)\int a\,|\mathrm{GQD}_{1,0}(a)|\,|\mathrm{GA}(a,b)|\,\dd a\,\dd b\). The inner integral equals \(|\mathrm{GQD}_{1,0}(b)|\), because \(|\mathrm{GA}(a,b)|\) is symmetric. The law \(\widetilde{\mathcal L}\) is stationary for the chain: given a loop of the \(\mathrm{CLE}_\kappa\) in the plane, the loops inside it form \(\mathrm{CLE}_\kappa\)'s, and each loop around \(0\) is the successor of exactly one other.

\emph{Step 2: two chains with the same noise.} Let \(\eta_x\) and \(\eta_y\) be independent with laws \(\mathcal L\) and \(\widetilde{\mathcal L}\), and let \(f_x,f_y\) be the conformal maps from the unit disc to the components of \(0\) inside them, with \(f(0)=0\), \(f'(0)>0\). By conformal invariance the two chains can be driven by the same independent loops in the disc. Then the \(n\)-th loop of the first chain is the image of that of the second under \(f_x\circ f_y^{-1}\). The loops shrink to \(0\) almost surely. So the normalized loops satisfy \(\eta^{(n)}_x=\varphi_n(\eta^{(n)}_y)\), where \(\varphi_n\) is univalent on a ball whose radius tends to infinity, \(\varphi_n(0)=0\) and \(\varphi_n'(0)>0\). By the distortion theorem \(\varphi_n(w)/\varphi_n'(0)\to w\), and \(\varphi_n'(0)\to1\) because both loops have distance \(1\) from \(0\). Hence \(\varphi_n\to\mathrm{id}\) almost surely, with all derivatives, locally uniformly on \(\C\). The law of \(\eta=\eta^{(n)}_y\) is \(\widetilde{\mathcal L}\) for every \(n\).

\emph{Step 3: the field absorbs the difference.} For a univalent \(\varphi\) let \(h^\varphi=h\circ\varphi+Q\log|\varphi'|\). The surface inside \(\varphi_n(\eta)\) for the field \(h\) is the surface inside \(\eta\) for \(h^{\varphi_n}\). Let \(\varrho>1\), and let \(\mathsf g\) be a smooth function with integral \(1\) that is supported in an annulus \(\{\ee^{-C_0-1}\le|w|\le\ee^{-C_0}\}\) with \(C_0\) as in \cite[Lemma~6.19]{ACSW}. We claim: if \(\varphi\to\mathrm{id}\) as above, then for every \(K\) the restriction of the law of \(h^\varphi|_{B(0,\varrho)}\) under \(\mathsf{LF}\) to \(\{|(h^\varphi,\mathsf g)|\le K\}\), a finite measure, converges in total variation to the one for \(\varphi=\mathrm{id}\).

On \(B(0,4\varrho)\) the field is, up to a constant factor of the measure, \(h(w)=X(w)-\gamma\log|w|+\mathbf c\), where \(X\) is a centered Gaussian field with covariance \(-\log|w-w'|+\log4\varrho\), and \(\mathbf c\) is independent with law \(\ee^{2(\gamma-Q)c}\dd c\). Here we used that \(\mathsf{LF}\) is invariant under scaling, so that the constant can be chosen as the mean over the circle of radius \(4\varrho\). Then \(h^\varphi=X\circ\varphi-\gamma\log|w|+m_\varphi+\mathbf c\) on \(B(0,2\varrho)\), with
\begin{align*}
 m_\varphi(w)&=-\gamma\log\Bigl|\frac{\varphi(w)}w\Bigr|+Q\log|\varphi'(w)|,\\
 k_\varphi(w,w')&:=\operatorname{Cov}(X\circ\varphi)(w,w')-\operatorname{Cov}(X)(w,w')=-\log\Bigl|\frac{\varphi(w)-\varphi(w')}{w-w'}\Bigr| .
\end{align*}
Both functions are smooth and tend to \(0\) with all derivatives. Let \(\psi\) be a smooth function with support in \(B(0,2\varrho)\) that is \(1\) on \(B(0,\varrho)\). On \(B(0,2\varrho)\) the covariance of \(X\) is, as a quadratic form, at least the covariance \(G_0\) of the zero-boundary field. Therefore the Gaussian field with mean \(\psi m_\varphi\) and covariance \(\operatorname{Cov}(X)+\psi k_\varphi\psi\) has distance at most
\[
 C\,\|\nabla(\psi m_\varphi)\|_{L^2}+C\,\bigl\|\nabla_w\nabla_{w'}\bigl(\psi(w)k_\varphi(w,w')\psi(w')\bigr)\bigr\|_{L^2}
\]
in total variation from \(X\). The two norms are the Cameron--Martin norm and the Hilbert--Schmidt norm relative to \(G_0\). The bound tends to \(0\), and on \(B(0,\varrho)\) the two fields have the laws of \(X\circ\varphi+m_\varphi\) and \(X\). Couple them so that they agree with probability tending to \(1\), and integrate over \(\mathbf c\) with the restriction to \(\{|(h^\varphi,\mathsf g)|\le K\}\). Where they do not agree, this integral is at most \(C(K)\) times the exponential of a multiple of a Gaussian variable with bounded variance. The Cauchy--Schwarz inequality gives the claim.

\emph{Step 4: the limit.} Let \(F\) be a bounded measurable function of surfaces, \(I\subset(0,\infty)\) a compact interval and \(\ell\) the length of the loop. By Steps 1 and 2, for every \(n\),
\[
 C\nu[F\one_{\ell\in I}]=\E\int\mathsf{LF}(\dd h)\,F\bigl(\mathcal S(h^{\varphi_n},\eta)\bigr)\one_{\ell\in I},
\]
where \(\mathcal S(h',\eta)\) is the surface inside \(\eta\) for the field \(h'\). We restrict the right side to \(|(h^{\varphi_n},\mathsf g)|\le K\) and \(\eta\subset B(0,\varrho)\). Given \(\ell\), the surface is a generalized quantum disc of length \(\ell\), so by \cite[Lemma~6.19]{ACSW} the part with \(|(h^{\varphi_n},\mathsf g)|>K\) has mass at most \(\nu(\ell\in I)\,\epsilon(K)\), with \(\epsilon(K)\to0\), uniformly in \(n\). The part with \(|(h^{\varphi_n},\mathsf g)|\le K\) and \(\eta\not\subset B(0,\varrho)\) has mass at most \(C(K)\,\widetilde{\mathcal L}(\eta\not\subset B(0,\varrho))\), by the distortion theorem. In the main part we let \(n\to\infty\). For \(\eta\subset B(0,\varrho)\) the surface depends on the field in \(B(0,\varrho)\) only, and Step 3 applies conditionally on the loops, since the field is independent of them. So the main part converges to the same expression with \(h\) in place of \(h^{\varphi_n}\). Now let \(\varrho\to\infty\) and then \(K\to\infty\). We obtain \(C\nu[F\one_{\ell\in I}]=(\mathsf{LF}\times\widetilde{\mathcal L})[F\one_{\ell\in I}]\).
\end{proof}

Now the symmetry follows as in \cite[Proposition~7.5]{ACSW}. Take the quantum sphere with two marked points \(0,\infty\), an independent \(\mathrm{CLE}_\kappa\) in the plane, and the counting measure on its loops \(\eta_0\) that separate \(0\) from \(\infty\). Let \(\eta_1\) be the next loop around \(0\) inside \(\eta_0\). By Lemma~\ref{lem:inner} the surface inside \(\eta_0\) has law \(C\nu\), and given \(\eta_0\) and the field the loops inside are \(\mathrm{CLE}_\kappa\)'s. So by \eqref{eq:GAweld} the surface between \(\eta_0\) and \(\eta_1\) has law
\[
 C\iint ab\,|\mathrm{GQD}_{1,0}(a)|\,|\mathrm{GQD}_{1,0}(b)|\,\mathrm{GA}(a,b)\,\dd a\,\dd b .
\]
The sphere is invariant under the exchange of its marked points, and the \(\mathrm{CLE}_\kappa\) in the plane is invariant under inversion \cite[Theorem~1.1]{GMQ}. The relation of being consecutive is symmetric. Hence this measure is invariant under the exchange of the boundary components, and \(\mathrm{GA}(a,b)=\mathrm{GA}(b,a)\) for almost all \((a,b)\). This is enough for \cite{LWZ}, where the lengths are integrated.

\subsection{The field given the modulus}

It is stated in \cite[Proposition~4.17]{LWZ} that the annular surfaces \(\mathrm{QA}_1\) and \(\mathrm{QA}_2\), which belong to the loops of odd and of even level that do not touch the boundary, have the form \(\int\mathsf{LF}_\tau\,m_i(\dd\tau)\), where \(\mathsf{LF}_\tau\) is the Liouville field on the cylinder of modulus \(\tau\). For the proof the paper refers to the one of Ang, Remy and Sun \cite[Proposition~4.6]{ARS} for simple loops. We go through that proof and say what changes for non-simple loops.

(i) The field in the disc and the loop are independent: by \cite[Proposition~2.34]{ACSW} the component of the marked point in a generalized quantum disc carries the Liouville field with an insertion \(\gamma\), without a further weight. So the pair has a product law \(\mathsf{LF}^{(\gamma,\ii)}_{\mathbb H}\times\mathsf m_i\), where \(\mathsf m_1\) and \(\mathsf m_2\) are the counting measures of the loops of odd and even level that do not touch the boundary.

(ii) Let \(A_\eta\) be the annulus between \(\partial\mathbb H\) and \(\eta\), and \(b\) the quantum length of its inner boundary. Given \(A_\eta\), the forest attached to this boundary has generalized length \(b^{\kappa/4}S\), where \(S\) is a positive stable variable of index \(\frac4\kappa\). By \cite[Theorem~4.12]{LWZ} the law of \(A_\eta\) is therefore \(F(b)\,\mathrm{QA}_i\), with \(F(b)=\E[\ell\,|\mathrm{GQD}_{1,0}(\ell)|]\) at \(\ell=b^{\kappa/4}S\). Since \(|\mathrm{GQD}_{1,0}(\ell)|\) is a multiple of \(\ell^{4/\kappa-2}\) \cite[Lemma~2.30]{ACSW}, this is \(F(b)=C\,b^{1-\kappa/4}\,\E[S^{4/\kappa-1}]\). The exponent of \(S\) is negative, so \(F\) is finite and positive.

(iii) The Markov property at the outer boundary, \cite[Lemmas 4.7 and 4.8]{ARS}. Let \(\hat\eta\) be the image of the circle at two thirds of the cylinder. By Lemma~\ref{lem:second} and the choice of the loops, \(\eta\) does not touch \(\partial\mathbb H\), so \(\hat\eta\) is a Jordan curve around \(\eta\). It is a function of \(\eta\) and independent of the field. Given \(\eta\) and the field inside \(\hat\eta\), the field outside is a free field with mixed boundary conditions, and the weight \(F(b)\) depends on the field inside \(\hat\eta\) only. That \(\eta\) is simple is not used. The lemma requires a probability law for the loop, whereas \(\mathsf m_i\) is infinite. It is finite after restriction to moduli in a compact interval \cite[Lemma~3.5]{LWZ}, and this restriction does not affect the argument.

(iv) The same property at the inner boundary follows from the symmetry of \(\mathrm{QA}_i\) \cite[Proposition~4.18]{LWZ}, for which we have just supplied the proof for \(\mathrm{GA}\).

(v) In \cite{ARS} the measure is conditioned on both lengths lying in a compact interval. It has finite mass there, because the right sides of \cite[(4.18) and (4.19)]{LWZ} are finite at \(x=0\).

(vi) The resampling at the outer boundary changes only the outer length, and the one at the inner boundary only the inner length. So the kernels are those of \cite[Proposition~2.13]{ARS}, which is proved for all \(\gamma\in(0,2)\) and shows that \(\mathsf{LF}_\tau\), restricted to the event, is the only invariant law for given \(\tau\). The measures \(m_i\) obtained for different intervals agree.

\subsection{The annulus formula without a bulk term}

\cite[Proposition~4.19]{LWZ} is \cite[Theorem~1.6]{ARS}, which is derived there from the formula \cite[Theorem~3.1]{ARS}
\begin{equation}
 \label{eq:annulus}
 \mathsf{LF}_\tau\bigl[L_0L_1\ee^{-\mu_0L_0-\mu_1L_1}\bigr]=C(\tau)\int_{\R}\partial_{\mu_0}U(Q+\ii P,\mu_0)\,\partial_{\mu_1}U(Q-\ii P,\mu_1)\,\ee^{-\pi\tau P^2}\,\dd P,
\end{equation}
where \(L_0,L_1\) are the lengths of the two boundary components, \(C(\tau)\) is a constant that depends on \(\tau\) only, and \(U\) is the one-point constant of Fateev, Zamolodchikov and Zamolodchikov without bulk term. This is the case \(\mu=0\) of a theorem of Wu \cite[Theorem~1.3]{Wu}, who writes out the proof for a positive bulk constant \(\mu\) and says that the case \(\mu=0\) is similar \cite[Remark~1.4]{Wu}. It also follows from the case \(\mu>0\), in which
\begin{equation}
 \label{eq:annulusmu}
 \mathsf{LF}_\tau\bigl[L_0L_1\ee^{-\mu_0L_0-\mu_1L_1-\mu\mathsf A}\bigr]=C(\tau)\int_0^\infty\partial_{\mu_0}U_\mu(Q+\ii P,\mu_0)\,\partial_{\mu_1}U_\mu(Q-\ii P,\mu_1)\,\ee^{-\pi\tau P^2}\,\dd P,
\end{equation}
where \(\mathsf A\) is the quantum area. Let \(\mu\downarrow0\) with \(\tau,\mu_0,\mu_1>0\) fixed. The left side increases to that of \eqref{eq:annulus}. For the right side we use the formula for \(U_\mu\), proved in \cite[Theorem~1.1]{ARSF}, for the disc with the insertion at its centre. For small \(\mu\) it has the form \(U_\mu(Q\pm\ii P,\mu_i)=a_\mu(\pm P)\cos(\pi Ps_i)\), where \(s_i>0\) is given by
\[
 \cosh\frac{\pi\gamma s_i}2=\mu_i\Bigl(\frac{\sin(\pi\gamma^2/4)}\mu\Bigr)^{1/2},
\]
and \(\mu\) enters \(a_\mu(\pm P)\) only through a factor of modulus one, with
\[
 a_\mu(P)\,a_\mu(-P)=a(P)^2,\qquad a(P)=|a_\mu(\pm P)|=\frac4\gamma\Bigl|\Gamma\Bigl(1+\frac{\ii\gamma P}2\Bigr)\Gamma\Bigl(\frac{2\ii P}\gamma\Bigr)\Bigr| .
\]
As \(\mu\downarrow0\), \(\partial s_i/\partial\mu_i\) is bounded and tends to \(\frac2{\pi\gamma\mu_i}\). The integrand in \eqref{eq:annulusmu} is
\[
 \pi^2P^2a(P)^2\,\frac{\partial s_0}{\partial\mu_0}\,\frac{\partial s_1}{\partial\mu_1}\cdot\frac12\bigl(\cos(\pi P(s_0-s_1))-\cos(\pi P(s_0+s_1))\bigr)\,\ee^{-\pi\tau P^2} .
\]
It is dominated by the integrable function \(CP^2a(P)^2\ee^{-\pi\tau P^2}\). Moreover \(s_0-s_1\to\frac2{\pi\gamma}\log\frac{\mu_0}{\mu_1}\) and \(s_0+s_1\to\infty\). By dominated convergence and the Riemann--Lebesgue lemma the right side of \eqref{eq:annulusmu} tends to
\[
 C(\tau)\,\frac2{\gamma^2\mu_0\mu_1}\int_0^\infty P^2a(P)^2\cos\Bigl(\frac{2P}\gamma\log\frac{\mu_0}{\mu_1}\Bigr)\ee^{-\pi\tau P^2}\,\dd P .
\]
On the other hand \(|U(Q\pm\ii P,\mu_i)|=\frac12a(P)\), and \(U(Q\pm\ii P,\mu_i)\) depends on \(\mu_i\) through the factor \(\mu_i^{\mp2\ii P/\gamma}\). So the integrand in \eqref{eq:annulus} is \(\frac{P^2}{\gamma^2\mu_0\mu_1}a(P)^2(\mu_1/\mu_0)^{2\ii P/\gamma}\ee^{-\pi\tau P^2}\), and its integral over \(\R\) is the same number. This proves \eqref{eq:annulus}. At \(\mu=0\) the integral has to be taken over the whole line.

With these steps, Theorem~1.5 and Propositions 1.7 and 3.3 of \cite{LWZ} hold in the range in which we use them.

\end{document}